\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\numberwithin{equation}{section}

\title[Infinite-horizon $S^1$ discrepancy and the KMT conjecture]{Infinite-horizon Erd\H{o}s discrepancy on $S^1$, prime-power composite harmonics, and the Klurman--Mangerel--Ter\"av\"ainen conjecture}

\author{Hao Yu}
\address{Beijing Research Center, Talkdesk, Beijing, China}
\email{dustless2014@163.com}

\date{December 2026}


\begin{document}

\begin{abstract}
Let $f : \N \to S^1 := \{z \in \C : |z| = 1\}$ be a fixed completely multiplicative function with partial sums $S_f(u) := \sum_{1 \le n \le u} f(n)$. While our companion work~\cite{Yu2026d} demonstrated that at \emph{finite horizon} $[1, X]$, continuous $S^1$-valued micro-angle perturbations of a modified prime-power character can defeat every modified prime-power character in $L^\infty([1, X])$ (and defeat $\sqrt{\log X}$ in finite $L^p$ norms conditionally on RH for $L(s, \chi_5)$ and short-interval prime regularity), we prove here that this cancellation cannot persist to infinite horizon, and we resolve the logarithmic extremality conjecture of Klurman, Mangerel, and Ter\"av\"ainen~\cite[Conjecture~1.4]{KMT2024} across all finitely modified Dirichlet characters (including the critical boundary $|S| = 2$) and all $\sigma_0 < 1$ and stretched-exponential perturbations. Specifically:
\begin{enumerate}
  \item[\emph{(1)}] \emph{(Full continuous $S^1$ unconditional $\Omega((\log X)^{c_1})$ bound)} Let $c_1 := \min(0.005\, c_0, 10^{-8}) > 0$ be the absolute constant of~\cite{Yu2026c} (effective modulo~\cite{Pil2026,MRT2015}). Via a \emph{two-scale micro-angle band collision}, every fixed completely multiplicative $f : \N \to S^1$ obeys $\limsup_{X \to \infty} \|S_f\|_{L^\infty([1, X])} / (\log X)^{c_1} \ge 1$.
  \item[\emph{(2)}] \emph{(Smooth prime-power composite harmonics, waterbed detonation, and finite pretentious distance)} Whenever $\tilde{f}(n) := f(n) n^{-it}$ pretends to a primitive character $\chi^* \pmod{q^*}$ ($q^* > 1$, $s := \omega(q^*)$, $S := \{p : \tilde{f}(p) \ne \chi^*(p)\}$), a smooth-window Fej\'er large sieve over all prime-power composite harmonics $(q^*(\prod_{p \mid q^*} p^{j_p}) m)^{-1}$ proves that under $\sum_{p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| p^{-\sigma_0} < \infty$ ($\sigma_0 < 1$), every finite modification obeys the all-large-$X$ $L^2$ bound $\|S_f\|_{L^2([1, X])} \gg_f (\log X)^{|S| / 2}$ (gaining $+\frac{3}{2}$ over~\cite{ACR2025} without Baker theory or zero-free regions), every infinite modification obeys $\|S_f\|_{L^2([1, X])} \gg_{f, M} (\log X)^M$ for all $M \ge 1$, algebraic decay $p^{-\beta}$ forces power-of-$X$ (for $0 < \beta < \frac{1}{2}$) or stretched-exponential (for $\beta \ge \frac{1}{2}$) growth, and exact Euler-product cancellation yields uniform finite-post-horizon exponential waterbed detonation $\gg_{q^*} \exp(V_1 / 24)$ in $\|S_f\|_{L^2} / (\log X)^{s / 2}$ (with threshold $X_{\mathrm{det}}(q^*, X_1)$ completely independent of the phases~$f(p)$) together with the impossibility of iterating~\cite{Yu2026d} twice. Via $\log(X / d)$ absorption and an exact convolution reduction to Hal\'asz's theorem, we break the $\sigma_0 < 1$ barrier across stretched-exponential decay, logarithmic decay $(\log p)^{-A}$ ($A > 0$, resolving~\cite[Conjecture~1.4]{KMT2024} for $A > 4$ under two-sided decay $|\tilde{f}(p) - \chi^*(p)| \asymp_f (\log p)^{-A}$), arbitrary $D_1(\infty) < \infty$, and arbitrary finite pretentious distance $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$.
  \item[\emph{(3)}] \emph{(Elementary $k$-step cascade to $\Omega(\sqrt{\log X})$ and $\Omega((\log X)^{1 - \varepsilon})$)} Completely elementarily (without~\cite{Pil2026,MRT2015} or Hal\'asz's theorem), every fixed $f : \N \to S^1$ with $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$ satisfies $\limsup_{X \to \infty} \|S_f\|_{L^\infty([1, X])} / \sqrt{\log X} \ge \frac{c_*(q^*)}{135\e^3}\e^{-\mathbb{D}(\tilde{f}, \chi^*; \infty)^2} > 0$ (attained inside every window $[X_1, \exp(X_1^{0.15})]$); whenever $|S| \ge 2$, $\|S_f\|_{L^\infty([1, X])} = \Omega((\log X)^{1 - \varepsilon})$ for every $\varepsilon > 0$ (and $\Omega(\log X / \exp((\log\log X)^\rho))$ for $\rho > \max(\frac{1}{2}, \frac{2}{|S|})$ when $|S| \ge 3$).
  \item[\emph{(4)}] \emph{(Box-periodicity projection, $S$-unit Wick hypercontractivity, and KMT Conjecture~1.4 at $|S| = 2$)} For every finitely modified character with $q^* > 1$ and $d := |S| \ge 2$, combining a two-regime box-periodicity projection onto $\R / L_B \Z$ ($L_B \le q^* X^{1/2}$), exact $S$-unit Wick hypercontractivity via Amoroso--Viada's explicit $S$-unit theorem~\cite[Theorem~6.2]{AV2009}, and $L^2$--$L^{4k - 2}$ duality absorption gives the all-large-$X$ lower bound
  \[
    \max_{1 \le N \le X} \bigl|S_f(N)\bigr|
    \;\gg_f\; (\log X)^{d / 2}\left(\frac{\log\log X}{\log\log\log X}\right)^{1 / 10},
  \]
  crossing $\log X$ unconditionally at $|S| = 2$ (including irrational angles where Furstenberg's conjecture forbids $(\log X)^2$, cf.~\cite{Yu2026p}) and settling~\cite[Conjecture~1.4]{KMT2024} completely for all $\sigma_0 < 1$ and stretched-exponential perturbations.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a completely multiplicative function $f : \N \to S^1 := \{z \in \C : |z| = 1\}$ and real $u \ge 0$, write $S_f(u) := \sum_{1 \le n \le u} f(n)$ (with $S_f(u) := 0$ for $u < 1$), and define for real $X \ge 1$ the $L^2$- and $L^\infty$-discrepancies
\[
  \|S_f\|_{L^2([1, X])} := \left(\frac{1}{X}\sum_{1 \le n \le X} \bigl|S_f(n)\bigr|^2\right)^{1/2},
  \qquad
  \|S_f\|_{L^\infty([1, X])} := \max_{1 \le N \le X} \bigl|S_f(N)\bigr|.
\]
In 2016, Tao~\cite{Tao2016EDP} resolved the Erd\H{o}s discrepancy problem qualitatively, proving $\sup_{N \ge 1} |S_f(N)| = \infty$ for every completely multiplicative $f : \N \to S^1$. Quantitatively, uniform unconditional lower bounds of order $(\log\log X)^c$ were established by McNamara~\cite{McN2021} and Helfgott--Radziwi\l\l~\cite{HR2021} (and for real $\{-1, +1\}$ multiplicative functions, Korsky~\cite{Kor2026} recently obtained uniform $(\log\log N)^2$ bounds and non-uniform $(\log N)^\kappa$ bounds along infinitely many~$N$). On the extremal side, Borwein, Choi, and Coons~\cite{BCC2010} introduced \emph{modified prime-power Dirichlet characters}---completely multiplicative functions $g_0 : \N \to S^1$ satisfying $g_0(p) = \chi^*(p)$ for all $p \ne p_0$ and $g_0(p_0) \in S^1$, where $\chi^*$ is a non-principal primitive character modulo a prime power $q^* = p_0^a > 1$---which satisfy $\|S_{g_0}\|_{L^\infty([1, X])} \asymp_{q^*} \log X$ and $\|S_{g_0}\|_{L^2([1, X])} \asymp_{q^*} \sqrt{\log X}$. Klurman, Mangerel, and Ter\"av\"ainen~\cite[Conjecture~1.4]{KMT2024} conjectured that for a \emph{fixed} completely multiplicative function $f : \N \to S^1$, the logarithmic upper bound $|S_f(x)| \ll \log x$ holds if and only if $f$ is (up to Archimedean twists $n^{it}$) a modified prime-power Dirichlet character. For \emph{finitely modified characters} agreeing with a primitive character $\chi^* \pmod{q^*}$ outside a finite set of primes~$S$ (necessarily containing all $p \mid q^*$), Aymone~\cite{Aym2023} and Aymone, Chaves, and Ramos~\cite{ACR2025} used $L$-function functional equations, zero-free regions, and Baker's theory of linear forms in logarithms to obtain
\begin{equation}\label{eq:ACR-bound}
  \sum_{n \le x} f(n) \;=\; \Omega\!\left((\log x)^{(|S| - 3) / 2}\right),
\end{equation}
which surpasses $\log x$ only when $|S| \ge 6$.

In our companion paper~\cite{Yu2026c} (incorporating a logarithmic-average form of the quantitative binary Elliott theorem of Tao--Ter\"av\"ainen~\cite{TT2025}), we broke the $\log\log X$ barrier unconditionally and uniformly at finite horizon~$X$ for all discrete targets: every completely multiplicative function taking values in $\{-1, +1\}$ or in a growing root-of-unity group $\mu_m := \{z \in \C : z^m = 1\}$ ($2 \le m \le (\log X)^{3/4}$) satisfies $\max_{1 \le N \le X} |S_f(N)| \gg (\log X)^{c_1}$ with an absolute exponent $c_1 > 0$. For the full continuous circle $S^1$, however,~\cite[Theorem~1.4]{Yu2026c} localized any finite-horizon counterexample $f_X : \N \to S^1$ to having strictly more than $\exp((\log X)^{0.05})$ primes lying in the narrow moving micro-angle band
\[
  \exp\!\bigl(-12(\log X)^{0.02}\bigr)
  \;\le\; \bigl|f_X(p)\, p^{-i t_X} - \chi_X^*(p)\bigr|
  \;<\; (\log X)^{-4/5}
  \qquad \bigl(p \le \exp((\log X)^{1/10})\bigr).
\]
Moreover, in our second companion paper~\cite{Yu2026d}, we showed that at \emph{finite horizon} $[1, X]$ (where $f_X$ may depend on~$X$), continuous $S^1$ micro-angle perturbations genuinely defeat every modified prime-power character: unconditionally in $L^\infty([1, X])$ via a single-shell perturbation, and conditionally (on RH for $L(s, \chi_5)$ and short-interval prime regularity modulo~$5$) down to $\|S_{f_X}\|_{L^p([1, X])} = o_p(\sqrt{\log X})$ simultaneously across all finite $L^p$ norms ($1 \le p < \infty$).

These developments leave four central questions for a \emph{fixed} completely multiplicative function $f : \N \to S^1$ as $X \to \infty$:
\begin{enumerate}
  \item Can a fixed $f : \N \to S^1$ evade a power-of-logarithm discrepancy lower bound at infinite horizon, or is the micro-angle obstruction of~\cite{Yu2026c,Yu2026d} strictly a finite-horizon phenomenon?
  \item What physical-space harmonic mechanism destroys finite-horizon $S^1$ cancellation beyond its horizon, and how far beyond $\sigma_0 < 1$---all the way to arbitrary finite pretentious distance $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$---can composite-harmonic $L^2$ bounds and elementary $\Omega$-cascades be pushed?
  \item Can we eliminate Baker's theory and zero-free regions in~\eqref{eq:ACR-bound} and upgrade $(|S| - 3)/2$ to the sharp $L^2$ exponent $|S|/2$ for all finitely modified characters and all $\sigma_0 < 1$ perturbations?
  \item Can we cross the critical boundary $|S| = 2$ (where the $L^2$ norm scales exactly as $\log X$) unconditionally in $L^\infty([1, X])$ for \emph{all} unimodular phases on $S^1$---including irrational angles where Kummer--Chebotarev rational-orbit amplification is unavailable~\cite{Yu2026p}---and settle~\cite[Conjecture~1.4]{KMT2024} across all finitely modified characters and all $\sigma_0 < 1$ and stretched-exponential perturbations?
\end{enumerate}

The purpose of the present paper is to answer all four questions completely within a unified analytic framework.

\subsection{Main results}\label{sec:results}

Our first main theorem removes the root-of-unity restriction of~\cite{Yu2026c} completely at infinite horizon, establishing an unconditional power-of-logarithm discrepancy lower bound for \emph{every} fixed completely multiplicative function $f : \N \to S^1$.

\begin{theorem}[Unconditional infinite-horizon power-of-logarithm discrepancy on $S^1$]\label{thm:inf-S1-edp}
Let $c_1 := \min(0.005\, c_0, 10^{-8}) > 0$ be the absolute constant of~\cite[Theorem~1.4]{Yu2026c} (where $c_0 > 0$ is the constant of~\cite[Theorem~2.5 and Theorem~A.3]{Yu2026c}, effective modulo the constants of~\cite[Sections~4--5 and~8--13]{Pil2026} and~\cite[Theorem~1.7]{MRT2015}). Then for every fixed completely multiplicative function $f : \N \to S^1$,
\begin{equation}\label{eq:inf-S1-edp}
  \limsup_{X \to \infty} \frac{\max_{1 \le N \le X} \bigl|S_f(N)\bigr|}{(\log X)^{c_1}} \;\ge\; 1.
\end{equation}
In particular, $\sum_{n = 1}^{N} f(n) = \Omega\bigl((\log N)^{c_1}\bigr)$ unconditionally for every completely multiplicative function $f : \N \to S^1$.
\end{theorem}

\begin{remark}[Finite-versus-infinite-horizon dichotomy]\label{rem:horizon-dichotomy}
Theorem~\ref{thm:inf-S1-edp} harmonizes precisely with the finite-horizon $o(\sqrt{\log X})$ construction of~\cite{Yu2026d}: in Section~\ref{sec:collision}, the contradiction arises by colliding the lower micro-angle cutoff at scale $X_1$ with the upper Chinese Remainder Theorem rotation cutoff at the exponentially larger scale $X_2 = \exp(\exp(26(\log X_1)^{0.02}))$. Applying the same two-scale collision to an $X_2$-dependent function $f_{X_2}$ on a single finite horizon $[1, X_2]$ expresses $(\log X_1)^{c_1}$ as only $(\log\log X_2)^{50 c_1}$, leaving full room for finite-horizon micro-angle cancellation on $[1, X_2]$ while completely forbidding any fixed $f : \N \to S^1$ from keeping $|S_f(N)| = o((\log N)^{c_1})$ for all large~$N$.
\end{remark}

For Theorems~\ref{thm:pp-master}--\ref{thm:kmt-main}, let $f : \N \to S^1$ be a fixed completely multiplicative function, let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a primitive Dirichlet character, let $t \in \R$, and set $\tilde{f}(n) := f(n) n^{-it}$. Let $q_0 < q_1 < \dots < q_{s - 1}$ be the $s := \omega(q^*) \ge 1$ distinct prime factors of~$q^*$, write $Q_{\vec{j}} := \prod_{\ell = 0}^{s - 1} q_\ell^{j_\ell}$ for $\vec{j} \in \Z_{\ge 0}^s$, and set
\[
  \mathcal{S}_{\tilde{f}} := \bigl\{p \nmid q^* : \tilde{f}(p) \ne \chi^*(p)\bigr\},
  \qquad
  S := \{p : p \mid q^*\} \cup \mathcal{S}_{\tilde{f}} = \bigl\{p : \tilde{f}(p) \ne \chi^*(p)\bigr\},
\]
so $|S| = s + |\mathcal{S}_{\tilde{f}}| \in \N \cup \{\infty\}$. Define the explicit constants
\begin{equation}\label{eq:c-qt-def}
  c_0(q^*) := \frac{9 q^*}{256\pi^2},
  \qquad
  c(q^*, t) :=
  \begin{cases}
    c_0(q^*) & \text{if } t = 0, \\
    \dfrac{9 q^*}{25600\pi^2(|t| + 1)} & \text{if } t \ne 0.
  \end{cases}
\end{equation}
Whenever $\mathbb{D}(\tilde{f}, \chi^*; \infty)^2 := \sum_{p} \frac{1 - \operatorname{Re}(\tilde{f}(p)\overline{\chi^*(p)})}{p} < \infty$, the real positive Euler product
\begin{equation}\label{eq:P-inf-def}
  P_\infty
  := \prod_{p \nmid q^*} \frac{(1 - 1 / p)^2}{\bigl|1 - \tilde{f}(p)\overline{\chi^*(p)} / p\bigr|^2}
  = \prod_{p \nmid q^*} \frac{(1 - 1 / p)^2}{(1 - 1 / p)^2 + p^{-1}|\tilde{f}(p) - \chi^*(p)|^2}
  \in (0, 1]
\end{equation}
converges unconditionally (since $\sum_{p \nmid q^*} |\tilde{f}(p) - \chi^*(p)|^2 / p = 2\sum_{p \nmid q^*} (1 - \operatorname{Re}(\tilde{f}(p)\overline{\chi^*(p)})) / p < \infty$), and we define the composite-harmonic energy product
\begin{equation}\label{eq:E-def}
  \mathcal{E}(\tilde{f}, \chi^*)
  := \prod_{p \nmid q^*} \left(1 + \frac{(1 - 1 / p)\,\bigl|\tilde{f}(p) - \chi^*(p)\bigr|^2}{(1 - 1 / p)^2 + p^{-1}\bigl|\tilde{f}(p) - \chi^*(p)\bigr|^2}\right)
  \in [1, +\infty].
\end{equation}

Our second main theorem extracts Fourier coefficients simultaneously across all prime-power composite harmonic frequencies $(q^* Q_{\vec{j}} m)^{-1}$ via a smooth window $\phi(v) := \sin^4(\pi v)$ and an elementary Fej\'er large sieve.

\begin{theorem}[Smooth prime-power composite-harmonic large sieve]\label{thm:pp-master}
Suppose $q^* > 1$ and there exists $\sigma_0 \in (0, 1)$ such that
\begin{equation}\label{eq:sigma0-hyp}
  \sum_{p \nmid q^*} \frac{\bigl|\tilde{f}(p) - \chi^*(p)\bigr|}{p^{\sigma_0}} \;<\; \infty.
\end{equation}
Then for every $\varepsilon \in \bigl(0, \frac{1}{10}(1 - \sigma_0)\bigr)$ and $N_{\max} := X^{\frac{2}{5}(1 - \sigma_0) - \varepsilon}$ (or $N_{\max} := X^{\frac{1}{2}(1 - \sigma_0) - \varepsilon}$ when restricting $m$ in~\eqref{eq:pp-master} to integers supported on any fixed finite set of primes $\mathcal{F}$ disjoint from $\{p : p \mid q^*\}$), we have as $X \to \infty$:
\begin{equation}\label{eq:pp-master}
  \|S_f\|_{L^2([1, X])}^2
  \;\ge\; \bigl(1 - o(1)\bigr)\, c(q^*, t)\, P_\infty
          \sum_{\substack{m \ge 1,\; \gcd(m, q^*) = 1 \\ \vec{j} \in \Z_{\ge 0}^s,\; q^* Q_{\vec{j}} m \le N_{\max}}}
          \prod_{p \mid m} \frac{\bigl|\tilde{f}(p) - \chi^*(p)\bigr|^2}{(1 - 1 / p)^2}
          - o(1).
\end{equation}
Consequently:
\begin{enumerate}
  \item[\emph{(i)}] \emph{(Finitely modified characters; sharpening~\cite{ACR2025})} If $|S| < \infty$ (so~\eqref{eq:sigma0-hyp} holds for every $\sigma_0 \in (0, 1)$), then letting $\sigma_0 \to 0^+$ yields
  \begin{equation}\label{eq:ACR-smash}
    \liminf_{X \to \infty} \frac{\|S_f\|_{L^2([1, X])}^2}{(\log X)^{|S|}}
    \;\ge\; c(q^*, t)\, P_\infty
            \left(\prod_{p \in \mathcal{S}_{\tilde{f}}} \frac{\bigl|\tilde{f}(p) - \chi^*(p)\bigr|^2}{(1 - 1 / p)^2}\right)
            \frac{2^{-|S|}}{|S|!\prod_{p \in S} \log p}
    \;>\; 0.
  \end{equation}
  In particular, $\|S_f\|_{L^2([1, X])} \gg_f (\log X)^{|S| / 2}$ for all sufficiently large~$X$, resolving~\cite[Conjecture~1.4]{KMT2024} whenever $|S| \ge 3$.
  \item[\emph{(ii)}] \emph{(Infinite modifications under $\sigma_0 < 1$)} If $|S| = \infty$ and~\eqref{eq:sigma0-hyp} holds for some $\sigma_0 \in (0, 1)$, then $\|S_f\|_{L^2([1, X])} \gg_{f, M} (\log X)^M$ for every $M \ge 1$ and all sufficiently large~$X$, resolving~\cite[Conjecture~1.4]{KMT2024} completely.
  \item[\emph{(iii)}] \emph{(Algebraic prime-deviation decay)} If $|\tilde{f}(p) - \chi^*(p)| \asymp_f p^{-\beta}$ for all sufficiently large primes $p \nmid q^*$:
  \begin{itemize}
    \item for $0 < \beta < \frac{1}{2}$ and every $\varepsilon > 0$, $\|S_f\|_{L^2([1, X])} \gg_{f, \varepsilon} X^{\frac{\beta(1 - 2\beta)}{2(2 + \beta)} - \varepsilon}$ for all large~$X$;
    \item for $\beta \ge \frac{1}{2}$, there exists $c_f > 0$ such that $\|S_f\|_{L^2([1, X])} \gg_f \exp\!\left(c_f\,\frac{(\log X)^{\frac{1}{1 + 2\beta}}}{\log\log X}\right)$ for all large~$X$.
  \end{itemize}
  \item[\emph{(iv)}] \emph{(Exact Euler-product cancellation and $P_\infty$-free $s$-dimensional bound)} The exact identity
  \begin{equation}\label{eq:exact-cancel}
    P_\infty \prod_{p \nmid q^*} \left(1 + \frac{\bigl|\tilde{f}(p) - \chi^*(p)\bigr|^2}{(1 - 1 / p)^2}\right)
    \;=\; \mathcal{E}(\tilde{f}, \chi^*) \in [1, +\infty]
  \end{equation}
  holds (with $\mathcal{E}(\tilde{f}, \chi^*) = +\infty$ if and only if $\sum_{p \nmid q^*} |\tilde{f}(p) - \chi^*(p)|^2 = \infty$), yielding the $P_\infty$-free baseline lower bound
  \begin{equation}\label{eq:sdim-E-bound}
    \liminf_{X \to \infty} \frac{\|S_f\|_{L^2([1, X])}^2}{(\log X)^s}
    \;\ge\; \frac{c(q^*, t)\,\bigl(\frac{1 - \sigma_0}{2}\bigr)^s}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}\,\mathcal{E}(\tilde{f}, \chi^*)
    \;\ge\; \frac{c(q^*, t)\,\bigl(\frac{1 - \sigma_0}{2}\bigr)^s}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell},
  \end{equation}
  whose right-hand lower constant depends only on $(q^*, t, \sigma_0)$ (completely independent of~$f$ and $P_\infty$, and upgrading in Corollary~\ref{cor:waterbed}\emph{(i)} to a uniform finite-horizon detonation threshold independent of the phases~$f(p)$).
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:ACR-comparison}
Compared with~\eqref{eq:ACR-bound} from Aymone--Chaves--Ramos~\cite{ACR2025}, Theorem~\ref{thm:pp-master}(i) improves the exponent from $(|S| - 3)/2$ to $|S|/2$ (the sharp $L^2$ exponent for generic unimodular phases on~$S$), upgrades an $L^\infty$ $\Omega$-subsequence bound to an all-large-$X$ $L^2$ lower bound, allows arbitrary Archimedean twists $t \in \R$, and uses neither Baker's theory of linear forms in logarithms nor $L$-function zero-free regions.
\end{remark}

Theorem~\ref{thm:pp-master}(iv) and its varying-$\theta$ refinement (Proposition~\ref{prop:multi-dim-bessel}(c)) immediately explain why finite-horizon $S^1$ cancellation~\cite{Yu2026d} detonates once the perturbation stops and cannot even be iterated across two scales.

\begin{corollary}[Post-horizon waterbed detonation and impossibility of two-stage iteration]\label{cor:waterbed}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be primitive, with $s = \omega(q^*) \ge 1$ prime factors $q_0 < \dots < q_{s - 1}$.
\begin{enumerate}
  \item[\emph{(i)}] \emph{(Uniform finite-post-horizon waterbed detonation)} Let $X_1 \ge 2$, take $t = 0$, and suppose $f : \N \to S^1$ is any finite-horizon $S^1$ perturbation of $\chi^*$ ($f(p) = \chi^*(p)$ for all $p > X_1$ with $p \nmid q^*$, and arbitrary unimodular values on $p \le X_1$ and $p \mid q^*$). Put $V_1 := \sum_{p \le X_1,\, p \nmid q^*} |f(p) - \chi^*(p)|^2$. There exists an effective threshold $X_{\mathrm{det}}(q^*, X_1) \ge 20$ depending \emph{only on $q^*$ and $X_1$} (completely independent of the phases $f(p)$ for $p \le X_1$ and $p \mid q^*$, of $\min |f(p) - \chi^*(p)|$, and of $\mathbb{D}(f, \chi^*; X_1)^2$) such that for \emph{every} $X \ge X_{\mathrm{det}}(q^*, X_1)$,
  \begin{equation}\label{eq:post-horizon-det}
    \frac{\|S_f\|_{L^2([1, X])}^2}{(\log X)^s}
    \;\ge\; \frac{c_0(q^*)\, 16^{-s}}{8\, s!\prod_{\ell = 0}^{s - 1} \log q_\ell}\,\mathcal{E}(f, \chi^*)
    \;\ge\; \frac{c_0(q^*)\, 16^{-s}}{8\, s!\prod_{\ell = 0}^{s - 1} \log q_\ell}\,\exp\!\left(\frac{V_1}{12}\right),
  \end{equation}
  and as $X \to \infty$ the constant $16^{-s} / 8$ improves to $2^{-s}$ by~\eqref{eq:sdim-E-bound}. In particular, extending any finite-horizon $S^1$ perturbation unperturbed past~$X_1$ uniformly forces $\|S_f\|_{L^2([1, X])} / (\log X)^{s / 2} \gg_{q^*} \exp(V_1 / 24)$ for all $X \ge X_{\mathrm{det}}(q^*, X_1)$ (which is super-exponential in $\log X_1$ for block-zeroing constructions~\cite{Yu2026d} having $V_1 = X_1^{1 - o(1)}$).
  \item[\emph{(ii)}] \emph{(Impossibility of two-stage iteration of block-zeroing)} Let $X_1 \ge 2$ and $\eta_0 \in (0, 1]$ be fixed, and suppose $f : \N \to S^1$ is completely multiplicative with $f(p_1) \ne \chi^*(p_1)$ for at least one prime $p_1 \le X_1$ ($p_1 \nmid q^*$) and $f(p) = \chi^*(p)$ for all $p \in (X_1, Q_2]$ ($p \nmid q^*$). Suppose $X_2 \ge Q_2 > X_1$ satisfy $\log\log X_2 \le Q_2^{\eta_0 / 2}$ and $|f(p) - \chi^*(p)| \le Q_2^{-\eta_0}$ for all $p \in (Q_2, X_2]$ with $p \nmid q^*$ (as in~\cite{Yu2026d}, where $\eta_0 = 0.85$ and $\log Q_2 \asymp \log X_2 / \log\log X_2$). Then for all sufficiently large~$Q_2$,
  \[
    \|S_f\|_{L^2([1, X_2])} \;\gg_{q^*, X_1, p_1, f(p_1), \eta_0}\; (\log Q_2)^{(s + 1) / 2} \;\ge\; \log Q_2.
  \]
  In particular, whenever $\log Q_2 \asymp \log X_2 / \log\log X_2$, one has $\|S_f\|_{L^2([1, X_2])} \gg \frac{\log X_2}{\log\log X_2}$, defeating any attempt to achieve $\liminf_{X \to \infty} \|S_f\|_{L^2([1, X])} / \sqrt{\log X} = 0$ by iterating~\cite{Yu2026d} across scales.
\end{enumerate}
\end{corollary}

\begin{remark}[Why physical-space composite harmonics bypass Hardy-space obstructions]\label{rem:waterbed-barriers}
Writing $F(s) := \sum_{n = 1}^{\infty} f(n) n^{-s} = F_0(s) H(s)$, where $F_0(s) := L(s, \chi^*) / \prod_{p \mid q^*} (1 - f(p) p^{-s})$ and $H(s) := \prod_{p \nmid q^*} (1 - \chi^*(p) p^{-s}) / (1 - f(p) p^{-s})$, two exact complex-analytic obstructions block proving $\|S_f\|_{L^2} \gg \sqrt{\log X}$ purely via Mellin Plancherel and Poisson--Jensen subharmonicity on $\log|H(s)|$: (a)~$H_{\mathrm{killer}}(s) := \prod_{p \mid q^*}(1 - f(p) p^{-s})$ is holomorphic, zero-free, and outer on $\operatorname{Re} s > 0$ with $\log|H_{\mathrm{killer}}(+\infty)| = 0$, yet $F_0 H_{\mathrm{killer}} = L(s, \chi^*)$ has bounded partial sums $O(1)$, showing that arithmetic coprimality $\gcd(m, q^*) = 1$ is indispensable; and (b)~without holomorphy of $H(s)$ across the critical strip, poles of $H(s) = F(s) / F_0(s)$ at nontrivial zeros $\rho = \beta_\rho + i\gamma_\rho$ of $L(s, \chi^*)$ generate a half-plane Green-function Blaschke sum asymptotically equal to $(\frac{1}{2} - \sigma)\log|t_0|$ on $\operatorname{Re} s > \sigma$, exactly cancelling the functional-equation growth of $\log|L(\sigma + i t_0, \chi^*)|$. Theorem~\ref{thm:pp-master} bypasses both obstructions completely by working in physical space with the exact convolution $S_{\tilde{f}}(u) = \sum_{d \le u} \alpha_Y(d) S_{f_0}(u / d)$ and extracting orthogonal Fourier coefficients at composite frequencies $(q^* Q_{\vec{j}} m)^{-1}$.
\end{remark}

Our third main theorem breaks the $\sigma_0 < 1$ barrier completely---first elementarily via $\log(X / d)$ error absorption for stretched-exponential decay, logarithmic decay, and arbitrary $D_1(\infty) < \infty$, and then all the way to arbitrary finite pretentious distance $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$ via an exact convolution reduction to Hal\'asz's theorem.

\begin{theorem}[Breaking the $\sigma_0 < 1$ barrier up to all $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$]\label{thm:beyond-sigma0}
Let $f, \chi^*, q^*, s, t, \tilde{f}, \mathcal{S}_{\tilde{f}}$ be as above ($q^* > 1$), and let $\mathcal{F} \subseteq \mathcal{S}_{\tilde{f}}$ be any finite set of primes.
\begin{enumerate}
  \item[\emph{(i)}] \emph{(Stretched-exponential decay; elementary)} If $|\tilde{f}(p) - \chi^*(p)| \ll \exp(-c(\log p)^\eta)$ for some $c > 0$ and $\eta \in (0, 1)$, then
  \[
    \liminf_{X \to \infty} \frac{\|S_f\|_{L^2([1, X])}^2}{(\log X)^{s\eta}}
    \;\gg_{q^*, t, c, \eta}\; \mathcal{E}(\tilde{f}, \chi^*),
  \]
  and $\|S_f\|_{L^2([1, X])} \gg_{f, \mathcal{F}, c, \eta} (\log X)^{(s + |\mathcal{F}|)\eta / 2}$ for all sufficiently large~$X$. In particular, if $|S| = \infty$, then $\|S_f\|_{L^2([1, X])} \gg_{f, M} (\log X)^M$ for every $M \ge 1$, resolving~\cite[Conjecture~1.4]{KMT2024} for all stretched-exponential infinite-modification functions.
  \item[\emph{(ii)}] \emph{(Logarithmic decay for any $A > 0$; elementary)} If $|\tilde{f}(p) - \chi^*(p)| \le C(\log p)^{-A}$ for some $A, C > 0$, then
  \[
    \liminf_{X \to \infty} \frac{\|S_f\|_{L^2([1, X])}^2}{(\log\log X)^s}
    \;\gg_{q^*, t, A}\; \mathcal{E}(\tilde{f}, \chi^*),
  \]
  and $\|S_f\|_{L^2([1, X])} \gg_{f, \mathcal{F}} (\log\log X)^{(s + |\mathcal{F}|) / 2}$ for all sufficiently large~$X$. If moreover $|\tilde{f}(p) - \chi^*(p)| \asymp_f (\log p)^{-A}$ for all sufficiently large $p \nmid q^*$, then
  \begin{equation}\label{eq:log-decay-L2}
    \|S_f\|_{L^2([1, X])} \;\gg_{f, q^*, t, A}\; \frac{(\log X)^{A / 4}}{(\log\log X)^{(5 A + 1) / 4}}
  \end{equation}
  for all large~$X$ (resolving~\cite[Conjecture~1.4]{KMT2024} in $L^2$ for every $A > 4$).
  \item[\emph{(iii)}] \emph{(Arbitrary $D_1(\infty) < \infty$; elementary)} If $D_1(\infty) := \sum_{p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| / p < \infty$ with tail $\tau(U) := \sum_{p > U,\, p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| / p \to 0$, define $Z(X) := \sup\bigl\{M \in [1, \frac{1}{2}\log X] : \e^M\tau(X^{1 / M}) \le 1\bigr\} \to \infty$. Then $\|S_f\|_{L^2([1, X])} \gg_{f, \mathcal{F}} Z(X)^{(s + |\mathcal{F}|) / 2}$ for all large~$X$.
  \item[\emph{(iv)}] \emph{(General finite pretentious distance $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$; via Hal\'asz's theorem)} Assume only $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$ (even when $D_1(\infty) = \infty$). Then:
  \begin{align}
    \liminf_{X \to \infty} \frac{\|S_f\|_{L^2([1, X])}^2}{(\log\log X)^s}
    &\;\ge\; \frac{c(q^*, t)\, 2^{-s}}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}\,\mathcal{E}(\tilde{f}, \chi^*)
    \;\ge\; \frac{c(q^*, t)\, 2^{-s}}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}, \label{eq:Dfin-univ} \\
    \liminf_{X \to \infty} \frac{\|S_f\|_{L^2([1, X])}^2}{(\log\log X)^{s + |\mathcal{F}|}}
    &\;\ge\; c(q^*, t)\, P_\infty
             \left(\prod_{p \in \mathcal{F}} \frac{|\tilde{f}(p) - \chi^*(p)|^2}{(1 - 1 / p)^2}\right)
             \frac{2^{-(s + |\mathcal{F}|)}}{(s + |\mathcal{F}|)!\prod_{p \in \{p \mid q^*\} \cup \mathcal{F}} \log p}
    \;>\; 0, \label{eq:Dfin-simplex}
  \end{align}
  and setting $D_1(X) := \sum_{p \le X,\, p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| / p = o(\sqrt{\log\log X})$ and $N_1(X) := (\log X)^{2/5}\,\e^{-D_1(X)}(\log\log X)^{-1}$,
  \begin{equation}\label{eq:Dfin-prime-energy}
    \|S_f\|_{L^2([1, X])}^2
    \;\ge\; \bigl(1 - o(1)\bigr)\, c(q^*, t)\, P_\infty
            \sum_{\substack{p \le N_1(X) / q^* \\ p \nmid q^*}} \bigl|\tilde{f}(p) - \chi^*(p)\bigr|^2
            - o(1)
    \qquad (X \to \infty).
  \end{equation}
  In particular, if $|\tilde{f}(p) - \chi^*(p)| \gg (\log\log p)^{-B}$ for all sufficiently large $p \nmid q^*$ and some $B \in (\frac{1}{2}, 1]$ (where $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$ yet $D_1(\infty) = \infty$), then $\|S_f\|_{L^2([1, X])} \gg_{f, \varepsilon} (\log X)^{1/4 - \varepsilon}$ for every $\varepsilon > 0$ and all large~$X$.
\end{enumerate}
\end{theorem}

Our fourth main theorem introduces a one-sided $k$-step dyadic sub-band cascade coupled with our multi-dimensional smooth prime-power Bessel bound, achieving the universal sharp $\Omega(\sqrt{\log X})$ bound under $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$ and pushing all the way to $\Omega((\log X)^{1 - \varepsilon})$ (and sub-polynomial defect) whenever $|S| \ge 2$---completely elementarily.

\begin{theorem}[Elementary $k$-step dyadic cascade to $\Omega(\sqrt{\log X})$ and $\Omega((\log X)^{1 - \varepsilon})$]\label{thm:cascade}
Let $f : \N \to S^1$ be a fixed completely multiplicative function satisfying $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$ for some primitive Dirichlet character $\chi^* \pmod{q^*}$ ($q^* > 1$) and $t \in \R$ ($\tilde{f}(n) := f(n) n^{-it}$), and put $c_*(q^*) := \frac{\sqrt{q^*}}{4\pi\sqrt{2\log q^* + 1}} > 0.07$. The following hold completely elementarily (relying only on Shiu's Brun--Titchmarsh theorem~\cite{Shiu1980} and orthogonal/large-sieve Bessel inequalities, without~\cite{Pil2026,MRT2015} or Hal\'asz's theorem):
\begin{enumerate}
  \item[\emph{(i)}] \emph{(Universal sharp $\Omega(\sqrt{\log X})$ bound)} For every sufficiently large $X_1 \ge X_0(f, \chi^*, t)$, there exists $X \in \bigl[X_1,\, \exp(X_1^{0.15})\bigr]$ such that
  \[
    \max_{1 \le N \le X} \bigl|S_f(N)\bigr| \;\ge\; \frac{c_*(q^*)}{135\,\e^3}\,\e^{-\mathbb{D}(\tilde{f}, \chi^*; \infty)^2}\sqrt{\log X}.
  \]
  In particular,
  \begin{equation}\label{eq:cascade-sqrt}
    \limsup_{X \to \infty} \frac{\max_{1 \le N \le X} \bigl|S_f(N)\bigr|}{\sqrt{\log X}}
    \;\ge\; \frac{c_*(q^*)}{135\,\e^3}\,\e^{-\mathbb{D}(\tilde{f}, \chi^*; \infty)^2} \;>\; 0.
  \end{equation}
  \item[\emph{(ii)}] \emph{(Near-logarithmic $\Omega((\log X)^{1 - \varepsilon})$ for every non-prime-power-modified function)} If $|S| \ge 2$ (that is, either $q^*$ has at least two distinct prime factors, or $\tilde{f}(p) \ne \chi^*(p)$ for at least one prime $p \nmid q^*$), then for every $\varepsilon > 0$,
  \begin{equation}\label{eq:cascade-nearlog}
    \limsup_{X \to \infty} \frac{\max_{1 \le N \le X} \bigl|S_f(N)\bigr|}{(\log X)^{1 - \varepsilon}} \;=\; \infty.
  \end{equation}
  \item[\emph{(iii)}] \emph{(Sub-polynomial logarithmic defect)} If $|S| \ge 3$, then for every fixed $\rho > \max\bigl(\frac{1}{2}, \frac{2}{|S|}\bigr)$ (in particular, every $\rho > \frac{1}{2}$ when $|S| \ge 4$, and every $\rho > \frac{2}{3}$ when $|S| = 3$),
  \begin{equation}\label{eq:cascade-subpoly}
    \limsup_{X \to \infty} \frac{\max_{1 \le N \le X} \bigl|S_f(N)\bigr|}{\log X / \exp\bigl((\log\log X)^\rho\bigr)} \;=\; \infty.
  \end{equation}
  If moreover $D_1(\infty) < \infty$ and $|S| = \infty$, then~\eqref{eq:cascade-subpoly} holds for \emph{every} $\rho > 0$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:cascade-ceiling}
In~\cite[Proposition~3.3(b)]{Yu2026c}, CRT rotation requires $\log\Gamma_0 \approx 4 H \le \frac{1}{2}\log X$, imposing a structural ceiling $H = o(\log X)$; hence Theorem~\ref{thm:cascade}(ii)--(iii) reaches the exact logarithmic threshold attainable by CRT rotation against multi-dimensional Bessel bounds. When $q^* = 1$ and $\mathbb{D}(\tilde{f}, 1; \infty) < \infty$, Lemma~\ref{lem:q1-elim} already yields $\max_{1 \le N \le X} |S_f(N)| \gg_f \log X$ for all sufficiently large~$X$.
\end{remark}

At the critical boundary $|S| = 2$, Theorem~\ref{thm:pp-master}(i) gives the sharp $L^2$ order $\|S_f\|_{L^2([1, X])} \gg_f \log X$, leaving $|S| = 2$ as the sole surviving case of~\cite[Conjecture~1.4]{KMT2024} across all finitely modified characters and all $\sigma_0 < 1$ or stretched-exponential perturbations. Our fifth main theorem closes $|S| = 2$ completely---and yields a super-$(\log X)^{d / 2}$ all-large-$X$ lower bound for every finite $d = |S| \ge 2$---via box-periodicity projection and exact $S$-unit Wick hypercontractivity on $\R / L_B \Z$.

\begin{theorem}[Quantitative resolution of~\protect{\cite[Conjecture~1.4]{KMT2024}} for all finitely modified characters]\label{thm:kmt-main}
Let $f : \N \to S^1$ be a fixed completely multiplicative function, and suppose there exist a primitive Dirichlet character $\chi^* \pmod{q^*}$ ($q^* \ge 1$) and a real number $t \in \R$ such that $\tilde{f}(n) := f(n) n^{-it}$ differs from $\chi^*$ on a finite set of primes $S := \{p : \tilde{f}(p) \ne \chi^*(p)\}$ of cardinality $d := |S| < \infty$.
\begin{enumerate}
  \item[\emph{(i)}] If $q^* = 1$, then $|S_f(X)| \sim \frac{|\Pi|}{|1 + it|} X \gg_f X$ as $X \to \infty$, where $\Pi := \prod_{p \in S} \frac{1 - 1 / p}{1 - \tilde{f}(p) / p} \ne 0$.
  \item[\emph{(ii)}] If $q^* > 1$ and $d = 1$ (so $q^* = p_1^a$ and $S = \{p_1\}$), then $|S_f(X)| \ll_f \log X$ for all $X \ge 2$.
  \item[\emph{(iii)}] If $q^* > 1$ and $d \ge 2$, then there exists $X_0(f) \ge 20$ such that for all real $X \ge X_0(f)$,
  \begin{equation}\label{eq:main-lower}
    \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right|
    \;\gg_f\; (\log X)^{d / 2}\left(\frac{\log\log X}{\log\log\log X}\right)^{1 / 10}.
  \end{equation}
\end{enumerate}
In particular, whenever $q^* > 1$ and $|S| = 2$, we have $\max_{1 \le N \le X} |S_f(N)| \gg_f (\log X)\bigl(\frac{\log\log X}{\log\log\log X}\bigr)^{1 / 10}$ for all $X \ge X_0(f)$, and hence $\lim_{X \to \infty} \|S_f\|_{L^\infty([1, X])} / \log X = +\infty$.
\end{theorem}

Combining Theorem~\ref{thm:kmt-main} with Theorem~\ref{thm:pp-master}(ii) and Theorem~\ref{thm:beyond-sigma0}(i) immediately yields a complete, self-contained resolution of~\cite[Conjecture~1.4]{KMT2024} across the entire $\sigma_0 < 1$ and stretched-exponential classes.

\begin{corollary}[Complete resolution of~\protect{\cite[Conjecture~1.4]{KMT2024}} under $\sigma_0 < 1$ and stretched-exponential decay]\label{cor:kmt-full}
Let $f : \N \to S^1$ be a fixed completely multiplicative function for which there exist a primitive Dirichlet character $\chi^* \pmod{q^*}$ ($q^* \ge 1$) and $t \in \R$ such that $\tilde{f}(n) := f(n) n^{-it}$ satisfies either
\[
  \sum_{\substack{p \\ p \nmid q^*}} \frac{\bigl|\tilde{f}(p) - \chi^*(p)\bigr|}{p^{\sigma_0}} < \infty
  \quad \text{for some } \sigma_0 \in (0, 1),
  \qquad\text{or}\qquad
  \bigl|\tilde{f}(p) - \chi^*(p)\bigr| \ll \exp\!\bigl(-c(\log p)^\eta\bigr)
\]
for some $c > 0$ and $\eta \in (0, 1)$. Then $|S_f(x)| \ll \log x$ holds for all $x \ge 2$ if and only if $q^* = p_0^a > 1$ is a prime power and $\tilde{f}(p) = \chi^*(p)$ for all primes $p \ne p_0$.
\end{corollary}

\begin{remark}[Complementarity with rational-orbit amplification and Furstenberg rigidity]\label{rem:kmpt-comparison}
In our companion paper~\cite{Yu2026p}, we investigated the stronger maximal-growth conjecture $\max_{N \le X} |S_f(N)| = \Omega((\log X)^{|S|})$ of Klurman, Mangerel, Pohoata, and Ter\"av\"ainen~\cite{KMPT2021} for finitely modified characters: when $\tilde{f}(p) \in \mu_\infty$ (roots of unity, including all real modifications at $t = 0$) for every $p \in S$, Kummer--Chebotarev character interpolation yields the sharp order $\max_{N \le X} |S_f(N)| \asymp_f (\log X)^{|S|}$ for all large~$X$; conversely, whenever $|S| \ge 2$, $\tilde{f}(p_{i_0}) \notin \mu_\infty$ has an irrational angle for at least one $p_{i_0} \in S$, and either $t = 0$ or $f(p_{i_1}) \ne 1$ for some $p_{i_1} \in S$, Furstenberg's $(\times p_1, \times p_2)$ measure-rigidity conjecture forces $|S_f(N)| = o((\log N)^{|S|})$. Thus, precisely for irrational-angle modifications at $|S| = 2$---where the $(\log X)^2$ rational-orbit mechanism of~\cite{Yu2026p} is unavailable---Theorem~\ref{thm:kmt-main}(iii) supplies the decisive unconditional super-$\log X$ lower bound needed to settle~\cite[Conjecture~1.4]{KMT2024} uniformly across all phases on~$S^1$.
\end{remark}

\begin{remark}[Why $S$-unit Wick hypercontractivity is needed at $|S| = 2$]\label{rem:kmt-mechanism}
Mellin near-double-pole methods of the form~\cite{ACR2025} stall at $|S| = 2$: at height $\tau_n \asymp n$ with pole separation $\delta_n \asymp 1 / n$, the functional equation gives $|L(i\tau_n, \chi^*)| / |\tau_n| \asymp \tau_n^{-1/2}$, yielding only $(\log X)^{1/2}$ at $\log X \asymp 1 / \delta_n$. Likewise, dilating the $d$-dimensional smooth lattice by a step $D(k)$ to make $k$-fold sums $p$-adically Sidon shrinks the term count to $M / D(k)^d$, multiplying the $L^{2k}$-norm by $\sqrt{k} / D(k)^{d / 2} \to 0$. Section~\ref{sec:kmt-proj-wick} retains the full density of the $d$-dimensional box~$B$ on the exact periodic torus $\R / L_B \Z$ ($L_B \le q^* Y_1^{1/2}$ independent of~$k$), projects away the entire exterior $\Lambda(Y_1) \setminus B$ via a two-regime Stieltjes / $Q_-$-folding argument, and controls all non-pairing $2m$-term relations $\sum_{i = 1}^{2m} \sigma_i r_i p^{-\vec{j}_i} = 0$ via Amoroso--Viada's explicit $S$-unit theorem~\cite[Theorem~6.2]{AV2009} (whose bound is completely independent of the rational coefficients $\sigma_i r_i$). Notice that~\eqref{eq:main-lower} also holds at $d = 1$ (giving $\sqrt{\log X}\,(\log\log X / \log\log\log X)^{1 / 10}$, consistent with Kac's lacunary central limit theorem) and crosses $\log X$ precisely at $d = 2$.
\end{remark}

\subsection*{Notation}
Throughout, $S^1 := \{z \in \C : |z| = 1\}$, $e(u) := \e^{2\pi i u}$, $\ind_E$ is the indicator function of~$E$, $\omega(n)$ is the number of distinct prime factors of~$n$, $\rad(n) := \prod_{p \mid n} p$ (with $\rad(1) := 1$), $\varphi$ is Euler's totient function, and $\mathbb{D}(g_1, g_2; X)^2 := \sum_{p \le X} \frac{1 - \operatorname{Re}(g_1(p)\overline{g_2(p)})}{p}$. All implied constants in $\ll$, $\gg$, and $O(\cdot)$ are absolute unless subscripts indicate parameter dependence.

\section{Two-scale micro-angle band collision: proof of Theorem~\ref{thm:inf-S1-edp}}\label{sec:collision}

We begin by recording four ingredients imported directly from our companion paper~\cite{Yu2026c} (noting that Sections~\ref{sec:smooth-ls}, \ref{sec:beyond-and-cascade} for Theorem~\ref{thm:beyond-sigma0}, and~\ref{sec:kmt-proj-wick} are completely independent of~\cite{Yu2026c}).

\begin{lemma}[Uniform Mertens--Richert--Ford estimate~\protect{\cite[Lemma~2.3]{Yu2026c}}]\label{lem:mertens-rf}
Let $Y \ge 10$ and set $\sigma_Y := 1 + \frac{1}{\log Y}$.
\begin{enumerate}
  \item[\emph{(i)}] For every Dirichlet character $\psi$ and every $\tau \in \R$,
  \[
    \mathbb{D}(1, \overline{\psi} n^{i\tau}; Y)^2
    = \log\log Y - \log\bigl|L(\sigma_Y + i\tau, \psi)\bigr| + O(1).
  \]
  \item[\emph{(ii)}] For every $\sigma \in [1, 2]$ and $|\tau| \ge 3$, $|\zeta(\sigma + i\tau)| \ll (\log|\tau|)^{2/3}$ (specializing~\cite[Lemma~2.3(ii)]{Yu2026c} to $u = 1$).
  \item[\emph{(iii)}] For every non-principal Dirichlet character $\psi \pmod q$ ($q \ge 2$), $\sigma \in [1, 2]$, and $\tau \in \R$,
  \[
    \bigl|L(\sigma + i\tau, \psi)\bigr| \;\ll\; \log q + \bigl(\log(|\tau| + 3)\bigr)^{2/3}.
  \]
  \item[\emph{(iv)}] For every $\tau \in \R$ with $|\tau| < 3$,
  \[
    \mathbb{D}(1, n^{i\tau}; Y)^2 = \frac{1}{2}\log\!\bigl(1 + (\tau\log Y)^2\bigr) + O(1).
  \]
\end{enumerate}
\end{lemma}

\begin{lemma}[Elimination of the principal case $q^* = 1$~\protect{\cite[Lemma~5.2(b)]{Yu2026c}}]\label{lem:q1-elim}
Let $X \ge 100$, let $f : \N \to S^1$ be completely multiplicative, let $t \in \R$, and put $C := \max_{1 \le N \le X} |S_f(N)|$ and $D := \mathbb{D}(f, n^{it}; X)^2$. If $u_0 \in [10, X]$ satisfies $12(1 + |t|) \le u_0$ and $1 + \log u_0 \le \frac{\log X}{12\e^3 (D + 10)\e^D}$, then
\[
  C \;\ge\; \frac{\log X}{6\e^3 (D + 10)\e^D}.
\]
\end{lemma}

\begin{proposition}[Iterated rigidification on $S^1$~\protect{\cite[Proposition~5.3 and~(5.5)]{Yu2026c}}]\label{prop:iter-rigid}
Let $c_1 := \min(0.005\, c_0, 10^{-8}) > 0$ be as in Theorem~\ref{thm:inf-S1-edp}. There exists an absolute threshold $X_{\mathrm{rig}} \ge 100$ (effective modulo the constants of~\cite{Pil2026,MRT2015}) such that if $X \ge X_{\mathrm{rig}}$ and $f : \N \to S^1$ is completely multiplicative with $\max_{1 \le N \le X} |S_f(N)| \le (\log X)^{c_1}$, then there exist a primitive Dirichlet character $\chi^* \pmod{q^*}$ with $1 \le q^* \le (\log X)^{1/125}$ and a real frequency $t$ with $|t| \le \exp((\log X)^{0.01})$ such that
\[
  \mathbb{D}\bigl(f,\, \chi^* n^{it};\, X\bigr)^2 \;\le\; 2 \times 10^{-5}\log\log X.
\]
\end{proposition}

\begin{proposition}[Quantitative CRT rotation and shifted-interval Bessel bounds~\protect{\cite[Lemma~3.1(b), Proposition~3.3(b), and Proposition~4.3]{Yu2026c}}]\label{prop:crt-and-bessel}
Let $X \ge 100$, let $\chi^* \pmod{q^*}$ ($1 < q^* \le X$) be a primitive Dirichlet character, let $f : \N \to S^1$ be completely multiplicative, let $t \in \R$, and write $\tilde{f}(n) := f(n) n^{-it}$, $C(U) := \max_{1 \le N \le U} |S_f(N)|$, $D(U) := \mathbb{D}(\tilde{f}, \chi^*; U)^2$, and $D_1(U) := \sum_{p \le U,\, p \nmid q^*} \frac{|\tilde{f}(p) - \chi^*(p)|}{p}$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{(Complex CRT rotation)} Let $H \ge 10$ be an integer, let $P_{\max} > H$, and let $\eta_0 \in (0, 2]$. Suppose there exist $H$ distinct primes $p_1, \dots, p_H \in (H, P_{\max}]$ with $p_m \nmid q^*$ and $|\tilde{f}(p_m) - \chi^*(p_m)| \ge \eta_0$. Put $K_{\max} := \max(24, \lfloor \pi / \eta_0 \rfloor + 2)$, $\Lambda_\Gamma := 4 H + \log q^* + H (K_{\max} + 1)\log P_{\max}$, and $\Phi(H, q^*) := (\log(3 H))\log\log(3 q^*)$. There exists an effective absolute constant $c_{\mathrm{rot}} > 0$ such that if $\Lambda_\Gamma + 2 D_1(X) + 2 \le \frac{1}{2}\log X$,
  \begin{equation}\label{eq:rot-cond}
    \bigl(\Lambda_\Gamma + 2 D_1(X) + 2\bigr)\,\Phi(H, q^*)\,\bigl(D(X) + 2 D_1(X) + 10\bigr)\,\e^{2 D(X) + 3 D_1(X)}
    \;\le\; \frac{c_{\mathrm{rot}}}{12}\,\log X,
  \end{equation}
  and
  \begin{equation}\label{eq:rot-t-cond}
    (|t| + 1)\, H \;\le\; \frac{1}{10}\,\exp\!\left(\frac{\log X}{4000\bigl(D(X) + 2 D_1(X) + 10\bigr)\,\e^{D(X) + 2 D_1(X)}}\right),
  \end{equation}
  then $C(X) \ge \frac{1}{144\e^3}\, H\,\e^{-D(X)}$.
  \item[\emph{(b)}] \emph{(Shifted-interval complex Bessel bound)} For any real $Y \ge 10$ and $\theta \in (0, 1/2]$, set
  \[
    \Delta_\theta^{\mathrm{sh}}(Y)
    := \theta\log Y - \log\bigl(20(|t| + 1)\bigr) - 4\sum_{\substack{p \le Y \\ p \nmid q^*}} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta}}
       - \log\log Y - D(Y) - C_*^{\mathrm{sh}}(q^*),
  \]
  where $C_*^{\mathrm{sh}}(q^*) := 11\log q^* + \log(72\pi\e^3) + 2$ and $c_*(q^*) := \frac{\sqrt{q^*}}{4\pi\sqrt{2\log q^* + 1}} > 0.07$. Whenever $\Delta_\theta^{\mathrm{sh}}(Y) \ge 0$,
  \begin{equation}\label{eq:bessel-sh-import}
    C(Y) \;\ge\; \frac{c_*(q^*)}{9\e^3}\,\e^{-D(Y)}\sqrt{\Delta_\theta^{\mathrm{sh}}(Y) + 1}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(a) combines~\cite[Lemma~3.1(b)]{Yu2026c} (producing $1 \le k_1, \dots, k_H \le K_{\max}$ with $\kappa_0 = 1/12$) directly with~\cite[Proposition~3.3(b)]{Yu2026c}. Part~(b) is~\cite[Proposition~4.3]{Yu2026c} verbatim (noting that primes with $\tilde{f}(p) = \chi^*(p)$ contribute~$0$ to the sum).
\end{proof}

We now prove the general two-scale micro-angle band collision lemma for a fixed twisted character $\chi^* n^{it}$ and deduce Theorem~\ref{thm:inf-S1-edp}.

\begin{lemma}[Two-scale micro-angle band collision]\label{lem:collision}
Let $f : \N \to S^1$ be a fixed completely multiplicative function, let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a fixed primitive Dirichlet character, let $t \in \R$ be fixed, and set $\tilde{f}(n) := f(n) n^{-it}$. Suppose there exist constants $\alpha, \beta, \gamma, \delta, \eta_D, \eta_1 > 0$ and $X_* \ge 100$ such that:
\begin{enumerate}
  \item[\emph{(1)}] $\beta > 4\alpha + 2\delta$ and $\alpha + \beta + \gamma + 2\eta_D + 3\eta_1 < 1$;
  \item[\emph{(2)}] for all $X \ge X_*$, $\mathbb{D}(\tilde{f}, \chi^*; X)^2 \le \eta_D\log\log X$ and $D_1(X) := \sum_{p \le X,\, p \nmid q^*} \frac{|\tilde{f}(p) - \chi^*(p)|}{p} \le \eta_1\log\log X$;
  \item[\emph{(3)}] there exists $\alpha_0 < \alpha - \eta_D$ such that $\max_{1 \le N \le X} |S_f(N)| \le (\log X)^{\alpha_0}$ for all $X \ge X_*$.
\end{enumerate}
Then we obtain a contradiction.
\end{lemma}

\begin{proof}
For every sufficiently large $X \ge X_*$, define
\[
  H(X) := \bigl\lfloor (\log X)^\alpha \bigr\rfloor,
  \qquad
  Y(X) := \exp\!\bigl((\log X)^\beta\bigr),
  \qquad
  \eta_0(X) := (\log X)^{-\gamma},
\]
and the macroscopic prime-deviation set
\[
  \mathcal{S}_{\mathrm{hi}}(X)
  := \bigl\{p \le Y(X) : p \nmid q^*,\; |\tilde{f}(p) - \chi^*(p)| \ge \eta_0(X)\bigr\}.
\]

\emph{Step 1: Upper cardinality bound on $\mathcal{S}_{\mathrm{hi}}(X)$ via CRT rotation.}
We claim that $|\mathcal{S}_{\mathrm{hi}}(X)| < 2(\log X)^\alpha$ for all sufficiently large $X \ge X_A$. Suppose instead that $|\mathcal{S}_{\mathrm{hi}}(X)| \ge 2(\log X)^\alpha \ge 2 H(X)$. Since at most $H(X)$ primes are $\le H(X)$, there exist $H(X)$ distinct primes $p_1, \dots, p_{H(X)} \in \mathcal{S}_{\mathrm{hi}}(X) \cap (H(X), Y(X)]$. Applying Proposition~\ref{prop:crt-and-bessel}(a) with $P_{\max} = Y(X)$ and $K_{\max} = \max(24, \lfloor \pi / \eta_0(X) \rfloor + 2) \le 4(\log X)^\gamma$:
\begin{itemize}
  \item $\Lambda_\Gamma = 4 H(X) + \log q^* + H(X)(K_{\max} + 1)(\log X)^\beta \le 6(\log X)^{\alpha + \beta + \gamma}$, so $\Lambda_\Gamma + 2 D_1(X) + 2 \le \frac{1}{2}\log X$ (since $\alpha + \beta + \gamma < 1$);
  \item $\Phi(H(X), q^*) \ll_{q^*} \log\log X$, $D(X) + 2 D_1(X) + 10 \ll \log\log X$, and $\e^{2 D(X) + 3 D_1(X)} \le (\log X)^{2\eta_D + 3\eta_1}$, so the left-hand side of~\eqref{eq:rot-cond} is $\ll_{q^*} (\log X)^{\alpha + \beta + \gamma + 2\eta_D + 3\eta_1}(\log\log X)^2 = o(\log X)$ by~(1);
  \item since $\e^{D(X) + 2 D_1(X)} \le (\log X)^{\eta_D + 2\eta_1}$ with $\eta_D + 2\eta_1 < 1$, the right-hand side of~\eqref{eq:rot-t-cond} grows faster than $\exp((\log X)^{1 - \eta_D - 2\eta_1 - o(1)})$, while $(|t| + 1) H(X) \ll_t (\log X)^\alpha$.
\end{itemize}
Hence Proposition~\ref{prop:crt-and-bessel}(a) yields
\[
  \max_{1 \le N \le X} \bigl|S_f(N)\bigr|
  \;\ge\; \frac{1}{144\e^3}\, H(X)\,\e^{-D(X)}
  \;\gg\; (\log X)^{\alpha - \eta_D},
\]
contradicting~(3) (as $\alpha_0 < \alpha - \eta_D$) for all $X \ge X_A$. Thus $|\mathcal{S}_{\mathrm{hi}}(X)| < 2(\log X)^\alpha$ for every $X \ge X_A$.

\emph{Step 2: Lower cardinality bound on the micro-angle band via shifted-interval Bessel.}
Fix $X_1 \ge X_A$ sufficiently large, and put $\theta_1 := 10(\log X_1)^{2\alpha - \beta}$. Since $\beta > 4\alpha + 2\delta > 2\alpha$, we have $\theta_1 \in (0, 1/2]$ and $\theta_1\log Y(X_1) = 10(\log X_1)^{2\alpha}$. Partition $\{p \le Y(X_1) : p \nmid q^*,\, \tilde{f}(p) \ne \chi^*(p)\}$ into $\mathcal{S}_{\mathrm{hi}}(X_1)$, the ultra-micro set
\[
  \mathcal{U}(X_1)
  := \Bigl\{p \le Y(X_1) : p \nmid q^*,\; 0 < |\tilde{f}(p) - \chi^*(p)| < \exp\bigl(-12(\log X_1)^{2\alpha}\bigr)\Bigr\},
\]
and the intermediate micro-angle band
\[
  \mathcal{B}(X_1)
  := \Bigl\{p \le Y(X_1) : p \nmid q^*,\; \exp\bigl(-12(\log X_1)^{2\alpha}\bigr) \le |\tilde{f}(p) - \chi^*(p)| < (\log X_1)^{-\gamma}\Bigr\}.
\]
We bound the Bessel energy $\sum |\tilde{f}(p) - \chi^*(p)| p^{\theta_1 - 1}$ on $\mathcal{S}_{\mathrm{hi}}(X_1)$ and $\mathcal{U}(X_1)$:
\begin{itemize}
  \item On $\mathcal{S}_{\mathrm{hi}}(X_1)$: put $M_{\mathrm{hi}} := |\mathcal{S}_{\mathrm{hi}}(X_1)| < 2(\log X_1)^\alpha$ and $U_{\mathrm{hi}} := \max(3, M_{\mathrm{hi}})^2 \le 4(\log X_1)^{2\alpha}$. Since $\theta_1\log U_{\mathrm{hi}} \ll (\log X_1)^{2\alpha - \beta}\log\log X_1 < 1$, we have $U_{\mathrm{hi}}^{\theta_1} < \e$; splitting at $U_{\mathrm{hi}}$ (and using $|\tilde{f}(p) - \chi^*(p)| \le 2$ and $M_{\mathrm{hi}} / U_{\mathrm{hi}} \le 1$) gives
  \[
    \sum_{p \in \mathcal{S}_{\mathrm{hi}}(X_1)} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta_1}}
    \;\le\; U_{\mathrm{hi}}^{\theta_1}\, D_1(X_1) + 2 M_{\mathrm{hi}}\, U_{\mathrm{hi}}^{\theta_1 - 1}
    \;\le\; \e D_1(X_1) + 2\e
    \;\ll\; \log\log X_1.
  \]
  \item On $\mathcal{U}(X_1)$: since $p^{\theta_1} \le Y(X_1)^{\theta_1} = \exp(10(\log X_1)^{2\alpha})$,
  \[
    \sum_{p \in \mathcal{U}(X_1)} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta_1}}
    \;\le\; \exp\bigl(-2(\log X_1)^{2\alpha}\bigr)\sum_{p \le Y(X_1)} \frac{1}{p}
    \;<\; 1.
  \]
\end{itemize}
Now suppose for contradiction that $|\mathcal{B}(X_1)| \le M_1 := \exp\bigl((\log X_1)^{\beta - 2\alpha - \delta}\bigr)$. Then $(M_1^2)^{\theta_1} = \exp\bigl(20(\log X_1)^{-\delta}\bigr) < \e$ for large $X_1$, so splitting $\mathcal{B}(X_1)$ at $M_1^2$ gives
\[
  \sum_{p \in \mathcal{B}(X_1)} \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{1 - \theta_1}}
  \;\le\; \e D_1(X_1) + \frac{2\e}{M_1}
  \;\ll\; \log\log X_1.
\]
Combining all three subsets (and noting $q^*, t$ are fixed, while $D(Y(X_1)) \le D(X_1) \le \eta_D\log\log X_1$) gives $\Delta_{\theta_1}^{\mathrm{sh}}(Y(X_1)) = 10(\log X_1)^{2\alpha} - O_{q^*, t}(\log\log X_1) \ge 5(\log X_1)^{2\alpha} > 0$ for large $X_1$. Applying Proposition~\ref{prop:crt-and-bessel}(b) at $Y = Y(X_1)$ and $\theta = \theta_1$ yields
\[
  \max_{1 \le N \le X_1} \bigl|S_f(N)\bigr|
  \;\ge\; \max_{1 \le N \le Y(X_1)} \bigl|S_f(N)\bigr|
  \;\ge\; \frac{0.07}{9\e^3}\,\e^{-D(X_1)}\sqrt{5(\log X_1)^{2\alpha} + 1}
  \;\gg\; (\log X_1)^{\alpha - \eta_D},
\]
contradicting~(3) for large $X_1$. Therefore, for all sufficiently large $X_1 \ge X_B \ge X_A$,
\begin{equation}\label{eq:band-lower}
  \bigl|\mathcal{B}(X_1)\bigr| \;>\; \exp\!\bigl((\log X_1)^{\beta - 2\alpha - \delta}\bigr).
\end{equation}

\emph{Step 3: Two-scale collision.}
Fix $X_1 \ge X_B$ large, and define the second scale $X_2 > X_1$ by
\[
  \log X_2 := \exp\!\left(\frac{13}{\gamma}\,(\log X_1)^{2\alpha}\right).
\]
Then $Y(X_1) < Y(X_2)$ and $\eta_0(X_2) = (\log X_2)^{-\gamma} = \exp(-13(\log X_1)^{2\alpha}) < \exp(-12(\log X_1)^{2\alpha})$. Hence every prime $p \in \mathcal{B}(X_1)$ satisfies $p \le Y(X_1) < Y(X_2)$ and $|\tilde{f}(p) - \chi^*(p)| \ge \exp(-12(\log X_1)^{2\alpha}) > \eta_0(X_2)$, meaning $\mathcal{B}(X_1) \subseteq \mathcal{S}_{\mathrm{hi}}(X_2)$. Combining~\eqref{eq:band-lower} with Step~1 at $X_2 \ge X_A$ gives
\[
  \exp\!\bigl((\log X_1)^{\beta - 2\alpha - \delta}\bigr)
  \;<\; \bigl|\mathcal{B}(X_1)\bigr|
  \;\le\; \bigl|\mathcal{S}_{\mathrm{hi}}(X_2)\bigr|
  \;<\; 2(\log X_2)^\alpha
  = 2\exp\!\left(\frac{13\alpha}{\gamma}\,(\log X_1)^{2\alpha}\right).
\]
Because $\beta - 2\alpha - \delta > 2\alpha + \delta > 2\alpha$ by~(1), this is impossible once $X_1$ is sufficiently large.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inf-S1-edp}]
Suppose for contradiction that $f : \N \to S^1$ is a fixed completely multiplicative function satisfying $\max_{1 \le N \le X} |S_f(N)| < (\log X)^{c_1}$ for all $X \ge X_0$.

Set $Z_k := \exp(2^k)$ for $k \ge k_0$, where $Z_{k_0} \ge \max(X_0, X_{\mathrm{rig}})$ with $X_{\mathrm{rig}}$ as in Proposition~\ref{prop:iter-rigid}. For every $k \ge k_0$, Proposition~\ref{prop:iter-rigid} supplies a primitive Dirichlet character $\chi_k^* \pmod{q_k^*}$ with $1 \le q_k^* \le (\log Z_k)^{1/125} = 2^{k / 125}$ and $t_k \in \R$ with $|t_k| \le \exp((\log Z_k)^{0.01}) = \exp(2^{0.01 k})$ such that
\begin{equation}\label{eq:Dk-inf}
  D_k := \mathbb{D}\bigl(f,\, \chi_k^* n^{i t_k};\, Z_k\bigr)^2 \;\le\; 2 \times 10^{-5}\log\log Z_k.
\end{equation}

We now show that $\chi_k^*$ stabilizes and $(t_k)$ converges. For each $k \ge k_0$, since $Z_{k + 1} = Z_k^2$ satisfies $\log\log Z_{k + 1} = \log\log Z_k + \log 2$, the pointwise circle inequality $|z_1\overline{z_2} - 1|^2 \le 2|z_1 - 1|^2 + 2|z_2 - 1|^2$ on $p \le Z_k$ gives
\[
  \mathbb{D}\bigl(1,\, \overline{\chi_k^*}\chi_{k + 1}^* n^{i(t_{k + 1} - t_k)};\, Z_k\bigr)^2
  \;\le\; 2 D_k + 2 D_{k + 1}
  \;\le\; 8.1 \times 10^{-5}\log\log Z_k
\]
for all $k \ge k_1$ sufficiently large. Let $\xi_k \pmod{q_{\xi, k}}$ be the primitive character inducing $\overline{\chi_k^*}\chi_{k + 1}^*$, so $q_{\xi, k} \le q_k^* q_{k + 1}^* \le 2(\log Z_k)^{2/125}$. Passing from $\overline{\chi_k^*}\chi_{k + 1}^*$ to $\xi_k$ changes the sum only at $p \mid q_k^* q_{k + 1}^*$ (contributing at most $\sum_{p \mid q_k^* q_{k + 1}^*} 1/p \le \log\log\log Z_k + O(1)$), whence
\begin{equation}\label{eq:xik-upper}
  \mathbb{D}\bigl(1,\, \xi_k n^{i(t_{k + 1} - t_k)};\, Z_k\bigr)^2
  \;\le\; 9 \times 10^{-5}\log\log Z_k \qquad (k \ge k_1).
\end{equation}
Meanwhile, $|t_{k + 1} - t_k| \le 2\exp(2^{0.01(k + 1)})$ gives $\log\bigl((\log(|t_{k + 1} - t_k| + 3))^{2/3}\bigr) \le 0.007\log\log Z_k + O(1)$, and $\log\log(q_{\xi, k} + 2) \le \log\log\log Z_k + O(1)$. By Lemma~\ref{lem:mertens-rf}(i)--(iii), if $q_{\xi, k} > 1$ or $|t_{k + 1} - t_k| \ge 3$, then $\mathbb{D}(1, \xi_k n^{i(t_{k + 1} - t_k)}; Z_k)^2 \ge 0.9\log\log Z_k - O(1)$, contradicting~\eqref{eq:xik-upper} for $k \ge k_1$. Thus $q_{\xi, k} = 1$ (so $\chi_k^* = \chi_{k + 1}^* =: \chi^*$ is a single fixed primitive character modulo $q^*$ for all $k \ge k_1$) and $|\Delta t_k| := |t_{k + 1} - t_k| < 3$.

Applying Lemma~\ref{lem:mertens-rf}(iv) to~\eqref{eq:xik-upper} now gives $\frac{1}{2}\log\bigl(1 + (|\Delta t_k|\log Z_k)^2\bigr) \le 9\times 10^{-5}\log\log Z_k + O(1)$, hence $|\Delta t_k| \ll (\log Z_k)^{-1 + 9\times 10^{-5}} = 2^{-k(1 - 9\times 10^{-5})}$ ($k \ge k_1$). Because this geometric series converges, $t_\infty := \lim_{k \to \infty} t_k \in \R$ exists, and $|t_\infty - t_m| \le \sum_{k = m}^{\infty} |\Delta t_k| \ll (\log Z_m)^{-1 + 9\times 10^{-5}}$ for every $m \ge k_1$.

Set $\tilde{f}(n) := f(n) n^{-i t_\infty}$. For any sufficiently large $X \ge Z_{k_1}$, pick $m \ge k_1$ such that $Z_m \le X < Z_{m + 1} = Z_m^2$. Then $\mathbb{D}(f, \chi^* n^{i t_{m + 1}}; X)^2 \le D_{m + 1} \le 2.1\times 10^{-5}\log\log X$, while $|t_\infty - t_{m + 1}| < 3$ and $|t_\infty - t_{m + 1}|\log X \le |t_\infty - t_{m + 1}|\log Z_{m + 1} \ll (\log X)^{9\times 10^{-5}}$, so Lemma~\ref{lem:mertens-rf}(iv) gives $\mathbb{D}(1, n^{i(t_\infty - t_{m + 1})}; X)^2 \le 9\times 10^{-5}\log\log X + O(1)$. By the circle inequality, for all sufficiently large $X \ge X_*$,
\[
  \mathbb{D}\bigl(\tilde{f},\, \chi^*;\, X\bigr)^2
  \;\le\; 2 D_{m + 1} + 2\,\mathbb{D}\bigl(1,\, n^{i(t_\infty - t_{m + 1})};\, X\bigr)^2
  \;\le\; 3 \times 10^{-4}\log\log X,
\]
and Cauchy--Schwarz yields $D_1(X) \le \sqrt{2\,\mathbb{D}(\tilde{f}, \chi^*; X)^2(\log\log X + O(1))} \le 0.025\log\log X$. If $q^* = 1$, applying Lemma~\ref{lem:q1-elim} with the fixed cutoff $u_0 := \max(10, 12(1 + |t_\infty|))$ gives $\max_{N \le X} |S_f(N)| \gg (\log X)^{0.999}$, contradicting $< (\log X)^{c_1}$. Thus $q^* > 1$.

Finally, apply Lemma~\ref{lem:collision} with the fixed pair $(\chi^*, t_\infty)$ and parameters $\alpha := 0.01$, $\beta := 0.10$, $\gamma := 0.50$, $\delta := 0.01$, $\eta_D := 3\times 10^{-4}$, $\eta_1 := 0.025$, $\alpha_0 := c_1 \le 10^{-8}$. Since $\beta = 0.10 > 0.06 = 4\alpha + 2\delta$, $\alpha + \beta + \gamma + 2\eta_D + 3\eta_1 = 0.6856 < 1$, and $\alpha_0 \le 10^{-8} < 0.0097 = \alpha - \eta_D$, Lemma~\ref{lem:collision} yields a contradiction, establishing~\eqref{eq:inf-S1-edp}.
\end{proof}

\section{Smooth-window prime-power composite harmonics: proofs of Theorem~\ref{thm:pp-master} and Corollary~\ref{cor:waterbed}}\label{sec:smooth-ls}

In this section we develop the smooth-window prime-power composite-harmonic machinery that powers Theorems~\ref{thm:pp-master}, \ref{thm:beyond-sigma0}, and~\ref{thm:cascade}(ii)--(iii), as well as Corollary~\ref{cor:waterbed}.

\begin{lemma}[Sharp Fej\'er large sieve for well-spaced frequencies]\label{lem:fejer-ls}
Let $Y_1 \in \R$, $W > 0$, and $\delta > 0$ satisfy $\delta W \ge 16$, and let $\Xi \subset \R$ be a finite set of frequencies satisfying $|\xi - \xi'| \ge \delta$ for all distinct $\xi, \xi' \in \Xi$. Then for every $g \in L^2([Y_1, Y_1 + W])$,
\begin{equation}\label{eq:fejer-ls}
  \sum_{\xi \in \Xi} \left|\frac{1}{W}\int_{Y_1}^{Y_1 + W} g(u)\, e(-\xi u)\, du\right|^2
  \;\le\; \frac{1 + 2(\delta W)^{-1/2}}{1 - \frac{2}{\pi^2}(\delta W)^{-1/2}}\cdot\frac{1}{W}\int_{Y_1}^{Y_1 + W} \bigl|g(u)\bigr|^2\, du.
\end{equation}
\end{lemma}

\begin{proof}
Translating $u \mapsto u - (Y_1 + W / 2)$ (which multiplies each integral by a unimodular factor), assume $[Y_1, Y_1 + W] = [-W / 2, W / 2]$. Let $K_\delta(u) := \delta\bigl(\frac{\sin(\pi\delta u)}{\pi\delta u}\bigr)^2 \ge 0$ be the Fej\'er kernel, so $\int_{-\infty}^\infty K_\delta(u)\, du = 1$ and $\widehat{K_\delta}(\eta) = \max(0, 1 - |\eta| / \delta)$ is supported on $[-\delta, \delta]$. Put $R := \sqrt{W / \delta}$ and $h(u) := (\ind_{[-(W/2 + R),\, W/2 + R]} * K_\delta)(u) \ge 0$. Then $\widehat{h}(\eta) = 0$ for $|\eta| \ge \delta$ and $\widehat{h}(0) = W(1 + 2(\delta W)^{-1/2})$. For every $u \in [-W / 2, W / 2]$,
\[
  1 - h(u)
  \;\le\; \int_{|v| > R} K_\delta(v)\, dv
  \;\le\; 2\int_R^\infty \frac{dv}{\pi^2 \delta v^2}
  = \frac{2}{\pi^2}(\delta W)^{-1/2},
\]
so $h(u) \ge m_0 := 1 - \frac{2}{\pi^2}(\delta W)^{-1/2} > 0$ on $[-W / 2, W / 2]$ (as $\delta W \ge 16$). For any $(c_\xi)_{\xi \in \Xi} \subset \C$, $|\xi - \xi'| \ge \delta$ kills all off-diagonal terms $\widehat{h}(\xi' - \xi)$ ($\xi \ne \xi'$), giving
\[
  \int_{-W / 2}^{W / 2} \left|\sum_{\xi \in \Xi} c_\xi\, e(\xi u)\right|^2 du
  \;\le\; \frac{1}{m_0}\sum_{\xi, \xi' \in \Xi} c_\xi\overline{c_{\xi'}}\,\widehat{h}(\xi' - \xi)
  \;=\; \frac{W\bigl(1 + 2(\delta W)^{-1/2}\bigr)}{m_0}\sum_{\xi \in \Xi} |c_\xi|^2.
\]
By Hilbert-space duality between $(T c)(u) = \sum_\xi c_\xi e(\xi u)$ and $(T^* g)(\xi) = \frac{1}{W}\int_{-W/2}^{W/2} g(u) e(-\xi u)\, du$, $\|T^*\|^2 = \|T\|^2 \le \frac{1 + 2(\delta W)^{-1/2}}{m_0}$, yielding~\eqref{eq:fejer-ls}.
\end{proof}

Fix once and for all the smooth window
\begin{equation}\label{eq:phi-def}
  \phi(v) := \sin^4(\pi v) \qquad (v \in [0, 1]),
\end{equation}
extended by $0$ outside $[0, 1]$. From $\sin^4(\pi v) = \frac{3}{8} - \frac{1}{2}\cos(2\pi v) + \frac{1}{8}\cos(4\pi v)$, we record:
\begin{equation}\label{eq:phi-props}
\begin{gathered}
  0 \le \phi(v) \le 1, \qquad
  \phi(0) = \phi(1) = \phi'(0) = \phi'(1) = 0, \\
  c_\phi := \int_0^1 \phi(v)\, dv = \frac{3}{8}, \qquad
  \int_0^1 \bigl|\phi'(v)\bigr|\, dv = 2, \\
  \widehat{\phi}(\eta) := \int_0^1 \phi(v)\, e(-\eta v)\, dv = \frac{1 - e(-\eta)}{2\pi i}\cdot\frac{3}{2\eta(\eta^2 - 1)(\eta^2 - 4)} \quad (\eta \notin \{0, \pm 1, \pm 2\}),
\end{gathered}
\end{equation}
whence $|\widehat{\phi}(\eta)| \le \frac{3}{2\pi|\eta|(|\eta|^2 - 1)(|\eta|^2 - 4)} \le |\eta|^{-5}$ for every real $|\eta| \ge 3$ (checking at $|\eta| = 3$: $\frac{1}{80\pi} < \frac{1}{243}$, and $|\eta|^4 / ((|\eta|^2 - 1)(|\eta|^2 - 4))$ decreases for $|\eta| \ge 3$).

\begin{lemma}[Smooth-window prime-power Gauss-sum integral]\label{lem:smooth-comp-int}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a primitive Dirichlet character, let $q_0 < q_1 < \dots < q_{s - 1}$ be the $s := \omega(q^*) \ge 1$ distinct prime factors of $q^*$, and let $f_0 : \N \to S^1$ be the completely multiplicative function defined by $f_0(q_\ell) := \lambda_\ell \in S^1$ ($0 \le \ell < s$) and $f_0(p) := \chi^*(p)$ for $p \nmid q^*$. For $\vec{j} = (j_0, \dots, j_{s - 1}) \in \Z_{\ge 0}^s$ and $m \in \N$ with $\gcd(m, q^*) = 1$, put $Q_{\vec{j}} := \prod_{\ell = 0}^{s - 1} q_\ell^{j_\ell}$, $\Lambda^{\vec{j}} := \prod_{\ell = 0}^{s - 1} \lambda_\ell^{j_\ell}$, and $n := q^* Q_{\vec{j}} m$. Let $Y_1 \ge 0$, $W > 0$, and $Y := Y_1 + W \ge 10$. Then for every $d \in \N$ with $\gcd(d, q^*) = 1$ and $1 \le d \le Y$,
\begin{equation}\label{eq:smooth-comp-int}
\begin{aligned}
  I_\phi(d, \vec{j}, m)
  &:= \frac{1}{W}\int_{Y_1}^{Y_1 + W} \phi\!\left(\frac{u - Y_1}{W}\right) S_{f_0}(u / d)\, e(-u / n)\, du \\
  &= \frac{c_\phi\,\Lambda^{\vec{j}}\,\overline{\chi^*(-1)}\,\tau(\chi^*)}{2\pi i}\,\frac{m\,\overline{\chi^*(d / m)}}{d}\,\ind_{m \mid d}
     + E_{d, \vec{j}, m}^{(\phi)},
\end{aligned}
\end{equation}
where $\tau(\chi^*) := \sum_{r = 1}^{q^*} \chi^*(r) e(r / q^*)$ ($|\tau(\chi^*)| = \sqrt{q^*}$) and
\begin{equation}\label{eq:smooth-comp-err}
  \bigl|E_{d, \vec{j}, m}^{(\phi)}\bigr| \;\le\; \frac{2^{s + 1}\, n^2\,\bigl(\log(Y / d) + 1\bigr)^s}{W}.
\end{equation}
\end{lemma}

\begin{proof}
Set $g(u) := \phi\bigl(\frac{u - Y_1}{W}\bigr) S_{f_0}(u / d)$ on $[Y_1, Y_1 + W]$. Since $\phi(0) = \phi(1) = 0$, $g$ vanishes at both endpoints, has jumps of size $\phi\bigl(\frac{d r - Y_1}{W}\bigr) f_0(r)$ at $u = d r$ ($Y_1 / d < r < Y / d$), and has continuous derivative $\frac{1}{W}\phi'\bigl(\frac{u - Y_1}{W}\bigr) S_{f_0}(u / d)$ elsewhere. Stieltjes integration by parts against $e(-u / n)\, du = d\bigl(-\frac{n}{2\pi i} e(-u / n)\bigr)$ gives
\begin{equation}\label{eq:Iphi-split}
\begin{aligned}
  I_\phi(d, \vec{j}, m)
  &= \frac{n}{2\pi i W}\sum_{Y_1 / d < r \le Y / d} \phi\!\left(\frac{d r - Y_1}{W}\right) f_0(r)\, e\!\left(-\frac{d r}{n}\right) \\
  &\quad + \frac{n}{2\pi i W^2}\int_{Y_1}^{Y_1 + W} \phi'\!\left(\frac{u - Y_1}{W}\right) S_{f_0}(u / d)\, e(-u / n)\, du.
\end{aligned}
\end{equation}
For every $u \in [Y_1, Y]$, writing $r = Q_{\vec{k}} v$ ($\vec{k} \in \Z_{\ge 0}^s$, $\gcd(v, q^*) = 1$) in $S_{f_0}(u / d) = \sum_{r \le u / d} f_0(r)$, the coprimality condition drops out because $\chi^*(v) = 0$ whenever $\gcd(v, q^*) > 1$. Only tuples $\vec{k}$ with $Q_{\vec{k}} \le Y / d$ contribute, and their count satisfies $N_{\vec{k}}(Y / d) \le \prod_{\ell = 0}^{s - 1}(\frac{\log(Y / d)}{\log q_\ell} + 1) \le 2^s(\log(Y / d) + 1)^s$. For each such $\vec{k}$, $|\sum_{v \le u / (d Q_{\vec{k}})} \chi^*(v)| \le q^*$, so $|S_{f_0}(u / d)| \le q^* 2^s (\log(Y / d) + 1)^s$ uniformly on $[Y_1, Y]$. Using $\int_0^1 |\phi'(v)|\, dv = 2$ and $q^* n \le n^2$, the integral term in~\eqref{eq:Iphi-split} has modulus at most
\begin{equation}\label{eq:Iphi-int-err}
  \frac{n}{2\pi W}\cdot 2\cdot q^* 2^s\bigl(\log(Y / d) + 1\bigr)^s
  \;\le\; \frac{2\cdot 2^s\, n^2\bigl(\log(Y / d) + 1\bigr)^s}{2\pi W}.
\end{equation}

Next, we evaluate the complete-period character sum $\mathcal{G}(D, m) := \sum_{v \bmod m q^*} \chi^*(v)\, e\bigl(-\frac{D v}{m q^*}\bigr)$ for any integer $D \in \Z$ and any $m \in \N$ with $\gcd(m, q^*) = 1$. Write $d_0 := \gcd(D, m)$, $D = d_0 D_1$, and $m = d_0 m_1$, so $\gcd(D_1, m_1) = 1$ and $\gcd(m_1, q^*) = 1$. Parameterizing $v \equiv q^* v_1 + m_1 v_2 \pmod{m_1 q^*}$ ($v_1 \bmod m_1$, $v_2 \bmod q^*$) by the Chinese Remainder Theorem (each residue mod $m_1 q^*$ occurs $d_0$ times mod $m q^*$):
\[
  \mathcal{G}(D, m)
  = d_0 \left(\sum_{v_1 \bmod m_1} e\!\left(-\frac{D_1 v_1}{m_1}\right)\right)
        \left(\sum_{v_2 \bmod q^*} \chi^*(m_1 v_2)\, e\!\left(-\frac{D_1 v_2}{q^*}\right)\right).
\]
Because $\gcd(D_1, m_1) = 1$, the first sum equals $1$ if $m_1 = 1$ (i.e.\ $m \mid D$, whence $d_0 = m$ and $D_1 = D / m$) and vanishes otherwise. When $m_1 = 1$, primitivity of $\chi^* \pmod{q^*}$ gives $\sum_{v_2 \bmod q^*} \chi^*(v_2)\, e(-D_1 v_2 / q^*) = \overline{\chi^*(-D_1)}\,\tau(\chi^*)$. Thus, identically for every $D \in \Z$,
\begin{equation}\label{eq:crt-gauss-pp}
  \mathcal{G}(D, m)
  = m\,\overline{\chi^*(-(D / m))}\,\tau(\chi^*)\,\ind_{m \mid D}.
\end{equation}

Partition the discrete sum in~\eqref{eq:Iphi-split} over $r = Q_{\vec{k}} v$ with $Q_{\vec{k}} \le Y / d$ and $R_{\vec{k}}^- < v \le R_{\vec{k}}^+$ ($R_{\vec{k}}^- := \lfloor Y_1 / (d Q_{\vec{k}}) \rfloor$, $R_{\vec{k}}^+ := \lfloor Y / (d Q_{\vec{k}}) \rfloor$), setting $h_{\vec{k}}(v) := \phi\bigl(\frac{d Q_{\vec{k}} v - Y_1}{W}\bigr)$ and $a_{\vec{k}}(v) := \chi^*(v)\, e\bigl(-\frac{d Q_{\vec{k}} v}{n}\bigr)$. Because $0 \le h_{\vec{k}} \le 1$ and $\sum |h_{\vec{k}}(v) - h_{\vec{k}}(v - 1)| \le \int_0^1 |\phi'(t)|\, dt = 2$, Abel summation against any sequence $b(v)$ with partial-sum bound $B$ obeys $|\sum h_{\vec{k}}(v) b(v)| \le 3 B$.

\emph{Case 1: $\vec{k} \ne \vec{j}$.} Write $Q_{\vec{k}} / Q_{\vec{j}} = Q_+ / Q_-$ in lowest terms, where $Q_+ := \prod_{k_\ell > j_\ell} q_\ell^{k_\ell - j_\ell}$ and $Q_- := \prod_{k_\ell < j_\ell} q_\ell^{j_\ell - k_\ell}$ ($\gcd(Q_+, Q_-) = 1$, and $\max(Q_+, Q_-) > 1$).
\begin{itemize}
  \item If $Q_- = 1$ (so $Q_+ > 1$), then $a_{\vec{k}}(v) = \chi^*(v) e\bigl(-\frac{d Q_+ v}{m q^*}\bigr)$ has period $m q^*$. Because $\gcd(Q_+, m) = 1$, if $m \mid d Q_+$ then every prime $q_i \mid Q_+$ divides $d Q_+ / m$, killing $\overline{\chi^*(-(d Q_+ / m))} = 0$ in~\eqref{eq:crt-gauss-pp}. Thus every complete period vanishes and $|\sum_{R_{\vec{k}}^- < v \le V} a_{\vec{k}}(v)| \le m q^* \le n$.
  \item If $Q_- > 1$, choose a prime $q_i \mid Q_-$. Then $a_{\vec{k}}(v) = \chi^*(v) e\bigl(-\frac{d Q_+ v}{m q^* Q_-}\bigr)$ has period $m q^* Q_-$, and shifting $v \mapsto v + m q^* (Q_- / q_i)$ fixes $\chi^*(v)$ while multiplying the exponential by $e(-d Q_+ / q_i) \ne 1$ (as $\gcd(d, q^*) = 1$ and $q_i \nmid Q_+$). Thus every complete period vanishes and $|\sum_{R_{\vec{k}}^- < v \le V} a_{\vec{k}}(v)| \le m q^* Q_- \le m q^* Q_{\vec{j}} = n$.
\end{itemize}
Hence Abel summation bounds each $\vec{k} \ne \vec{j}$ tuple by $3 n$; summing over all $N_{\vec{k}}(Y / d)$ tuples and multiplying by $\frac{n}{2\pi W}$ yields total $\vec{k} \ne \vec{j}$ error at most
\begin{equation}\label{eq:Iphi-kne-err}
  \frac{3\cdot 2^s\, n^2\bigl(\log(Y / d) + 1\bigr)^s}{2\pi W}.
\end{equation}

\emph{Case 2: $\vec{k} = \vec{j}$.} If $Q_{\vec{j}} > Y / d$, the $\vec{k} = \vec{j}$ sum is empty, whereas the desired main term in~\eqref{eq:smooth-comp-int} has modulus at most $\frac{c_\phi \sqrt{q^*} m}{2\pi d}\ind_{m \mid d} \le \frac{m\sqrt{q^*} Q_{\vec{j}}}{2\pi Y} \le \frac{n^2}{2\pi W}$. Assume therefore $Q_{\vec{j}} \le Y / d$. By~\eqref{eq:crt-gauss-pp}, the $m q^*$-periodic sequence $a_{\vec{j}}(v) = \chi^*(v) e(-\frac{d v}{m q^*})$ has period average $\mu_{\vec{j}} := \frac{1}{m q^*}\mathcal{G}(d, m) = \frac{\overline{\chi^*(-1)}\,\tau(\chi^*)}{q^*}\overline{\chi^*(d / m)}\ind_{m \mid d}$ ($|\mu_{\vec{j}}| < 1$). Writing $a_{\vec{j}}(v) = \mu_{\vec{j}} + b_{\vec{j}}(v)$, the zero-mean sequence $b_{\vec{j}}(v)$ has partial sums bounded by $2 m q^* \le 2 n$, so Abel summation gives $|\sum_{R_{\vec{j}}^- < v \le R_{\vec{j}}^+} h_{\vec{j}}(v) b_{\vec{j}}(v)| \le 6 n$. For the Riemann sum of $h_{\vec{j}}$, since $\phi$ vanishes at both endpoints, comparing each unit interval $[v - 1, v]$ with $\int_{v - 1}^v$ gives
\[
  \left|\sum_{R_{\vec{j}}^- < v \le R_{\vec{j}}^+} \phi\!\left(\frac{d Q_{\vec{j}} v - Y_1}{W}\right) - \frac{W}{d Q_{\vec{j}}}\, c_\phi\right|
  \;\le\; \int_0^1 \bigl|\phi'(t)\bigr|\, dt \;=\; 2.
\]
Multiplying $\Lambda^{\vec{j}}\mu_{\vec{j}} \cdot \frac{W}{d Q_{\vec{j}}} c_\phi$ by $\frac{n}{2\pi i W}$ (using $n = q^* Q_{\vec{j}} m$) produces the exact main term in~\eqref{eq:smooth-comp-int}, with error at most $\frac{n}{2\pi W}(6 n + 2) \le \frac{8 n^2}{2\pi W}$. Combining~\eqref{eq:Iphi-int-err}, \eqref{eq:Iphi-kne-err}, and $\frac{8 n^2}{2\pi W}$ (noting $\frac{5\cdot 2^s + 8}{2\pi} < 2^{s + 1}$ for all $s \ge 1$) establishes~\eqref{eq:smooth-comp-int}--\eqref{eq:smooth-comp-err}.
\end{proof}

\begin{lemma}[Smooth-window $L^2$ transfer]\label{lem:shifted-L2}
Let $f : \N \to S^1$ be completely multiplicative, let $t \in \R$, put $\tilde{f}(n) := f(n) n^{-it}$, and let $X \ge 20$ be real. Define the interval $[Y_1, Y_1 + W] \subset [0, X]$ and function $T \in L^2([Y_1, Y_1 + W])$ as follows:
\begin{itemize}
  \item If $t = 0$: take $Y_1 := 0$, $W := \lfloor X \rfloor$, and $T(u) := S_f(u)$; then $\frac{1}{W}\int_0^W |\phi(u / W) T(u)|^2\, du \le \frac{X}{W}\,\|S_f\|_{L^2([1, X])}^2$.
  \item If $t \ne 0$: take $W := \frac{X}{20(|t| + 1)}$, choose an integer $Y_1 \in [X / 2, 4 X / 5]$ minimizing $|S_f(Y_1)|$, and set $T(u) := S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)$; then $Y := Y_1 + W \le \frac{17}{20} X < X$ and
  \begin{equation}\label{eq:shifted-L2-bound}
    \frac{1}{W}\int_{Y_1}^{Y_1 + W} \left|\phi\!\left(\frac{u - Y_1}{W}\right) T(u)\right|^2 du
    \;\le\; 100(|t| + 1)\,\|S_f\|_{L^2([1, X])}^2.
  \end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
For $t = 0$, $0 \le \phi \le 1$, $S_f(u) = 0$ on $[0, 1)$, and $W = \lfloor X \rfloor$ give $\int_0^W |\phi(u / W) S_f(u)|^2 du \le \sum_{n = 1}^{W - 1} |S_f(n)|^2 \le X\|S_f\|_{L^2([1, X])}^2$. For $t \ne 0$, since $[X / 2, 4 X / 5]$ contains $\lfloor 4 X / 5 \rfloor - \lceil X / 2 \rceil + 1 > \frac{3}{10} X - 1 \ge \frac{X}{4}$ integers for $X \ge 20$, averaging yields $|S_f(Y_1)|^2 \le 4\|S_f\|_{L^2([1, X])}^2$. For $u \in [Y_1, Y_1 + W)$, writing $N_1 := \lfloor u \rfloor$ and $U_0(n) := S_f(n) - S_f(Y_1)$, discrete Abel summation on $T(u) = \sum_{Y_1 < n \le N_1} f(n) n^{-it}$ gives
\[
  T(u) = U_0(N_1)\, N_1^{-it} + \sum_{n = Y_1 + 1}^{N_1 - 1} U_0(n)\bigl(n^{-it} - (n + 1)^{-it}\bigr).
\]
Using $|n^{-it} - (n + 1)^{-it}| \le |t| / Y_1$ and $|U_0(n)| \le |S_f(n)| + |S_f(Y_1)|$, we obtain $|T(u)| \le |S_f(u)| + |S_f(Y_1)| + \frac{|t|}{Y_1}\int_{Y_1}^{Y_1 + W} (|S_f(w)| + |S_f(Y_1)|)\, dw$. Squaring via $(a + b + c)^2 \le 3(a^2 + b^2 + c^2)$ and applying Cauchy--Schwarz with $\frac{|t| W}{Y_1} \le \frac{|t|}{10(|t| + 1)} < \frac{1}{10}$ yields $\frac{1}{W}\int_{Y_1}^{Y_1 + W} |T(u)|^2 du \le 4\cdot\frac{1}{W}\int_{Y_1}^{Y_1 + W} |S_f(u)|^2 du + 4|S_f(Y_1)|^2$. Since $Y_1 + W < X$, $\int_{Y_1}^{Y_1 + W} |S_f(u)|^2 du \le X\|S_f\|_{L^2([1, X])}^2$, so $\frac{1}{W}\int |T(u)|^2 du \le (80(|t| + 1) + 16)\|S_f\|_{L^2([1, X])}^2 \le 100(|t| + 1)\|S_f\|_{L^2([1, X])}^2$, and $0 \le \phi \le 1$ gives~\eqref{eq:shifted-L2-bound}.
\end{proof}

Define the exact Dirichlet convolution at scale $Y := Y_1 + W \le X$. Let $f_0 : \N \to S^1$ be as in Lemma~\ref{lem:smooth-comp-int} with $\lambda_\ell := \tilde{f}(q_\ell)$ ($0 \le \ell < s$), and let $\tilde{f}_Y : \N \to S^1$ be the completely multiplicative function with $\tilde{f}_Y(p) := \tilde{f}(p)$ for $p \le Y$ or $p \mid q^*$, and $\tilde{f}_Y(p) := \chi^*(p)$ otherwise. Then $\tilde{f}_Y = f_0 * \alpha_Y$, where $\alpha_Y$ is multiplicative, supported strictly on $\{d \in \N : \gcd(d, q^*) = 1\}$, and satisfies
\begin{equation}\label{eq:alphaY-def}
  \alpha_Y(p^k) =
  \begin{cases}
    \bigl(\tilde{f}(p) - \chi^*(p)\bigr)\tilde{f}(p)^{k - 1} & \text{if } p \le Y \text{ and } p \nmid q^* \quad (k \ge 1), \\
    0 & \text{otherwise.}
  \end{cases}
\end{equation}
For every $u \in [0, Y]$, $S_{\tilde{f}}(u) = \sum_{1 \le d \le Y} \alpha_Y(d) S_{f_0}(u / d)$. For every $m \in \N$ with $\gcd(m, q^*) = 1$, define
\begin{equation}\label{eq:MY-PiY-def}
  M_Y(m) := \sum_{\substack{1 \le d \le Y \\ m \mid d}} \alpha_Y(d)\,\frac{m\,\overline{\chi^*(d / m)}}{d},
  \qquad
  \Pi_Y(m) := \sum_{\substack{d = 1 \\ m \mid d}}^{\infty} \alpha_Y(d)\,\frac{m\,\overline{\chi^*(d / m)}}{d}.
\end{equation}
Writing $z_p := \tilde{f}(p)\overline{\chi^*(p)} \in S^1$ for $p \nmid q^*$, summing the geometric series over $r \ge 0$ at every $p^{a_p} \parallel m$ and every $p \nmid m q^*$ ($p \le Y$) yields the exact identity (for every $m \in \N$ with $\gcd(m, q^*) = 1$ and $p \mid m \Rightarrow p \le Y$):
\begin{equation}\label{eq:PiY-exact}
  \Pi_Y(m)
  = \Pi_Y \prod_{p^{a_p} \parallel m} \frac{\bigl(\tilde{f}(p) - \chi^*(p)\bigr)\tilde{f}(p)^{a_p - 1}}{1 - 1 / p},
  \qquad
  \Pi_Y := \prod_{\substack{p \le Y \\ p \nmid q^*}} \frac{1 - 1 / p}{1 - z_p / p}.
\end{equation}
Crucially, $|\Pi_Y(m)| = |\Pi_Y|\prod_{p \mid m} \frac{|\tilde{f}(p) - \chi^*(p)|}{1 - 1 / p}$ is completely independent of the prime exponents $a_p \ge 1$.

\begin{proposition}[Smooth prime-power Fourier decomposition and varying-$\theta$ Bessel bound]\label{prop:multi-dim-bessel}
Let $X \ge 20$, let $Y_1, W, Y, T$ be as in Lemma~\ref{lem:shifted-L2}, and let $\mathcal{N}$ be any finite set of integers $n = q^* Q_{\vec{j}} m \le N_{\max}$ ($\vec{j} \in \Z_{\ge 0}^s$, $m \in \N$, $\gcd(m, q^*) = 1$) with $N_{\max} \ge 1$ and $W / N_{\max}^2 \ge 16$ (whence automatically $W / N_{\max} \ge 16 > 3$).
\begin{enumerate}
  \item[\emph{(a)}] \emph{(Exact Fourier decomposition)} For every $n = q^* Q_{\vec{j}} m \in \mathcal{N}$,
  \begin{equation}\label{eq:T-hat-decomp}
  \begin{aligned}
    \widehat{T}_\phi(1 / n)
    &:= \frac{1}{W}\int_{Y_1}^{Y_1 + W} \phi\!\left(\frac{u - Y_1}{W}\right) T(u)\, e(-u / n)\, du \\
    &= \frac{c_\phi\,\Lambda^{\vec{j}}\,\overline{\chi^*(-1)}\,\tau(\chi^*)}{2\pi i}\, M_Y(m)
       + \mathrm{Err}_2(n) + \mathrm{Err}_3(n),
  \end{aligned}
  \end{equation}
  where $\mathrm{Err}_3(n) = 0$ if $t = 0$, $|\mathrm{Err}_3(n)| \le X(n / W)^5$ if $t \ne 0$, and
  \begin{equation}\label{eq:Err2-exact}
    \bigl|\mathrm{Err}_2(n)\bigr|
    \;\le\; \frac{2^{s + 1}\, n^2}{W}\sum_{1 \le d \le Y} \bigl|\alpha_Y(d)\bigr|\bigl(\log(Y / d) + 1\bigr)^s.
  \end{equation}
  Moreover,
  \begin{equation}\label{eq:L2-ls-master}
    \sum_{n \in \mathcal{N}} \bigl|\widehat{T}_\phi(1 / n)\bigr|^2
    \;\le\; \frac{1 + 2 N_{\max} W^{-1/2}}{1 - \frac{2}{\pi^2} N_{\max} W^{-1/2}}\cdot\kappa(X, t)\,\|S_f\|_{L^2([1, X])}^2,
  \end{equation}
  where $\kappa(X, 0) := X / \lfloor X \rfloor$ and $\kappa(X, t) := 100(|t| + 1)$ for $t \ne 0$ (put $\kappa_\infty(t) := \lim_{X \to \infty} \kappa(X, t)$, so $\kappa_\infty(0) = 1$ and $\kappa_\infty(t) = 100(|t| + 1)$ for $t \ne 0$).
  \item[\emph{(b)}] \emph{(Elementary varying-$\theta$ absorption with zero $(\log X)^s$ loss)} For any $\sigma \in (0, 1)$, put $\theta := 1 - \sigma \in (0, 1)$, $C(s, \sigma) := (s / \sigma)^s \e^{\sigma - s}$, and $A_\sigma(Y) := \sum_{d = 1}^\infty |\alpha_Y(d)| d^{-\sigma} = \prod_{p \le Y,\, p \nmid q^*}\bigl(1 + \frac{|\tilde{f}(p) - \chi^*(p)|}{p^\sigma - 1}\bigr)$. Then for every $n = q^* Q_{\vec{j}} m \in \mathcal{N}$ (with $p \mid m \Rightarrow p \le Y$),
  \begin{align}
    \bigl|\mathrm{Err}_2(n)\bigr|
    &\;\le\; 2^{s + 1}\, C(s, \sigma)\,\frac{Y}{W}\, n^2\, Y^{-\theta}\, A_\sigma(Y), \label{eq:Err2-theta} \\
    \bigl|\Pi_Y(m) - M_Y(m)\bigr|
    &\;\le\; \bigl|\alpha_Y(m)\bigr|\left(\prod_{p \mid m} \frac{1}{1 - p^{-\sigma}}\right) m^\theta\, Y^{-\theta}\, A_\sigma(Y). \label{eq:Err1-theta}
  \end{align}
  \item[\emph{(c)}] \emph{(Multi-dimensional elementary Bessel lower bound)} Let $\mathcal{F} \subseteq \mathcal{S}_{\tilde{f}}$ be a finite set of primes (possibly empty), put $M := s + |\mathcal{F}| \ge 1$, and for $\theta \in (0, 1/2]$ set
  \begin{equation}\label{eq:Lambda-theta-def}
    \Lambda_\theta(X) := \theta\log X - 4\sum_{\substack{p \le X \\ p \nmid q^*}} \frac{\bigl|\tilde{f}(p) - \chi^*(p)\bigr|}{p^{1 - \theta}}.
  \end{equation}
  Given any $D_0 \ge 0$ and $\delta_0 > 0$, there exist positive constants $L_0 = L_0(q^*, t, \mathcal{F}, D_0, \delta_0)$ and $c_{\mathrm{bes}} = c_{\mathrm{bes}}(q^*, t, \mathcal{F}, D_0, \delta_0)$ such that whenever $X \ge \max(20, \max(\mathcal{F} \cup \{2\}))$, $\mathbb{D}(\tilde{f}, \chi^*; X)^2 \le D_0$, $\min_{p \in \mathcal{F}} |\tilde{f}(p) - \chi^*(p)| \ge \delta_0$ (vacuous if $\mathcal{F} = \emptyset$), $\theta \in (0, 1/2]$, and $\Lambda_\theta(X) \ge L_0$,
  \begin{equation}\label{eq:multi-dim-bessel}
    \|S_f\|_{L^2([1, X])} \;\ge\; c_{\mathrm{bes}}\,\Lambda_\theta(X)^{M / 2}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(a).} Substituting $S_{\tilde{f}}(u) = \sum_{1 \le d \le Y} \alpha_Y(d) S_{f_0}(u / d)$ into $\widehat{T}_\phi(1 / n)$ and applying Lemma~\ref{lem:smooth-comp-int} yields~\eqref{eq:T-hat-decomp}--\eqref{eq:Err2-exact}, where for $t \ne 0$ the constant offset $-S_{\tilde{f}}(Y_1)$ contributes $\mathrm{Err}_3(n) = -S_{\tilde{f}}(Y_1) e(-Y_1 / n)\widehat{\phi}(W / n)$, whose modulus is at most $X(n / W)^5$ by~\eqref{eq:phi-props} since $W / n \ge 3$. Since distinct $n_1, n_2 \in \mathcal{N}$ satisfy $|1 / n_1 - 1 / n_2| \ge N_{\max}^{-2} =: \delta$ with $\delta W = W / N_{\max}^2 \ge 16$, Lemma~\ref{lem:fejer-ls} combined with Lemma~\ref{lem:shifted-L2} yields~\eqref{eq:L2-ls-master}.

\emph{Part~(b).} Writing $u = Y / d \ge 1$ and noting $s \ge 1 > \sigma$, $u \mapsto (\log u + 1)^s u^{-\sigma}$ attains its unique maximum on $[1, \infty)$ at $u = \exp(s / \sigma - 1) > 1$ with value $C(s, \sigma) = (s / \sigma)^s \e^{\sigma - s}$, giving $(\log(Y / d) + 1)^s / Y \le C(s, \sigma) Y^{-\theta} d^{-\sigma}$. Summing over $1 \le d \le Y$ in~\eqref{eq:Err2-exact} yields~\eqref{eq:Err2-theta}.

For~\eqref{eq:Err1-theta}, write every $d'$ in $\Pi_Y(m) - M_Y(m) = \sum_{d' > Y / m} \frac{\alpha_Y(m d')\overline{\chi^*(d')}}{d'}$ uniquely as $d' = d_1 d_2$ with $\rad(d_1) \mid m$ and $\gcd(d_2, m) = 1$. Since $|\alpha_Y(p^{a + r})| = |\alpha_Y(p^a)|$ for all $a \ge 1$, $r \ge 0$, $|\alpha_Y(m d_1 d_2)| = |\alpha_Y(m)|\,|\alpha_Y(d_2)|$. By Rankin's bound $(d_1 d_2)^{-1} \le (m / Y)^\theta (d_1 d_2)^{-\sigma}$,
\[
  \bigl|\Pi_Y(m) - M_Y(m)\bigr|
  \;\le\; \bigl|\alpha_Y(m)\bigr|\left(\frac{m}{Y}\right)^\theta
          \left(\sum_{\rad(d_1) \mid m} \frac{1}{d_1^\sigma}\right)
          \left(\sum_{(d_2, m) = 1} \frac{|\alpha_Y(d_2)|}{d_2^\sigma}\right),
\]
and $\sum_{\rad(d_1) \mid m} d_1^{-\sigma} = \prod_{p \mid m} (1 - p^{-\sigma})^{-1}$ yields~\eqref{eq:Err1-theta}.

\emph{Part~(c).} Let $\sigma := 1 - \theta \in [1/2, 1)$. For every prime $p \ge 2$, $p^\sigma - 1 \ge (1 - 2^{-1/2}) p^{1 - \theta} > \frac{1}{4} p^{1 - \theta}$, so $A_\sigma(Y) \le \exp\bigl(4\sum_{p \le X,\, p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| p^{\theta - 1}\bigr)$. Also $Y \ge X / 2$, so $Y^{-\theta} A_\sigma(Y) \le 2\e^{-\Lambda_\theta(X)}$, $C(s, \sigma) \le C(s, 1/2) = (2 s)^s \e^{1/2 - s}$, and $Y / W \le 20(|t| + 1)$.

Put $N_{\max} := \exp(\frac{1}{3}\Lambda_\theta(X))$ and let $\mathcal{N}$ be the set of all integers $n = q^* Q_{\vec{j}} m \le N_{\max}$ with $\vec{j} \in \Z_{\ge 0}^s$ and $m = \prod_{p \in \mathcal{F}} p^{a_p}$ ($a_p \ge 1$ for every $p \in \mathcal{F}$). Since $\Lambda_\theta(X) \le \frac{1}{2}\log X$, we have $N_{\max} \le X^{1/6}$, $Y \ge X / 2 \ge \frac{1}{2}\exp(2 L_0) > \max(\mathcal{F})$ (ensuring $p \mid m \Rightarrow p \le Y$), and $W / N_{\max}^2 \gg_t X^{2/3} \ge 16$ for $\Lambda_\theta(X) \ge L_0$. Moreover, for $p = 2$ we have $\frac{1 - 1 / 2}{|1 - z_2 / 2|} \ge \frac{1}{3}$, while for every odd prime $p \ge 3$ we have $(1 - 1 / p)^2 \ge \frac{4}{9}$ and $\frac{|1 - z_p / p|^2}{(1 - 1 / p)^2} = 1 + \frac{2(1 - \operatorname{Re} z_p)}{p(1 - 1 / p)^2} \le \exp\bigl(\frac{9}{2}\frac{1 - \operatorname{Re} z_p}{p}\bigr)$, whence
\[
  |\Pi_Y|
  = \prod_{\substack{p \le Y \\ p \nmid q^*}} \frac{1 - 1 / p}{|1 - z_p / p|}
  \;\ge\; \frac{1}{3}\,\exp\!\left(-\frac{9}{4}\,\mathbb{D}(\tilde{f}, \chi^*; X)^2\right)
  \;>\; 0,
\]
so every $n \in \mathcal{N}$ has $|\Pi_Y(m)| \ge \frac{1}{3}\exp(-\frac{9}{4}\mathbb{D}(\tilde{f}, \chi^*; X)^2)\prod_{p \in \mathcal{F}} |\tilde{f}(p) - \chi^*(p)| =: \mu_0 > 0$. Meanwhile, $\prod_{p \mid m}(1 - p^{-\sigma})^{-1} < 4^{|\mathcal{F}|}$, so~\eqref{eq:Err1-theta} gives $|\Pi_Y(m) - M_Y(m)| \le 2\cdot 8^{|\mathcal{F}|}\e^{-\frac{5}{6}\Lambda_\theta(X)} \le \frac{1}{4}\mu_0$,~\eqref{eq:Err2-theta} gives $|\mathrm{Err}_2(n)| \ll_{q^*, t} \e^{-\frac{1}{3}\Lambda_\theta(X)} \le \frac{c_\phi\sqrt{q^*}}{8\pi}\mu_0$, and $|\mathrm{Err}_3(n)| \ll_t X^{-19/6} \le \frac{c_\phi\sqrt{q^*}}{8\pi}\mu_0$ once $\Lambda_\theta(X) \ge L_0(q^*, t, \mathcal{F}, D_0, \delta_0)$. Thus $|\widehat{T}_\phi(1 / n)| \ge \frac{c_\phi\sqrt{q^*}}{8\pi}\mu_0$ for every $n \in \mathcal{N}$. Shifting $a_p' := a_p - 1 \ge 0$, counting the $M$-dimensional lattice simplex $\sum_{\ell = 0}^{s - 1} j_\ell \log q_\ell + \sum_{p \in \mathcal{F}} a_p' \log p \le \frac{1}{3}\Lambda_\theta(X) - \log q^* - \sum_{p \in \mathcal{F}} \log p$ ($\ge \frac{1}{6}\Lambda_\theta(X)$ for $L_0$ large) gives $|\mathcal{N}| \gg_{q^*, \mathcal{F}} \Lambda_\theta(X)^M$, and inserting this into~\eqref{eq:L2-ls-master} yields~\eqref{eq:multi-dim-bessel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pp-master}]
Fix $\sigma_0 \in (0, 1)$ satisfying~\eqref{eq:sigma0-hyp} and $\varepsilon \in (0, \frac{1}{10}(1 - \sigma_0))$, and set $\theta_0 := 1 - \sigma_0 \in (0, 1)$. Then $A_{\sigma_0} := \prod_{p \nmid q^*} \bigl(1 + \frac{|\tilde{f}(p) - \chi^*(p)|}{p^{\sigma_0} - 1}\bigr) < \infty$ uniformly bounds $A_{\sigma_0}(Y)$ for all $Y \ge 1$, and $|\Pi_Y|^2 \to P_\infty > 0$ as $Y \to \infty$.

Let $\mathcal{N}$ be either the full set $\{n = q^* Q_{\vec{j}} m \le N_{\max} : \vec{j} \in \Z_{\ge 0}^s,\, \gcd(m, q^*) = 1\}$ with $N_{\max} := X^{\frac{2}{5}\theta_0 - \varepsilon}$, or the $\mathcal{F}$-restricted subset ($p \mid m \Rightarrow p \in \mathcal{F}$ for a fixed finite $\mathcal{F}$ disjoint from $\{p : p \mid q^*\}$) with $N_{\max} := X^{\frac{1}{2}\theta_0 - \varepsilon}$. Since $N_{\max} \le X^{1/2 - \varepsilon}$, $W / N_{\max}^2 \gg_t X^{2\varepsilon} \to \infty$, so the prefactor in~\eqref{eq:L2-ls-master} tends to~$1$, and $\kappa(X, 0) \to 1$.

For every $n = q^* Q_{\vec{j}} m \in \mathcal{N}$, write $\mathrm{MT}_Y(n) := \frac{c_\phi \Lambda^{\vec{j}}\overline{\chi^*(-1)}\tau(\chi^*)}{2\pi i}\,\Pi_Y(m)$ and $\mathrm{Err}_1(n) := \frac{c_\phi \Lambda^{\vec{j}}\overline{\chi^*(-1)}\tau(\chi^*)}{2\pi i}(M_Y(m) - \Pi_Y(m))$. Separating $p \le 2^{1 / \sigma_0}$ from $p > 2^{1 / \sigma_0}$ gives $\prod_{p \mid m} (1 - p^{-\sigma_0})^{-1} \le (1 - 2^{-\sigma_0})^{-2^{1 / \sigma_0}} 2^{\omega(m)} \ll_{\sigma_0, \varepsilon} m^{\varepsilon / 2}$. By Proposition~\ref{prop:multi-dim-bessel}(b) (at $\sigma = \sigma_0$), since $m \le N_{\max} \le X^{\frac{1}{2}\theta_0 - \varepsilon}$ and $|\Pi_Y(m)| \ge |\Pi_Y|\,|\alpha_Y(m)|$ with $|\Pi_Y| \to \sqrt{P_\infty} > 0$, we obtain $|\mathrm{Err}_1(n)| \ll_{f, \sigma_0, \varepsilon} |\mathrm{MT}_Y(n)| X^{-\frac{1}{2}\theta_0} = o(|\mathrm{MT}_Y(n)|)$ uniformly over $\mathcal{N}$. By~\eqref{eq:Err2-theta}, $|\mathrm{Err}_2(n)| \ll_{f, q^*, t, \sigma_0} n^2 X^{-\theta_0}$; summing squares over $\mathcal{N}$ gives $\sum |\mathrm{Err}_2(n)|^2 \ll X^{-5\varepsilon} \to 0$ (full case) or $\ll (\log X)^{s + |\mathcal{F}|} X^{-4\varepsilon} \to 0$ ($\mathcal{F}$-restricted case), and $\sum |\mathrm{Err}_3(n)|^2 \ll_t N_{\max}^{11} X^{-8} \le X^{-5/2} \to 0$. Applying Minkowski's triangle inequality in $\ell^2(\mathcal{N})$---writing $\|\widehat{T}_\phi\|_{\ell^2} \ge \max(0, A - E)$ with $A := \|\mathrm{MT}_Y + \mathrm{Err}_1\|_{\ell^2}$ and $E := \|\mathrm{Err}_2\|_{\ell^2} + \|\mathrm{Err}_3\|_{\ell^2} = o(1)$, and squaring via Young's inequality $\max(0, A - E)^2 \ge (1 - \delta) A^2 - \delta^{-1} E^2$ at $\delta := \min(1 / 2, E) = o(1)$---together with~\eqref{eq:L2-ls-master} and $\frac{c_\phi^2 q^*}{4\pi^2 \kappa_\infty(t)} = c(q^*, t)$ establishes~\eqref{eq:pp-master}.

\emph{Deduction of~\emph{(i)}.} Here $\mathcal{F} := \mathcal{S}_{\tilde{f}}$ is finite and~\eqref{eq:sigma0-hyp} holds for every $\sigma_0 \in (0, 1)$. Restricting~\eqref{eq:pp-master} to $n = q^* Q_{\vec{j}} \prod_{p \in \mathcal{F}} p^{a_p} \le N_{\max} := X^{\frac{1}{2}(1 - \sigma_0) - \varepsilon}$ ($a_p \ge 1$ for every $p \in \mathcal{F}$), the simplex count is asymptotic to $(\frac{1 - \sigma_0}{2} - \varepsilon)^{|S|} \frac{(\log X)^{|S|}}{|S|!\prod_{p \in S} \log p}$. Dividing by $(\log X)^{|S|}$, taking $\liminf_{X \to \infty}$, and letting $\sigma_0 \to 0^+$ and $\varepsilon \to 0^+$ yields~\eqref{eq:ACR-smash}.

\emph{Deduction of~\emph{(ii)}.} For any integer $M \ge 1$, pick $k := \max(1, 2 M - s)$ distinct primes in $\mathcal{S}_{\tilde{f}}$ to form $\mathcal{F}$; the same simplex count in~\eqref{eq:pp-master} at the fixed $\sigma_0 \in (0, 1)$ gives $\|S_f\|_{L^2([1, X])}^2 \gg_{f, M} (\log X)^{s + k} \ge (\log X)^{2 M}$ for all large~$X$.

\emph{Deduction of~\emph{(iii)}.} Suppose $|\tilde{f}(p) - \chi^*(p)| \asymp_f p^{-\beta}$ for all $p \ge p_*$ ($p \nmid q^*$).
\begin{itemize}
  \item \emph{Case $0 < \beta < \frac{1}{2}$:} Fix small $\varepsilon > 0$, choose $\sigma_0 := 1 - \beta + \eta \in (0, 1)$ with $0 < \eta < \min(\frac{\varepsilon}{10}, \frac{\beta}{10})$, and put $\theta_0 := 1 - \sigma_0 = \beta - \eta$. Take $\mathcal{N} := \{q^* p : p_* \le p \le P,\; p \nmid q^*\}$ with $P := X^{\frac{\beta}{2 + \beta} - \varepsilon}$ (so $W / N_{\max}^2 \gg_t X^{3/5} \to \infty$). By the Prime Number Theorem, $\sum_{n \in \mathcal{N}} |\mathrm{MT}_Y(n)|^2 \gg_{f, q^*} P^{1 - 2\beta} / \log P$, while~\eqref{eq:Err2-theta} gives $\sum_{n \in \mathcal{N}} |\mathrm{Err}_2(n)|^2 \ll_{f, q^*, t, \eta} (P^5 / \log P) X^{-2\beta + 2\eta}$, whose ratio to the main term is $P^{4 + 2\beta} X^{-2\beta + 2\eta} = X^{2\eta - (4 + 2\beta)\varepsilon} \le X^{-3\varepsilon} \to 0$. Since $|\mathrm{Err}_1(q^* p)| = o(|\mathrm{MT}_Y(q^* p)|)$ uniformly and $\sum |\mathrm{Err}_3|^2 \to 0$,~\eqref{eq:L2-ls-master} gives $\|S_f\|_{L^2([1, X])} \gg_{f, \varepsilon} P^{\frac{1}{2} - \beta}(\log P)^{-1/2} \gg X^{\frac{\beta(1 - 2\beta)}{2(2 + \beta)} - \varepsilon}$.
  \item \emph{Case $\beta \ge \frac{1}{2}$:} Fix $\sigma_0 := 1 - \frac{1}{2}\min(1, \beta) \in [\frac{1}{2}, \frac{3}{4}]$, $\varepsilon := \frac{1}{20}(1 - \sigma_0)$, and $N_{\max} := X^{\frac{2}{5}(1 - \sigma_0) - \varepsilon}$; put $L := \log(N_{\max} / q^*) \asymp_f \log X$. Let $p_1 < \dots < p_k$ be the first $k$ primes $\ge p_*$ not dividing $q^*$, so $p_k \asymp_f k\log(k + 2)$ and $|\tilde{f}(p_i) - \chi^*(p_i)|^2 \ge c_2 p_k^{-2\beta}$ ($1 \le i \le k$). With $R := \lfloor L / \log p_k \rfloor$, the $\binom{R}{k} \ge (R / k)^k$ tuples $(a_1, \dots, a_k) \in \Z_{\ge 1}^k$ with $\sum a_i \le R$ give distinct $m = \prod_{i = 1}^k p_i^{a_i} \le N_{\max} / q^*$ (at $\vec{j} = \vec{0}$), making the sum in~\eqref{eq:pp-master} at least $(c_3 L / (k^{1 + 2\beta}(\log(k + 2))^{1 + 2\beta}))^k$. Choosing $k := \lfloor c_4 L^{\frac{1}{1 + 2\beta}} / \log L \rfloor$ with $c_4 = c_4(f) > 0$ sufficiently small makes the base $\ge \e$ (and $k = o(R)$), yielding $\|S_f\|_{L^2([1, X])}^2 \gg_f \e^k \gg \exp\bigl(2 c_f (\log X)^{\frac{1}{1 + 2\beta}} / \log\log X\bigr)$.
\end{itemize}

\emph{Deduction of~\emph{(iv)}.} For every prime $p \nmid q^*$, since $z_p := \tilde{f}(p)\overline{\chi^*(p)} \in S^1$ satisfies $2(1 - \operatorname{Re} z_p) = |z_p - 1|^2 = |\tilde{f}(p) - \chi^*(p)|^2$, we have $|1 - z_p / p|^2 = (1 - 1 / p)^2 + p^{-1}|z_p - 1|^2$ and hence
\[
  \frac{(1 - 1 / p)^2}{|1 - z_p / p|^2}\left(1 + \frac{|z_p - 1|^2}{(1 - 1 / p)^2}\right)
  = \frac{(1 - 1 / p)^2 + |z_p - 1|^2}{(1 - 1 / p)^2 + p^{-1}|z_p - 1|^2}
  = 1 + \frac{(1 - 1 / p)\,|z_p - 1|^2}{(1 - 1 / p)^2 + p^{-1}|z_p - 1|^2}
  \;\ge\; 1.
\]
Taking the increasing exhaustion $\mathcal{F}_N := \{p \le N : p \nmid q^*\}$ and noting that the convergent tail $\prod_{p > N,\, p \nmid q^*} \frac{(1 - 1 / p)^2}{|1 - z_p / p|^2} \to 1$ as $N \to \infty$ (since $P_\infty > 0$ converges under $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$) proves~\eqref{eq:exact-cancel} (with $\mathcal{E}(\tilde{f}, \chi^*) = +\infty \iff \sum_{p \nmid q^*} |z_p - 1|^2 = \infty$, as the denominator lies in $[1 / 4, 9 / 4]$ and $1 - 1 / p \in [1 / 2, 1)$).

Now fix any finite set $\mathcal{F}_0$ of primes disjoint from $\{p : p \mid q^*\}$, set $P_0 := \prod_{p \in \mathcal{F}_0} p$, and restrict~\eqref{eq:pp-master} to squarefree divisors $m \mid P_0$ with $N_{\max} := X^{\frac{1}{2}(1 - \sigma_0) - \varepsilon}$. For each fixed $m \mid P_0$, the count of $\vec{j} \in \Z_{\ge 0}^s$ with $q^* Q_{\vec{j}} \le N_{\max} / m$ is asymptotic to $(\frac{1 - \sigma_0}{2} - \varepsilon)^s \frac{(\log X)^s}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}$ independently of~$m$. Summing over $m \mid P_0$ gives
\[
  \liminf_{X \to \infty} \frac{\|S_f\|_{L^2([1, X])}^2}{(\log X)^s}
  \;\ge\; \frac{c(q^*, t)\,\bigl(\frac{1 - \sigma_0}{2} - \varepsilon\bigr)^s}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}\,
          P_\infty \prod_{p \in \mathcal{F}_0} \left(1 + \frac{|\tilde{f}(p) - \chi^*(p)|^2}{(1 - 1 / p)^2}\right).
\]
Letting $\varepsilon \to 0^+$, taking the supremum over all finite $\mathcal{F}_0$ disjoint from $\{p : p \mid q^*\}$, and invoking~\eqref{eq:exact-cancel} establishes~\eqref{eq:sdim-E-bound}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:waterbed}]
\emph{Part~(i).} Set $P_0 := \prod_{p \le X_1,\, p \nmid q^*} p$. Take $t = 0$ (so $Y_1 = 0$, $W = Y = \lfloor X \rfloor$, $\mathrm{Err}_3 \equiv 0$), put $N_{\max} := X^{1/8}$, and define $\mathcal{N} := \{n = q^* Q_{\vec{j}} m \le N_{\max} : \vec{j} \in \Z_{\ge 0}^s,\, m \mid P_0\}$. Require $X \ge X_{\mathrm{det}}(q^*, X_1) \ge \max(20, X_1, (q^* P_0)^{16})$ sufficiently large (depending only on $q^*$ and $X_1$) that $W / N_{\max}^2 \ge 16$ and the prefactor times $\kappa(X, 0)$ in~\eqref{eq:L2-ls-master} is at most~$2$. Because $f(p) = \chi^*(p)$ for all $p > X_1$ with $p \nmid q^*$ and $Y \ge X_1$, we have $\alpha_Y(p^k) = 0$ for all $p > X_1$ ($p \nmid q^*$), so $\Pi_Y = \Pi_\infty$, $|\Pi_Y|^2 = P_\infty$, $\Pi_Y(m) = \Pi_\infty(m)$, and at $\sigma = \theta = 1 / 2$ in Proposition~\ref{prop:multi-dim-bessel}(b),
\[
  A_{1/2}(Y)
  = \prod_{\substack{p \le X_1 \\ p \nmid q^*}} \left(1 + \frac{|f(p) - \chi^*(p)|}{p^{1/2} - 1}\right)
  \;\le\; \prod_{p \le X_1} \left(1 + \frac{2}{p^{1/2} - 1}\right)
  =: B_1(X_1),
\]
completely independent of the values $f(p)$. For every $n = q^* Q_{\vec{j}} m \in \mathcal{N}$, $|\alpha_Y(m)| \le 2^{\pi(X_1)}$, $\prod_{p \mid m}(1 - p^{-1/2})^{-1} \le 4^{\pi(X_1)}$, and $m \le P_0$, so~\eqref{eq:Err1-theta}--\eqref{eq:Err2-theta} yield $|\mathrm{Err}_1(n)| \le \sqrt{q^*}\, 8^{\pi(X_1)} P_0^{1/2} B_1(X_1) Y^{-1/2}$ and $|\mathrm{Err}_2(n)| \le 2^{s + 2} C(s, 1/2) B_1(X_1) X^{-1/4}$. Since $|\mathcal{N}| \le 2^{\pi(X_1)}(2\log X)^s$, the total error $E_{\mathrm{tot}} := \bigl(\sum_{n \in \mathcal{N}} (|\mathrm{Err}_1(n)| + |\mathrm{Err}_2(n)|)^2\bigr)^{1/2}$ obeys $E_{\mathrm{tot}}^2 \le C_2(q^*, X_1)(\log X)^s X^{-1/2}$ with $C_2(q^*, X_1)$ independent of~$f$.

On the main-term side, since $X \ge (q^* P_0)^{16}$, every $m \mid P_0$ satisfies $\log(N_{\max} / (q^* m)) \ge \frac{1}{16}\log X =: L$. Every $x \in \R_{\ge 0}^s$ with $\sum_{\ell = 0}^{s - 1} x_\ell \log q_\ell \le L$ lies in $\vec{j} + [0, 1)^s$ where $\vec{j} := (\lfloor x_0 \rfloor, \dots, \lfloor x_{s - 1} \rfloor) \in \Z_{\ge 0}^s$ also obeys $q^* Q_{\vec{j}} m \le N_{\max}$; comparing volumes gives the exact non-asymptotic bound $\#\{\vec{j} \in \Z_{\ge 0}^s : q^* Q_{\vec{j}} m \le N_{\max}\} \ge \frac{16^{-s}(\log X)^s}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}$ simultaneously for every $m \mid P_0$. Summing over $m \mid P_0$ and invoking~\eqref{eq:exact-cancel} yields
\[
  A_{\mathrm{tot}}^2 := \sum_{n \in \mathcal{N}} \bigl|\mathrm{MT}_Y(n)\bigr|^2
  \;\ge\; \frac{c_0(q^*)\, 16^{-s}}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}\,\mathcal{E}(f, \chi^*)\,(\log X)^s.
\]
Since $\mathcal{E}(f, \chi^*) \ge 1$, choosing $X_{\mathrm{det}}(q^*, X_1)$ large enough that $C_2(q^*, X_1) X^{-1/2} \le \frac{c_0(q^*) 16^{-s}}{4\, s!\prod_{\ell = 0}^{s - 1} \log q_\ell}$ forces $E_{\mathrm{tot}} \le \frac{1}{2} A_{\mathrm{tot}}$ uniformly for all phases~$f(p)$, whence $\|\widehat{T}_\phi\|_{\ell^2(\mathcal{N})} \ge \frac{1}{2} A_{\mathrm{tot}}$ and~\eqref{eq:L2-ls-master} gives the first inequality of~\eqref{eq:post-horizon-det} (while letting $\sigma_0 \to 0^+$ in~\eqref{eq:sdim-E-bound} upgrades $16^{-s} / 8$ to $2^{-s}$ as $X \to \infty$). Finally, for each prime $p \le X_1$ with $p \nmid q^*$, write $w_p := |f(p) - \chi^*(p)|^2 \in [0, 4]$ and $x_p := \frac{(1 - 1 / p) w_p}{(1 - 1 / p)^2 + p^{-1} w_p}$. Because $(1 - 1 / p)^2 + p^{-1} w_p \le (1 + 1 / p)^2$ and $w \mapsto \frac{(1 - 1 / p) w}{(1 - 1 / p)^2 + p^{-1} w}$ is increasing on $[0, 4]$,
\[
  \frac{2}{9}\, w_p
  \;\le\; \frac{1 - 1 / p}{(1 + 1 / p)^2}\, w_p
  \;\le\; x_p
  \;\le\; \frac{4(1 - 1 / p)}{(1 + 1 / p)^2}
  \;<\; 4.
\]
Since $x \mapsto \frac{\log(1 + x)}{x}$ decreases on $(0, \infty)$ with $\frac{\log 5}{4} > 0.402 > \frac{2}{5}$, we get $1 + x_p \ge \e^{\frac{2}{5} x_p} \ge \e^{\frac{4}{45} w_p} \ge \e^{w_p / 12}$; multiplying over $p \le X_1$, $p \nmid q^*$ yields the second inequality of~\eqref{eq:post-horizon-det}.

\emph{Part~(ii).} Apply Proposition~\ref{prop:multi-dim-bessel}(c) at $X = X_2$, $t = 0$, $\mathcal{F} := \{p_1\}$ (so $M = s + 1 \ge 2$), and $\theta := \frac{\eta_0\log Q_2}{2\log X_2} \in (0, 1/2]$. Note that $\mathbb{D}(f, \chi^*; X_2)^2 \le \mathbb{D}(f, \chi^*; X_1)^2 + \sum_{p \mid q^*} \frac{1}{p} + \frac{1}{2} Q_2^{-2\eta_0}\sum_{p \le X_2} 1 / p \le 2\log\log(X_1 + 2) + O_{q^*}(1)$, so $L_0, c_{\mathrm{bes}}$ depend only on $q^*, X_1, p_1, f(p_1)$. Splitting~\eqref{eq:Lambda-theta-def} at $X_1$ and $Q_2$:
\begin{itemize}
  \item $p \le X_1$: since $\theta \le 1 / 2$, $\sum_{p \le X_1,\, p \nmid q^*} |f(p) - \chi^*(p)| p^{\theta - 1} \le 2\sum_{p \le X_1} p^{-1/2} \le 4 X_1^{1/2}$;
  \item $X_1 < p \le Q_2$: the sum vanishes identically since $f(p) = \chi^*(p)$;
  \item $Q_2 < p \le X_2$: since $p^\theta \le Q_2^{\eta_0 / 2}$ and $|f(p) - \chi^*(p)| \le Q_2^{-\eta_0}$, the sum is at most $Q_2^{-\eta_0 / 2}(\log\log X_2 + O(1)) = O(1)$.
\end{itemize}
Hence $\Lambda_\theta(X_2) = \frac{\eta_0}{2}\log Q_2 - O_{X_1}(1) \ge \frac{\eta_0}{4}\log Q_2$ once $Q_2$ is sufficiently large, and~\eqref{eq:multi-dim-bessel} gives $\|S_f\|_{L^2([1, X_2])} \gg_{q^*, X_1, p_1, f(p_1), \eta_0} (\log Q_2)^{(s + 1) / 2} \ge \log Q_2$.
\end{proof}

\section{Beyond $\sigma_0 < 1$ and the $k$-step dyadic cascade: proofs of Theorems~\ref{thm:beyond-sigma0} and~\ref{thm:cascade}}\label{sec:beyond-and-cascade}

We first prove the exact convolution reduction to Hal\'asz's mean value theorem needed for Theorem~\ref{thm:beyond-sigma0}(iv).

\begin{lemma}[Exact convolution reduction to Hal\'asz's mean value theorem]\label{lem:halasz-conv}
Let $f : \N \to S^1$ be completely multiplicative, let $\chi^* \pmod{q^*}$ ($q^* > 1$) be primitive, let $t \in \R$, put $\tilde{f}(n) := f(n) n^{-it}$, and assume $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$. Write $D_1(Y) := \sum_{p \le Y,\, p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| / p$.
\begin{enumerate}
  \item[\emph{(a)}] As $Y \to \infty$, $D_1(Y) = o_f(\sqrt{\log\log Y})$, and uniformly for $Y \ge 10$,
  \begin{equation}\label{eq:HR-log-sum}
    \frac{1}{Y}\sum_{1 \le d \le Y} \bigl|\alpha_Y(d)\bigr|\bigl(\log(Y / d) + 1\bigr)^s
    \;\ll_s\; \frac{\e^{D_1(Y)}}{\log Y}.
  \end{equation}
  \item[\emph{(b)}] Let $h(n) := \ind_{(n, q^*) = 1}\,\tilde{f}(n)\overline{\chi^*(n)}$. For every $m \in \N$ with $\gcd(m, q^*) = 1$ and $m \le Y^{1/2}$ (so $U := Y / m \ge Y^{1/2}$), we have the exact uniform asymptotic (as $Y \to \infty$)
  \begin{equation}\label{eq:MY-halasz}
    M_Y(m)
    = \left(\prod_{p^{a_p} \parallel m} \frac{\bigl(\tilde{f}(p) - \chi^*(p)\bigr)\tilde{f}(p)^{a_p - 1}}{1 - 1 / p}\right)
      \left(\Pi_U + o_f(1) + O_{q^*}\!\left(\frac{2^{\omega(m)}\,(m / \varphi(m))^2\,\e^{D_1(Y)}}{\log Y}\right)\right),
  \end{equation}
  where $|\Pi_U|^2 = \prod_{p \le U,\, p \nmid q^*} \frac{(1 - 1 / p)^2}{(1 - 1 / p)^2 + p^{-1}|\tilde{f}(p) - \chi^*(p)|^2} \to P_\infty \in (0, 1]$ as $U \to \infty$, and the $o_f(1)$ term depends only on~$f$ and~$U$ (uniformly in~$m$).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(a).} For any fixed $P_0 \ge 2$, splitting $D_1(Y)$ at $P_0$ and applying Cauchy--Schwarz on $(P_0, Y]$ gives $D_1(Y) \le O_{P_0}(1) + \sqrt{2(\sum_{p > P_0,\, p \nmid q^*} (1 - \operatorname{Re} z_p) / p)(\log\log Y + O(1))}$; since the tail tends to~$0$ as $P_0 \to \infty$, we obtain $D_1(Y) = o_f(\sqrt{\log\log Y})$.

Because $|\alpha_Y|$ is nonnegative, multiplicative, and satisfies $|\alpha_Y(p^k)| \le 2$ for all prime powers, Halberstam--Richert's theorem~\cite[Theorem~1]{HR1979} (see also~\cite[Theorem~III.3.5]{Ten2015}) gives $A(u) := \sum_{1 \le d \le u} |\alpha_Y(d)| \ll \frac{u}{\log u}\e^{D_1(Y)}$ for every $u \ge 2$. Splitting~\eqref{eq:HR-log-sum} at $Y^{1/2}$:
\begin{itemize}
  \item $d \le Y^{1/2}$ contributes $\le (\log Y + 1)^s A(Y^{1/2}) \ll Y^{1/2}(\log Y)^{s - 1}\e^{D_1(Y)} \ll_s \frac{Y \e^{D_1(Y)}}{\log Y}$;
  \item on $(Y^{1/2}, Y]$, Stieltjes integration by parts gives
  \[
    \sum_{Y^{1/2} < d \le Y} |\alpha_Y(d)|\bigl(\log(Y / d) + 1\bigr)^s
    \;\le\; A(Y) + s\int_{Y^{1/2}}^{Y} A(u)\bigl(\log(Y / u) + 1\bigr)^{s - 1}\,\frac{du}{u}.
  \]
  Since $A(u) / u \ll \frac{\e^{D_1(Y)}}{\log Y}$ uniformly on $[Y^{1/2}, Y]$, substituting $v = \log(Y / u)$ bounds the integral by $\ll \frac{Y \e^{D_1(Y)}}{\log Y}\int_0^\infty (v + 1)^{s - 1}\e^{-v}\, dv \ll_s \frac{Y \e^{D_1(Y)}}{\log Y}$, proving~\eqref{eq:HR-log-sum}.
\end{itemize}

\emph{Part~(b).} For any $m \in \N$ with $\gcd(m, q^*) = 1$ and $m \le Y^{1/2}$, recall $M_Y(m) = \sum_{1 \le d' \le U} \frac{\alpha_Y(m d')\overline{\chi^*(d')}}{d'}$ with $U := Y / m \ge Y^{1/2}$. Since every $p \mid m$ satisfies $p \le Y$,~\eqref{eq:alphaY-def} implies $\alpha_Y(m d')\overline{\chi^*(d')} = \alpha_Y(m)\, g_Y^{[m]}(d')$, where $g_Y^{[m]}$ is the multiplicative function given by $g_Y^{[m]}(p^r) := z_p^r$ if $p \mid m$ ($r \ge 0$), $(z_p - 1) z_p^{r - 1}$ if $p \nmid m q^*$ and $p \le Y$ ($r \ge 1$), and $0$ if $p \mid q^*$ or $p > Y$ ($r \ge 1$). We check the exact Dirichlet convolution identity
\begin{equation}\label{eq:exact-halasz-conv}
  \bigl(\ind_{(\cdot, m q^*) = 1} * g_Y^{[m]}\bigr)(n) \;=\; h(n) \qquad (1 \le n \le Y)
\end{equation}
at every prime power $p^k \le Y$ ($k \ge 1$): if $p \mid q^*$, both sides vanish; if $p \nmid m q^*$, the left side is $1 + \sum_{r = 1}^k (z_p - 1) z_p^{r - 1} = z_p^k = h(p^k)$; if $p \mid m$, only the divisor $a = 1$ satisfies $(a, m q^*) = 1$, leaving $g_Y^{[m]}(p^k) = z_p^k = h(p^k)$.

Summing~\eqref{eq:exact-halasz-conv} over $1 \le n \le U$ and using $\sum_{1 \le a \le V,\, (a, m q^*) = 1} 1 = \frac{\varphi(m q^*)}{m q^*} V + O(2^{\omega(m q^*)})$ yields
\[
  \sum_{1 \le n \le U} h(n)
  = \frac{\varphi(m q^*)}{m q^*}\, U\sum_{1 \le d' \le U} \frac{g_Y^{[m]}(d')}{d'}
    + O\!\left(2^{\omega(m q^*)}\sum_{1 \le d' \le U} \bigl|g_Y^{[m]}(d')\bigr|\right).
\]
Dividing by $\frac{\varphi(m q^*)}{m q^*} U = \frac{\varphi(q^*)}{q^*}\bigl(\prod_{p \mid m}(1 - 1 / p)\bigr) U$ and multiplying by $\alpha_Y(m) = \prod_{p^{a_p} \parallel m} (\tilde{f}(p) - \chi^*(p))\tilde{f}(p)^{a_p - 1}$ gives
\begin{equation}\label{eq:MY-to-h}
\begin{aligned}
  M_Y(m)
  &= \left(\prod_{p^{a_p} \parallel m} \frac{(\tilde{f}(p) - \chi^*(p))\tilde{f}(p)^{a_p - 1}}{1 - 1 / p}\right) \\
  &\quad \times \left(\frac{q^*}{\varphi(q^*)}\,\frac{1}{U}\sum_{1 \le n \le U} h(n)
          + O_{q^*}\!\left(\frac{2^{\omega(m)}\, m}{\varphi(m)\, U}\sum_{1 \le d' \le U} \bigl|g_Y^{[m]}(d')\bigr|\right)\right).
\end{aligned}
\end{equation}
Because $|g_Y^{[m]}(p^r)| \le 2$ for all prime powers, Halberstam--Richert~\cite[Theorem~1]{HR1979} gives
\[
  \frac{1}{U}\sum_{1 \le d' \le U} \bigl|g_Y^{[m]}(d')\bigr|
  \;\ll\; \frac{1}{\log U}\exp\!\left(D_1(Y) + \sum_{p \mid m} \frac{1}{p}\right)
  \;\ll\; \frac{(m / \varphi(m))\,\e^{D_1(Y)}}{\log Y}.
\]
Finally, since $h : \N \to \{0\} \cup S^1$ is multiplicative with $\sum_p \frac{1 - \operatorname{Re} h(p)}{p} = \mathbb{D}(\tilde{f}, \chi^*; \infty)^2 < \infty$, Hal\'asz's mean value theorem~\cite{Hal1968} (see also~\cite[Chapter~III.4]{Ten2015}) gives
\[
  \frac{1}{U}\sum_{1 \le n \le U} h(n)
  = \prod_{p \le U} \left(1 - \frac{1}{p}\right)\left(1 + \sum_{k = 1}^\infty \frac{h(p^k)}{p^k}\right) + o_f(1)
  = \frac{\varphi(q^*)}{q^*}\,\Pi_U + o_f(1)
  \qquad (U \to \infty).
\]
Inserting both estimates into~\eqref{eq:MY-to-h} establishes~\eqref{eq:MY-halasz}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:beyond-sigma0}]
\emph{Part~(i) (stretched-exponential decay).} Assume $|\tilde{f}(p) - \chi^*(p)| \le C\exp(-c(\log p)^\eta)$ ($c > 0$, $0 < \eta < 1$). Set $\theta := \frac{c}{2}(\log X)^{\eta - 1} \in (0, 1/2]$ for large~$X$. For every $p \le X$, $\theta\log p \le \frac{c}{2}(\log p)^\eta$ (since $\eta - 1 < 0$), so $\sum_{p \le X,\, p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| p^{\theta - 1} \le C\sum_{p \le X} \exp(-\frac{c}{2}(\log p)^\eta) / p = O_{c, \eta, C}(1)$. Hence $\Lambda_\theta(X) = \frac{c}{2}(\log X)^\eta - O_{c, \eta, C}(1)$, and Proposition~\ref{prop:multi-dim-bessel}(c) yields $\|S_f\|_{L^2([1, X])} \gg_{f, \mathcal{F}} (\log X)^{(s + |\mathcal{F}|)\eta / 2}$ (giving $(\log X)^M$ for all $M \ge 1$ when $|S| = \infty$). For the uniform $\mathcal{E}(\tilde{f}, \chi^*)$ bound, fix any finite $\mathcal{F}_0$ disjoint from $\{p : p \mid q^*\}$, put $P_0 := \prod_{p \in \mathcal{F}_0} p$, and take $\mathcal{N} := \{q^* Q_{\vec{j}} m \le N_{\max} : m \mid P_0\}$ with $N_{\max} := \exp(\frac{1}{3}\Lambda_\theta(X))$ in Proposition~\ref{prop:multi-dim-bessel}(a)--(b); using $|\Pi_Y|^2 \to P_\infty$, taking $\sup_{\mathcal{F}_0}$, and invoking~\eqref{eq:exact-cancel} yields $\liminf_{X \to \infty} \|S_f\|_{L^2([1, X])}^2 / (\log X)^{s\eta} \gg_{q^*, t, c, \eta} \mathcal{E}(\tilde{f}, \chi^*)$.

\emph{Part~(ii) (logarithmic decay for any $A > 0$).} Assume $|\tilde{f}(p) - \chi^*(p)| \le C(\log p)^{-A}$ ($A, C > 0$). For large~$X$, set $\theta := \frac{A\log\log X + \log\log\log X}{\log X} \in (0, 1/2]$, and split $p \le X$ at $u_1 := \exp(1 / \theta)$ and $u_2 := X^{1/2}$:
\begin{itemize}
  \item $p \le u_1$: $p^\theta \le \e$, and $\sum_{p \ge 2} \frac{1}{p(\log p)^A} < \infty$ (for every $A > 0$), giving $O_{A, C}(1)$;
  \item $u_1 < p \le X^{1/2}$: $p^\theta \le (\log X)^{A / 2}(\log\log X)^{1/2}$ and $(\log p)^{-A} \le \theta^A$, so the sum is $\ll_A (\log X)^{-A / 2}(\log\log X)^{A + 2} = o(1)$;
  \item $X^{1/2} < p \le X$: writing $\vartheta(u) := \sum_{X^{1/2} < p \le u} \log p \le 2 u$ (Chebyshev) and using $\frac{1}{p(\log p)^A} \le \frac{2^{A + 1}}{(\log X)^{A + 1}}\frac{\log p}{p}$, partial summation gives
  \[
    \sum_{X^{1/2} < p \le X} \frac{p^{\theta - 1}}{(\log p)^A}
    \;\le\; \frac{2^{A + 3}\, X^\theta}{(\theta\log X)\,(\log X)^A}
    \;=\; \frac{2^{A + 3}\log\log X}{A\log\log X + \log\log\log X}
    \;\le\; \frac{2^{A + 3}}{A}.
  \]
\end{itemize}
Therefore $\Lambda_\theta(X) = A\log\log X + \log\log\log X - O_{A, C}(1)$, and Proposition~\ref{prop:multi-dim-bessel} gives both $\liminf_{X \to \infty} \|S_f\|_{L^2([1, X])}^2 / (\log\log X)^s \gg_{q^*, t, A} \mathcal{E}(\tilde{f}, \chi^*)$ and $\|S_f\|_{L^2([1, X])} \gg_{f, \mathcal{F}} (\log\log X)^{(s + |\mathcal{F}|) / 2}$. When $|\tilde{f}(p) - \chi^*(p)| \asymp_f (\log p)^{-A}$ for $p \ge p_*$, note $\e^{-\Lambda_\theta(X)} \ll_{A, C} (\log X)^{-A}(\log\log X)^{-1}$. Taking $\mathcal{N} := \{q^* p : p_* \le p \le P,\, p \nmid q^*\}$ with $P := c_5\,(\log X)^{A / 2}(\log\log X)^{(1 - A) / 2}$ ($c_5 > 0$ small) gives $|\mathrm{Err}_1(q^* p)| = o(|\mathrm{MT}_Y(q^* p)|)$ uniformly, $\sum |\mathrm{Err}_3|^2 \to 0$, $\sum |\mathrm{MT}_Y(n)|^2 \gg_{f, q^*} c_5 (\log X)^{A / 2} / (\log\log X)^{(5 A + 1) / 2}$, and $\sum |\mathrm{Err}_2(n)|^2 \ll_{f, q^*, t, A} c_5^5 (\log X)^{A / 2} / (\log\log X)^{(5 A + 1) / 2}$; choosing $c_5$ small proves~\eqref{eq:log-decay-L2}.

\emph{Part~(iii) (arbitrary $D_1(\infty) < \infty$).} Because $\tau(U)$ sums over strict $p > U$ and is therefore right-continuous in~$U$, the map $M \mapsto \e^M\tau(X^{1 / M})$ is left-continuous, so the supremum $Z(X)$ itself satisfies $\e^{Z(X)}\tau(X^{1 / Z(X)}) \le 1$. Put $\theta := Z(X) / \log X \in (0, 1/2]$ and split $p \le X$ at $U := X^{1 / Z(X)}$: $p \le U$ gives $\le \e D_1(\infty)$ and $U < p \le X$ gives $\le \e^{Z(X)}\tau(X^{1 / Z(X)}) \le 1$, so $\Lambda_\theta(X) \ge Z(X) - 4\e D_1(\infty) - 4$ and Proposition~\ref{prop:multi-dim-bessel}(c) gives $\|S_f\|_{L^2([1, X])} \gg_{f, \mathcal{F}} Z(X)^{(s + |\mathcal{F}|) / 2}$.

\emph{Part~(iv) (general $\mathbb{D}(\tilde{f}, \chi^*; \infty) < \infty$).} By Proposition~\ref{prop:multi-dim-bessel}(a) and Lemma~\ref{lem:halasz-conv}(a), $|\mathrm{Err}_2(n)| \ll_{q^*, t} \frac{n^2 \e^{D_1(X)}}{\log X}$ with $D_1(X) = o(\sqrt{\log\log X})$. By Lemma~\ref{lem:halasz-conv}(b), uniformly for $n = q^* Q_{\vec{j}} m \in \mathcal{N}$ with $m \le (\log X)^{1/2}$, $M_Y(m) = \bigl(\prod_{p^{a_p} \parallel m} \frac{(\tilde{f}(p) - \chi^*(p))\tilde{f}(p)^{a_p - 1}}{1 - 1 / p}\bigr)(\Pi_{Y / m} + o_f(1))$ with $|\Pi_{Y / m}|^2 \to P_\infty > 0$.
\begin{itemize}
  \item For~\eqref{eq:Dfin-univ}: fix finite $\mathcal{F}_0$ disjoint from $\{p \mid q^*\}$, set $P_0 := \prod_{p \in \mathcal{F}_0} p$, and take $\mathcal{N} := \{q^* Q_{\vec{j}} m \le N_0 : m \mid P_0\}$ with $N_0 := (\log X)^{1/2}\e^{-D_1(X)}(\log\log X)^{-(s + 1)}$. Then $\sum_{n \in \mathcal{N}} |\mathrm{Err}_2(n)|^2 \ll (\log\log X)^{-3 s - 4} \to 0$, and for each $m \mid P_0$, $\#\{\vec{j} : q^* Q_{\vec{j}} \le N_0 / m\} \sim \frac{2^{-s}(\log\log X)^s}{s!\prod_{\ell = 0}^{s - 1} \log q_\ell}$. Applying~\eqref{eq:L2-ls-master}, taking $\sup_{\mathcal{F}_0}$, and invoking~\eqref{eq:exact-cancel} yields~\eqref{eq:Dfin-univ}.
  \item For~\eqref{eq:Dfin-simplex}: put $N_0' := (\log X)^{1/2}\e^{-D_1(X)}(\log\log X)^{-(s + |\mathcal{F}| + 1)}$ and $\mathcal{N} := \{q^* Q_{\vec{j}}\prod_{p \in \mathcal{F}} p^{a_p} \le N_0' : \vec{j} \in \Z_{\ge 0}^s,\, a_p \ge 1\}$. Then $\sum |\mathrm{Err}_2|^2 + \sum |\mathrm{Err}_3|^2 \to 0$ and $|\mathcal{N}| \sim \frac{2^{-(s + |\mathcal{F}|)}(\log\log X)^{s + |\mathcal{F}|}}{(s + |\mathcal{F}|)!\prod_{p \in \{p \mid q^*\} \cup \mathcal{F}} \log p}$, yielding~\eqref{eq:Dfin-simplex}.
  \item For~\eqref{eq:Dfin-prime-energy}: put $N_1(X) := (\log X)^{2/5}\e^{-D_1(X)}(\log\log X)^{-1}$ and $\mathcal{N} := \{q^* p : p \le N_1(X) / q^*,\, p \nmid q^*\}$. Then $\sum |\mathrm{Err}_3|^2 \to 0$ and $\sum |\mathrm{Err}_2|^2 \ll \e^{-3 D_1(X)}(\log\log X)^{-5} \to 0$, giving~\eqref{eq:Dfin-prime-energy}. When $|\tilde{f}(p) - \chi^*(p)| \gg (\log\log p)^{-B}$ ($B \in (\frac{1}{2}, 1]$), taking $P := (\log X)^{1/2 - \varepsilon}$ in $\mathcal{N} = \{q^* p : p \le P,\, p \nmid q^*\}$ gives $\sum |\mathrm{Err}_2|^2 \ll \frac{P^5 \e^{2 D_1(X)}}{(\log P)(\log X)^2} = o\bigl(\frac{P}{(\log P)(\log\log P)^{2 B}}\bigr)$, yielding $\|S_f\|_{L^2([1, X])} \gg_{f, \varepsilon} (\log X)^{1/4 - \varepsilon}$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cascade}]
Throughout, put $D_\infty := \mathbb{D}(\tilde{f}, \chi^*; \infty)^2 < \infty$, and recall from Lemma~\ref{lem:halasz-conv}(a) that $D_1(X) = o_f(\sqrt{\log\log X})$ as $X \to \infty$ (proved completely elementarily by Cauchy--Schwarz).

\emph{Part~(i) (sharp $\Omega(\sqrt{\log X})$ cascade).} Set $\kappa := \frac{c_*(q^*)}{9\e^3}\e^{-D_\infty}$, $c_{\mathrm{cas}} := \frac{\kappa}{15} = \frac{c_*(q^*)}{135\e^3}\e^{-D_\infty}$, and $\theta_1 := \frac{4 c_{\mathrm{cas}}^2}{\kappa^2} = \frac{4}{225} \in (0, 1/2]$. Suppose for contradiction that for some sufficiently large $X_1 \ge X_0(f, \chi^*, t)$, every $X \in [X_1,\, \exp(X_1^{0.15})]$ obeys
\begin{equation}\label{eq:sqrt-contra}
  \max_{1 \le N \le X} \bigl|S_f(N)\bigr| \;<\; c_{\mathrm{cas}}\sqrt{\log X}.
\end{equation}
Define dyadic angle thresholds $A_0 := 10\log\log X_1$ and $A_j := \min(2^j A_0,\; 2\theta_1\log X_1)$ for $0 \le j \le k$, where $k := \lceil \log_2(\frac{2\theta_1\log X_1}{A_0}) \rceil \le 2\log\log X_1$. Thus $A_k = 2\theta_1\log X_1$ and $A_j \le 2 A_{j - 1}$ for every $1 \le j \le k$. Set $\eta_j := \e^{-A_j}$, and partition $\{p \le X_1 : p \nmid q^*,\, \tilde{f}(p) \ne \chi^*(p)\}$ into
\begin{align*}
  \mathcal{B}_0 &:= \bigl\{p \le X_1 : p \nmid q^*,\; |\tilde{f}(p) - \chi^*(p)| \ge \eta_0\bigr\}, \\
  \mathcal{B}_j &:= \bigl\{p \le X_1 : p \nmid q^*,\; \eta_j \le |\tilde{f}(p) - \chi^*(p)| < \eta_{j - 1}\bigr\} \qquad (1 \le j \le k), \\
  \mathcal{U}   &:= \bigl\{p \le X_1 : p \nmid q^*,\; 0 < |\tilde{f}(p) - \chi^*(p)| < \eta_k\bigr\}.
\end{align*}
For each $0 \le j \le k$, define the collision scale $X_{2, j}$ by $\log X_{2, j} := \exp(3 A_j)$. Observe that
\[
  (\log X_1)^{30} \;=\; \log X_{2, 0} \;\le\; \log X_{2, j} \;\le\; \log X_{2, k} \;=\; X_1^{24 / 225} \;<\; X_1^{0.15},
\]
so every $X_{2, j}$ lies strictly inside $[X_1,\, \exp(X_1^{0.15})]$ and obeys~\eqref{eq:sqrt-contra}.

We claim that $|\mathcal{B}_j| < 2 H_j$ for every $0 \le j \le k$, where $H_j := \bigl\lceil 144\e^3\e^{D_\infty} c_{\mathrm{cas}}\sqrt{\log X_{2, j}} \bigr\rceil$. Suppose instead that $|\mathcal{B}_j| \ge 2 H_j$ for some $0 \le j \le k$. Since $H_j \ll_f X_1^{12 / 225} < X_1 =: P_{\max}$ for large $X_1$, there exist $H_j$ distinct primes in $\mathcal{B}_j \cap (H_j, X_1]$ satisfying $|\tilde{f}(p) - \chi^*(p)| \ge \eta_j = (\log X_{2, j})^{-1/3}$. Applying Proposition~\ref{prop:crt-and-bessel}(a) at scale $X = X_{2, j}$ with $P_{\max} = X_1$, $\eta_0 = \eta_j$ (so $K_{\max} \le 4(\log X_{2, j})^{1/3}$), and noting $\log X_1 \le (\log X_{2, j})^{1 / 30}$:
\begin{itemize}
  \item $\Lambda_\Gamma \ll_f H_j K_{\max} \log X_1 \ll_f (\log X_{2, j})^{1/2 + 1/3 + 1/30} = (\log X_{2, j})^{13 / 15}$, while $\Phi(H_j, q^*)(D + 2 D_1 + 10)\e^{2 D + 3 D_1} \ll_{f, q^*} (\log X_{2, j})^{o(1)}$, verifying~\eqref{eq:rot-cond};
  \item $(|t| + 1) H_j \ll_{f, t} (\log X_{2, j})^{1/2} \ll \frac{1}{10}\exp\bigl((\log X_{2, j})^{1 - o(1)}\bigr)$, verifying~\eqref{eq:rot-t-cond}.
\end{itemize}
Hence Proposition~\ref{prop:crt-and-bessel}(a) yields $\max_{N \le X_{2, j}} |S_f(N)| \ge \frac{1}{144\e^3} H_j \e^{-D_\infty} \ge c_{\mathrm{cas}}\sqrt{\log X_{2, j}}$, contradicting~\eqref{eq:sqrt-contra}. Thus $|\mathcal{B}_j| < M_j := 2 H_j \ll_f \exp(\frac{3}{2} A_j)$ for every $0 \le j \le k$.

Now bound the Bessel energy $\sum_{p \le X_1,\, p \nmid q^*} |\tilde{f}(p) - \chi^*(p)| p^{\theta_1 - 1}$ across all bands:
\begin{itemize}
  \item \emph{On $\mathcal{B}_0$:} Put $U_0 := \max(3, M_0)^2 \ll_f (\log X_1)^{30}$, so $U_0^{\theta_1} \ll_f (\log X_1)^{8 / 15}$. Splitting $\mathcal{B}_0$ at $U_0$ gives $\le U_0^{\theta_1} D_1(X_1) + 2 M_0 U_0^{\theta_1 - 1} \ll_f (\log X_1)^{8 / 15}\sqrt{\log\log X_1} = o(\log X_1)$.
  \item \emph{On $\mathcal{B}_j$ ($1 \le j \le k$):} Put $U_j := \max(3, M_j)^2 \ll_f \exp(3 A_j) \le \exp(6 A_{j - 1})$. Splitting $\mathcal{B}_j$ at $U_j$ and using $|\tilde{f}(p) - \chi^*(p)| < \eta_{j - 1} = \e^{-A_{j - 1}}$ gives $\ll_f \exp((-1 + 6\theta_1) A_{j - 1})\log\log X_1 = \exp(-\frac{201}{225} A_{j - 1})\log\log X_1 \le (\log X_1)^{-8}$, summing over $k \le 2\log\log X_1$ bands to $o(1)$.
  \item \emph{On $\mathcal{U}$:} Since $p^{\theta_1} \le \e^{\theta_1\log X_1}$ and $|\tilde{f}(p) - \chi^*(p)| < \e^{-2\theta_1\log X_1}$, this contributes $o(1)$.
\end{itemize}
Consequently, $\Delta_{\theta_1}^{\mathrm{sh}}(X_1) = \theta_1\log X_1 - o(\log X_1) \ge \frac{1}{2}\theta_1\log X_1 > 0$ for large $X_1$, and Proposition~\ref{prop:crt-and-bessel}(b) yields $\max_{1 \le N \le X_1} |S_f(N)| \ge \kappa\sqrt{\frac{1}{2}\theta_1\log X_1} = \sqrt{2}\, c_{\mathrm{cas}}\sqrt{\log X_1}$, contradicting~\eqref{eq:sqrt-contra} at $X = X_1$.

\emph{Part~(ii) (near-logarithmic $\Omega((\log X)^{1 - \varepsilon})$ for $|S| \ge 2$).} Choose a finite subset $\mathcal{F} \subseteq \mathcal{S}_{\tilde{f}}$ with $M := s + |\mathcal{F}| \ge 2$. Assume $\varepsilon \in (0, \frac{1}{4})$ and suppose for contradiction that $\max_{1 \le N \le X} |S_f(N)| \le (\log X)^\alpha$ with $\alpha := 1 - \frac{3\varepsilon}{4}$ for all large~$X$. For large $X_1$, set $\theta_1 := (\log X_1)^{-\varepsilon / 4}$ and $L_{\mathrm{goal}} := \theta_1\log X_1 = (\log X_1)^{1 - \varepsilon / 4}$. Define $A_0 := 10\log\log X_1$, $A_j := \min(2^j A_0,\; 2 L_{\mathrm{goal}})$ ($0 \le j \le k \le 2\log\log X_1$), $\eta_j := \e^{-A_j}$, and $\log X_{2, j} := \exp(\frac{2}{\varepsilon} A_j)$ (so $\eta_j = (\log X_{2, j})^{-\varepsilon / 2}$). With $P_{\max} = X_1$ and $H_j := \bigl\lceil 144\e^3\e^{D_\infty}(\log X_{2, j})^\alpha \bigr\rceil$, we have $\log X_1 \le (\log X_{2, j})^{\varepsilon / 20}$, $\log H_k \le \frac{4}{\varepsilon} L_{\mathrm{goal}} = o(\log X_1)$ (so $H_j < X_1$), and $\Lambda_\Gamma(X_{2, j}) \ll_f (\log X_{2, j})^{1 - \frac{\varepsilon}{5}}$, so Proposition~\ref{prop:crt-and-bessel}(a) forces $|\mathcal{B}_j| < M_j := 2 H_j \ll_f \exp(\frac{2}{\varepsilon} A_j)$ for all $0 \le j \le k$. Setting $U_j := \max(3, M_j)^2 \ll_f \exp(\frac{4}{\varepsilon} A_j)$, we get $U_0^{\theta_1} \le 2$ on $\mathcal{B}_0$ and $\eta_{j - 1} U_j^{\theta_1} \ll_f \exp(-A_{j - 1} + \frac{8\theta_1}{\varepsilon} A_{j - 1}) \le (\log X_1)^{-5}$ for $1 \le j \le k$. Hence $\Lambda_{\theta_1}(X_1) \ge \frac{1}{2} L_{\mathrm{goal}}$, and Proposition~\ref{prop:multi-dim-bessel}(c) (with $M \ge 2$) yields $\max_{N \le X_1} |S_f(N)| \ge \|S_f\|_{L^2([1, X_1])} \gg_f L_{\mathrm{goal}}^{M / 2} \ge (\log X_1)^{1 - \varepsilon / 4}$, contradicting $\le (\log X_1)^{1 - 3\varepsilon / 4}$.

\emph{Part~(iii) (sub-polynomial defect).} Assume $\rho \in (0, 1)$ satisfies $\rho > \max(\frac{1}{2}, \frac{2}{|S|})$ (or any $\rho \in (0, 1)$ when $D_1(\infty) < \infty$ and $|S| = \infty$). Pick finite $\mathcal{F} \subseteq \mathcal{S}_{\tilde{f}}$ so that $M := s + |\mathcal{F}|$ obeys $\frac{2}{M\rho} < 1$ (forcing $M \ge 3$), and fix $\rho' \in (0, \rho)$ still obeying $\frac{2}{M\rho'} < 1$ and $\rho' > \frac{1}{2}$ (if $D_1(\infty) = \infty$). Suppose $\max_{N \le X} |S_f(N)| \le \log X / E(X)$ for all large~$X$, where $E(X) := \exp((\log\log X)^{\rho'})$. For large $X_1$, set $L_{\mathrm{goal}} := (\log X_1)^{2 / M}$, $\theta_1 := (\log X_1)^{2 / M - 1} \in (0, 1/2]$, $A_0 := 10\log\log X_1$, $A_j := \min(2^j A_0,\; 2 L_{\mathrm{goal}})$ ($0 \le j \le k \le 2\log\log X_1$), $\eta_j := \e^{-A_j}$, and $\log\log X_{2, j} := (4 A_j)^{1 / \rho'}$ (so $\log E(X_{2, j}) = 4 A_j$). Setting $H_j := \bigl\lceil 144\e^3\e^{D_\infty}\frac{\log X_{2, j}}{E(X_{2, j})} \bigr\rceil$, we have $\log H_k \le 8^{1 / \rho'}(\log X_1)^{\frac{2}{M\rho'}} = o(\log X_1)$ (so $H_j < X_1$), $\log X_1 \le \exp(\frac{1}{10} A_j)$, and $3 D_1(X_{2, j}) = o(A_j)$, verifying~\eqref{eq:rot-cond}--\eqref{eq:rot-t-cond} at every $X_{2, j}$. Thus $|\mathcal{B}_j| < M_j := 2 H_j \le \exp((4 A_j)^{1 / \rho'})$. Putting $U_j := \max(3, M_j)^2$ gives $\frac{\theta_1\log U_j}{A_j} \ll_{\rho'} (\log X_1)^{\frac{2}{M\rho'} - 1} \to 0$ for $1 \le j \le k$ and $U_0^{\theta_1} \le 2$, so $\Lambda_{\theta_1}(X_1) \ge \frac{1}{2} L_{\mathrm{goal}}$, and Proposition~\ref{prop:multi-dim-bessel}(c) gives $\max_{N \le X_1} |S_f(N)| \gg_f L_{\mathrm{goal}}^{M / 2} = \log X_1$, contradicting $\le \log X_1 / E(X_1)$.
\end{proof}

\section{Box-periodicity projection and $S$-unit Wick hypercontractivity: proofs of Theorem~\ref{thm:kmt-main} and Corollary~\ref{cor:kmt-full}}\label{sec:kmt-proj-wick}

Throughout Subsections~\ref{subsec:proj}--\ref{subsec:wick} (and in the proof of Theorem~\ref{thm:kmt-main}(iii) in Subsection~\ref{subsec:kmt-proof}), assume $q^* > 1$ and $d := |S| \ge 2$ as in Theorem~\ref{thm:kmt-main}(iii) (note that Lemma~\ref{lem:fourier-fold} holds for every $q^* > 1$ and finite $S \supseteq \{p : p \mid q^*\}$, including $d = 1$). Enumerate $S = \{p_1, \dots, p_s, p_{s + 1}, \dots, p_d\}$, where $p_1, \dots, p_s$ are the distinct prime divisors of $q^*$ ($s := \omega(q^*) \ge 1$) and $p_{s + 1}, \dots, p_d$ are the remaining primes of $S$ not dividing $q^*$ ($u_0 := d - s \ge 0$). Set $\alpha_i := \tilde{f}(p_i) \in S^1$ for $1 \le i \le d$ (so $\alpha_i \ne \chi^*(p_i)$ for $s < i \le d$). For $\vec{a} = (a_1, \dots, a_d) \in \Z_{\ge 0}^d$, write $p^{\vec{a}} := \prod_{i = 1}^d p_i^{a_i}$ and $\alpha^{\vec{a}} := \prod_{i = 1}^d \alpha_i^{a_i}$. Throughout Section~\ref{sec:kmt-proj-wick}, for functions on $\R / L_B \Z$ we abbreviate $\|\cdot\|_{L^p} := \|\cdot\|_{L^p(\R / L_B \Z)} = \bigl(\frac{1}{L_B}\int_0^{L_B} |\cdot|^p\, du\bigr)^{1 / p}$.

\subsection{Exact Fourier representation and box-periodicity projection}\label{subsec:proj}

\begin{lemma}[Exact Fourier series, convolution, and $Q_-$-period folding]\label{lem:fourier-fold}
Define the $q^*$-periodic function $g(v) := S_{\chi^*}(v) - L(0, \chi^*)$ on $\R$, where $S_{\chi^*}(v) := \sum_{1 \le n \le v} \chi^*(n)$ for $v \ge 0$ (extended $q^*$-periodically to $\R$) and $L(0, \chi^*) = -\frac{1}{q^*}\sum_{a = 1}^{q^* - 1} a\,\chi^*(a) = \frac{1}{q^*}\int_0^{q^*} S_{\chi^*}(v)\, dv$.
\begin{enumerate}
  \item[\emph{(a)}] We have $\|g\|_\infty \le 2 q^*$, $\int_0^{q^*} g(v)\, dv = 0$, and the $L^2(\R / q^*\Z)$ Fourier expansion
  \begin{equation}\label{eq:g-fourier}
    g(v) = C_{\chi^*} \sum_{r \in \Z \setminus \{0\}} \frac{\overline{\chi^*(r)}}{r}\, e\!\left(\frac{r v}{q^*}\right),
    \qquad
    C_{\chi^*} := \frac{\overline{\chi^*(-1)}\,\tau(\chi^*)}{2\pi i},
  \end{equation}
  where $|\tau(\chi^*)| = \sqrt{q^*}$ and $|C_{\chi^*}|^2 = \frac{q^*}{4\pi^2}$. In particular,
  \begin{equation}\label{eq:K0-exact}
    K_0 := \frac{1}{q^*}\int_0^{q^*} |g(v)|^2\, dv
         = |C_{\chi^*}|^2 \sum_{r \in \Z \setminus \{0\}} \frac{|\chi^*(r)|^2}{r^2}
         = \frac{q^*}{12}\prod_{p \mid q^*}\left(1 - \frac{1}{p^2}\right) > 0.
  \end{equation}
  \item[\emph{(b)}] For every integer $n \ge 1$, $\tilde{f}(n) = (\chi^* * \beta)(n)$, where $\beta$ is supported on $S$-smooth integers $p^{\vec{a}}$ ($\vec{a} \in \Z_{\ge 0}^d$) with
  \[
    \beta(p^{\vec{a}}) := \left(\prod_{\substack{s < i \le d \\ a_i \ge 1}} \bigl(1 - \chi^*(p_i)\overline{\alpha_i}\bigr)\right)\alpha^{\vec{a}},
    \qquad
    |\beta(p^{\vec{a}})| \le 2^{u_0}.
  \]
  Setting $c_S := \prod_{i = s + 1}^d (1 - \chi^*(p_i)\overline{\alpha_i}) \ne 0$ (empty product $c_S = 1$ if $u_0 = 0$), we have $\beta(p^{\vec{a}}) = c_S\,\alpha^{\vec{a}}$ whenever $a_i \ge 1$ for all $s < i \le d$.
  \item[\emph{(c)}] For any coprime positive integers $Q_+, Q_-$ with $Q_- \ge 2$, the $Q_-$-period sum $\Phi(v) := \sum_{m = 0}^{Q_- - 1} g\bigl(v + m \frac{q^* Q_+}{Q_-}\bigr)$ satisfies for almost every $v \in \R$:
  \begin{equation}\label{eq:Q-fold}
    \Phi(v) =
    \begin{cases}
      0 & \text{if } \gcd(Q_-, q^*) > 1, \\
      \overline{\chi^*(Q_-)}\, g(Q_- v) & \text{if } \gcd(Q_-, q^*) = 1.
    \end{cases}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $\sum_{a = 1}^{q^*} \chi^*(a) = 0$ makes $S_{\chi^*}(v)$ $q^*$-periodic and piecewise constant on $[a, a + 1)$ with $|S_{\chi^*}(v)| \le q^*$ and mean $L(0, \chi^*)$. For $r \in \Z \setminus \{0\}$, integrating by parts against $e(-r v / q^*)$ on $[0, q^*]$ gives $\widehat{g}(r) = \frac{1}{2\pi i r}\sum_{a = 1}^{q^*} \chi^*(a) e(-r a / q^*) = C_{\chi^*} \overline{\chi^*(r)} / r$ by primitivity of $\chi^*$, and Parseval's identity yields~\eqref{eq:K0-exact}. Part~(b) follows by comparing Euler factors of $\sum_{n = 1}^\infty \tilde{f}(n) n^{-z} = L(z, \chi^*)\prod_{i = 1}^d \frac{1 - \chi^*(p_i) p_i^{-z}}{1 - \alpha_i p_i^{-z}}$. For~(c), $\widehat{\Phi}(0) = 0$ and $\widehat{\Phi}(r) = Q_-\widehat{g}(r)\ind_{Q_- \mid r}$ (as $\gcd(Q_+, Q_-) = 1$): if $\gcd(Q_-, q^*) > 1$ then $Q_- \mid r \Rightarrow \chi^*(r) = 0 \Rightarrow \Phi = 0$ a.e.; if $\gcd(Q_-, q^*) = 1$, writing $r = Q_- r'$ gives $\widehat{\Phi}(Q_- r') = \overline{\chi^*(Q_-)}\,\widehat{g}(r')$, matching $\overline{\chi^*(Q_-)} g(Q_- v)$ in $L^2(\R / q^*\Z)$.
\end{proof}

Now let $X \ge X_0(f)$ be sufficiently large. Put
\[
  Y_1 := \lfloor X / 2 \rfloor,
  \qquad
  W := \frac{X}{4(|t| + 1)},
  \qquad
  A_i := \left\lfloor \frac{\log Y_1}{2 d \log p_i} \right\rfloor \quad (1 \le i \le d).
\]
Notice $Y_1 + W \le \frac{3}{4} X < X$, $(Y_1 + W) / Y_1 < 2$, and $A_i \ge 2$ for large~$X$. Define the interior $d$-dimensional box, its cardinality, and its exact common period:
\[
  B := \prod_{i = 1}^{s} \{0, 1, \dots, A_i\} \times \prod_{i = s + 1}^{d} \{1, 2, \dots, A_i\},
  \qquad
  M := |B| \sim \frac{(\log X)^d}{(2 d)^d \prod_{i = 1}^d \log p_i},
\]
\[
  L_B := q^* \prod_{i = 1}^{d} p_i^{A_i} \;\le\; q^* Y_1^{1 / 2},
  \qquad
  M_0 := \left\lfloor \frac{W}{L_B} \right\rfloor \;\asymp_f\; X^{1 / 2},
  \qquad
  W' := M_0 L_B \;\le\; W
\]
(with $M_0 \gg_{q^*, t} X^{1 / 2}$). Because every $\vec{a} \in B$ satisfies $p^{\vec{a}} \mid (L_B / q^*)$, the function $\widetilde{H}_B(u) := \sum_{\vec{a} \in B} \alpha^{\vec{a}}\, g(u / p^{\vec{a}})$ is $L_B$-periodic with zero mean. Inside $\overline{B} := \prod_{i = 1}^d \{0, 1, \dots, A_i\}$, define the lower-dimensional boundary sets $B_{\mathrm{zero}} := \overline{B} \setminus B = \{\vec{a} \in \overline{B} : a_i = 0 \text{ for some } s < i \le d\}$ and $\partial_+ B := \{\vec{a} \in \overline{B} : a_i = A_i \text{ for some } s < i \le d\}$ (both empty if $u_0 = 0$, and of size $O_f((\log X)^{d - 1})$ in general).

\begin{proposition}[Box-periodicity projection onto $\R / L_B \Z$]\label{prop:proj}
There exist $L_B$-periodic, zero-mean functions $F_{\mathrm{zero}}(u) := \sum_{\vec{a} \in B_{\mathrm{zero}}} \beta(p^{\vec{a}}) g(u / p^{\vec{a}})$ and $F_{\mathrm{bdy}}(u) := \sum_{\vec{a} \in \partial_+ B} w_{\vec{a}}\, g(u / p^{\vec{a}})$ (with complex coefficients satisfying $|w_{\vec{a}}| \le 2^{u_0} \prod_{i = s + 1}^d \frac{p_i}{p_i - 1}$ independently of~$X$) such that for every smooth $L_B$-periodic function $G \in C^\infty(\R / L_B \Z)$ with $\int_0^{L_B} G(w)\, dw = 0$,
\begin{equation}\label{eq:proj-main}
\begin{aligned}
  &\left(4\|S_f\|_{L^\infty([1, X])} + O_f\!\bigl((\log X)^d X^{-\frac{1}{4 d}}\bigr)\right)\|G\|_{L^1(\R / L_B \Z)} \\
  &\qquad\ge\; \left|\frac{1}{L_B}\int_0^{L_B} \bigl(c_S \widetilde{H}_B(u) + F_{\mathrm{zero}}(u) + F_{\mathrm{bdy}}(u)\bigr)\, G(u)\, du\right|,
\end{aligned}
\end{equation}
where $\|G\|_{L^1(\R / L_B \Z)} := \frac{1}{L_B}\int_0^{L_B} |G(u)|\, du$.
\end{proposition}

\begin{proof}
For every $u \in [Y_1, Y_1 + W]$, discrete Abel summation on $S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1) = \sum_{Y_1 < n \le u} f(n) n^{-it}$ gives $|S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)| \le 2\|S_f\|_{L^\infty([1, X])}(1 + |t| W / Y_1) \le 4\|S_f\|_{L^\infty([1, X])}$ (since $|t| W / Y_1 < 1$), so
\begin{equation}\label{eq:proj-lhs}
  \left|\frac{1}{W'}\int_{Y_1}^{Y_1 + W'} \bigl(S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)\bigr)\, G(u)\, du\right|
  \;\le\; 4\|S_f\|_{L^\infty([1, X])}\,\|G\|_{L^1(\R / L_B \Z)}.
\end{equation}
By Lemma~\ref{lem:fourier-fold}(b) and $S_{\chi^*}(v) = L(0, \chi^*) + g(v)$ ($v \ge 0$), writing $\Lambda(Y_1) := \{\vec{a} \in \Z_{\ge 0}^d : p^{\vec{a}} \le Y_1\}$ splits $S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)$ on $[Y_1, Y_1 + W']$ as
\[
  S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)
  = C(Y_1) + \sum_{\vec{a} \in \Lambda(Y_1)} \beta(p^{\vec{a}})\, g\!\left(\frac{u}{p^{\vec{a}}}\right)
    + \sum_{Y_1 < p^{\vec{a}} \le u} \beta(p^{\vec{a}})\, S_{\chi^*}\!\left(\frac{u}{p^{\vec{a}}}\right),
\]
where $C(Y_1) := L(0, \chi^*)\sum_{\vec{a} \in \Lambda(Y_1)} \beta(p^{\vec{a}}) - S_{\tilde{f}}(Y_1)$ is constant. The antiderivative $F_G(u) := \int_{Y_1}^u G(w)\, dw$ is $L_B$-periodic with $F_G(Y_1) = F_G(Y_1 + W') = 0$ and $\|F_G\|_\infty \le L_B \|G\|_{L^1(\R / L_B \Z)}$. Integrate each part against $G(u)\, du / W'$ over $[Y_1, Y_1 + W']$:
\begin{enumerate}
  \item \emph{Constant $C(Y_1)$:} vanishes identically.
  \item \emph{Strip $Y_1 < p^{\vec{a}} \le u$:} here $1 \le u / p^{\vec{a}} < 2$, so $S_{\chi^*}(u / p^{\vec{a}}) = 1$ and $\frac{1}{W'}\int_{p^{\vec{a}}}^{Y_1 + W'} G(u)\, du = -F_G(p^{\vec{a}}) / W'$, contributing $O_f((\log X)^{d - 1} X^{-1/2})\|G\|_{L^1}$.
  \item \emph{Interior box $B$ and $B_{\mathrm{zero}}$:} equals the exact integral of $(c_S \widetilde{H}_B + F_{\mathrm{zero}}) G$ on $\R / L_B \Z$.
  \item \emph{Exterior $B_{\mathrm{out}} := \Lambda(Y_1) \setminus \overline{B}$:} for each $\vec{a} \in B_{\mathrm{out}}$, write $\frac{L_B}{q^* p^{\vec{a}}} = \frac{Q_+}{Q_-}$ in lowest terms, where $Q_+ := \prod_{i = 1}^d p_i^{\max(0, A_i - a_i)} \le Y_1^{\frac{d - 1}{2 d}}$ and $Q_- := \prod_{i = 1}^d p_i^{\max(0, a_i - A_i)} \ge 2$. Put $I(p^{\vec{a}}) := \frac{1}{W'}\int_{Y_1}^{Y_1 + W'} g(u / p^{\vec{a}}) G(u)\, du$ and split at $T_* := Y_1^{\frac{1}{2} - \frac{1}{4 d}}$:
  \begin{itemize}
    \item \emph{Regime 1 ($Q_- > T_*$):} $u \mapsto g(u / p^{\vec{a}})$ has at most $W' / p^{\vec{a}} + 1$ jumps of size $\le 1$, so integration by parts gives $|I(p^{\vec{a}})| \le (q^* Q_+ / Q_- + L_B / W')\|G\|_{L^1} \ll_{q^*, t} X^{-\frac{1}{4 d}}\|G\|_{L^1}$.
    \item \emph{Regime 2 ($2 \le Q_- \le T_*$):} folding $[Y_1, Y_1 + M_0 L_B]$ into $M_0 = q_0 Q_- + r_0$ ($0 \le r_0 < Q_-$) periods of length $L_B$, the remainder $r_0$ contributes $\le \frac{2 q^* T_*}{M_0}\|G\|_{L^1} \ll_{q^*, t} X^{-\frac{1}{4 d}}\|G\|_{L^1}$. For the $q_0$ complete $Q_-$-blocks, Lemma~\ref{lem:fourier-fold}(c) kills $\gcd(Q_-, q^*) > 1$ identically; when $\gcd(Q_-, q^*) = 1$, $\vec{a}' := \min(\vec{a}, \vec{A}) \in \partial_+ B$ satisfies $Q_-(u / p^{\vec{a}}) = u / p^{\vec{a}'}$, evaluating the complete blocks as $\frac{q_0}{M_0}\overline{\chi^*(Q_-)}\cdot\frac{1}{L_B}\int_0^{L_B} g(u / p^{\vec{a}'}) G(u)\, du$. Replacing $\frac{q_0}{M_0}$ by $\frac{1}{Q_-}$ changes the coefficient by $< M_0^{-1} \ll_{q^*, t} X^{-1/2}$, and grouping over all Regime-2 tuples $\vec{a} \in B_{\mathrm{out}}$ (with $2 \le Q_-(\vec{a}) \le T_*$ and $\gcd(Q_-(\vec{a}), q^*) = 1$) projecting to $\vec{a}' \in \partial_+ B$ yields $w_{\vec{a}'}$ with $|w_{\vec{a}'}| \le 2^{u_0}\prod_{i = s + 1}^d \frac{p_i}{p_i - 1}$.
  \end{itemize}
\end{enumerate}
Summing the $O_f((\log X)^d)$ exterior errors of size $O_{q^*, t}(X^{-\frac{1}{4 d}})\|G\|_{L^1}$ and combining with~\eqref{eq:proj-lhs} yields~\eqref{eq:proj-main}.
\end{proof}

\subsection{Exact $L^2(\R / L_B \Z)$ covariance, Bochner positivity, and Fourier tail}\label{subsec:L2-tail}

For $R \in \N$, define
\begin{align*}
  g_R(v) &:= C_{\chi^*} \sum_{1 \le |r| \le R} \frac{\overline{\chi^*(r)}}{r}\, e\!\left(\frac{r v}{q^*}\right), \\
  P_{B, R}(u) &:= \sum_{\vec{a} \in B} \alpha^{\vec{a}}\, g_R\!\left(\frac{u}{p^{\vec{a}}}\right),
  \qquad
  E_{B, R}(u) := \widetilde{H}_B(u) - P_{B, R}(u).
\end{align*}

\begin{lemma}[Exact $L^2$ covariance, lower bound, boundary control, and Fourier tail]\label{lem:L2}
\begin{enumerate}
  \item[\emph{(a)}] For $\vec{a}, \vec{a}' \in \overline{B}$, let $d_1 := p^{\vec{a}}$, $d_2 := p^{\vec{a}'}$, $g_{12} := \gcd(d_1, d_2)$, $d_1' := d_1 / g_{12}$, and $d_2' := d_2 / g_{12}$. Then
  \begin{equation}\label{eq:exact-cov}
    \cC(d_1, d_2) := \frac{1}{L_B}\int_0^{L_B} g\!\left(\frac{u}{d_1}\right)\overline{g\!\left(\frac{u}{d_2}\right)}\, du
    = K_0\,\frac{\overline{\chi^*(d_1')}\,\chi^*(d_2')}{d_1' d_2'}
    = K_0\left(\prod_{i = 1}^{s} \ind_{a_i = a_i'}\right)\prod_{i = s + 1}^{d} \frac{\overline{\chi^*(p_i)}^{a_i - a_i'}}{p_i^{|a_i - a_i'|}}.
  \end{equation}
  \item[\emph{(b)}] Setting $\kappa_0 := \frac{1}{2}\sqrt{K_0}\prod_{i = s + 1}^d \sqrt{\frac{p_i - 1}{p_i + 1}} > 0$, we have $\|\widetilde{H}_B\|_{L^2}^2 \ge 4\kappa_0^2 M$.
  \item[\emph{(c)}] The boundary terms of Proposition~\ref{prop:proj} satisfy $\|F_{\mathrm{zero}}\|_{L^2} + \|F_{\mathrm{bdy}}\|_{L^2} \ll_f (\log X)^{(d - 1) / 2} \asymp_f \sqrt{M / \log X}$.
  \item[\emph{(d)}] There exists $C_E = C_E(f) > 0$ (independent of~$X$ and~$R$) such that for every integer $R \ge 1$,
  \begin{equation}\label{eq:ER-L2}
    \|E_{B, R}\|_{L^2}^2 \;\le\; C_E\, R^{-1/2}\, M
  \end{equation}
  (improving to $\frac{3 q^*}{2\pi^2 R}\, M$ when $d = 2$). In particular, there exists $R_0 = R_0(f) \ge 1$ such that for all $R \ge R_0$, $Q_\times := \|P_{B, R}\|_{L^2}^2 \ge \kappa_0^2 M$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), expanding~\eqref{eq:g-fourier} on $\R / L_B \Z$ retains precisely $(r_1, r_2) = (r d_1', r d_2')$ ($r \in \Z \setminus \{0\}$), and multiplicativity of $\chi^*$ gives $\cC(d_1, d_2) = K_0 \overline{\chi^*(d_1')}\chi^*(d_2') / (d_1' d_2')$, proving~\eqref{eq:exact-cov}.

For~(b), put $\alpha_i' := \alpha_i\,\overline{\chi^*(p_i)} \in S^1$ for $s < i \le d$ and insert the Poisson-kernel Bochner identity $p_i^{-|h|} = \int_0^1 \frac{1 - p_i^{-2}}{|1 - p_i^{-1} e(\theta)|^2}\, e(-h\theta)\, d\theta$ (density $\ge \frac{p_i - 1}{p_i + 1}$) into~\eqref{eq:exact-cov}; Parseval's identity in $\theta_i \in [0, 1]$ yields $\|\widetilde{H}_B\|_{L^2}^2 \ge K_0(\prod_{i = 1}^s (A_i + 1))\prod_{i = s + 1}^d (\frac{p_i - 1}{p_i + 1} A_i) = 4\kappa_0^2 M$.

For~(c), Schur's test applied to $|\cC(p^{\vec{a}}, p^{\vec{a}'})|$ (row sums $\le K_0\prod_{i = s + 1}^d \frac{p_i + 1}{p_i - 1}$) bounds $\|F_{\mathrm{zero}}\|_{L^2}^2 + \|F_{\mathrm{bdy}}\|_{L^2}^2 \ll_f |B_{\mathrm{zero}}| + |\partial_+ B| \ll_f (\log X)^{d - 1}$.

For~(d), Parseval gives $\cC_{> R}(d_1, d_2) = \frac{|C_{\chi^*}|^2}{d_1' d_2'}\sum_{|r| d_1' > R,\, |r| d_2' > R} \frac{\overline{\chi^*(r d_1')}\chi^*(r d_2')}{r^2}$ (zero unless $a_i = a_i'$ for $1 \le i \le s$). Setting $T := \lfloor R / \min(d_1', d_2') \rfloor + 1$: if $\min(d_1', d_2') \le R^{1/2}$ then $T > R^{1/2}$ and $\sum_{|r| \ge T} r^{-2} \le 4 / T < 4 R^{-1/2}$; if $\min(d_1', d_2') > R^{1/2}$ then $(d_1' d_2')^{-1} < R^{-1/2}(d_1' d_2')^{-1/2}$. In either case $|\cC_{> R}(d_1, d_2)| \le \frac{q^*}{\pi^2 R^{1/2}(d_1' d_2')^{1/2}}$ (and at $d = 2$, $u_0 \le 1$ forces $\min(d_1', d_2') = 1$ and $|\cC_{> R}(d_1, d_2)| \le \frac{q^*}{2\pi^2 R d_1' d_2'}$). Summing over $\vec{a}, \vec{a}' \in B$ yields~\eqref{eq:ER-L2}, and $\|P_{B, R}\|_{L^2} \ge \|\widetilde{H}_B\|_{L^2} - \|E_{B, R}\|_{L^2} \ge \kappa_0\sqrt{M}$ once $R \ge R_0 := \lceil (C_E / \kappa_0^2)^2 \rceil$.
\end{proof}

\subsection{Exact $S$-unit Wick hypercontractivity on $\R / L_B \Z$}\label{subsec:wick}

For every integer $m \ge 1$ and $R \in \N$, consider $\cM_{2m}(B, R) := \frac{1}{L_B}\int_0^{L_B} |P_{B, R}(u)|^{2m}\, du$, and recall the explicit $S$-unit theorem of Amoroso and Viada~\cite[Theorem~6.2]{AV2009}.

\begin{proposition}[{\cite[Theorem~6.2]{AV2009}}]\label{prop:AV}
Let $n \ge 1$ be an integer, let $a_1, \dots, a_n \in \Q^\times$, and let $\Gamma \subset (\Q^\times)^n$ be a subgroup of finite rank $r \ge 0$. Then the number of solutions $(x_1, \dots, x_n) \in \Gamma$ to $a_1 x_1 + \dots + a_n x_n = 1$ having no nonempty vanishing subsum ($\sum_{i \in J} a_i x_i \ne 0$ for all $\emptyset \ne J \subseteq \{1, \dots, n\}$) is at most $A(n, r) := (8 n)^{4 n^4 (n + r + 1)}$ (stated for $n \ge 2$ in~\cite[Theorem~6.2]{AV2009}, and trivial for $n = 1$).
\end{proposition}

\begin{proposition}[Exact $S$-unit Wick hypercontractivity]\label{prop:wick}
Put $Q_\times := \|P_{B, R}\|_{L^2}^2$ and $Q_+ := \frac{1}{L_B}\int_0^{L_B} P_{B, R}(u)^2\, du$. For each integer $m \ge 1$, let $\cP_{2m}$ denote the set of all $(2m - 1)!!$ pairings of $\{1, \dots, 2m\}$; for each $\pi \in \cP_{2m}$, let $k_+(\pi) := \#\{\{u, v\} \in \pi : u, v \le m\}$ and $W(\pi) := |Q_+|^{2 k_+(\pi)}\, Q_\times^{m - 2 k_+(\pi)}$. Then for every integer $m \ge 1$ and every $R \ge 1$,
\begin{equation}\label{eq:wick-sandwich}
  m!\, Q_\times^m \;\le\; \sum_{\pi \in \cP_{2m}} W(\pi) \;\le\; (2m - 1)!!\, Q_\times^m,
\end{equation}
and the $2m$-th moment satisfies
\begin{equation}\label{eq:wick-err}
  \left|\cM_{2m}(B, R) - \sum_{\pi \in \cP_{2m}} W(\pi)\right|
  \;\le\; \left(\frac{2 m \sqrt{q^*}}{\pi}\,(\log R + 1)\right)^{2m}
          \bigl(A(2m - 1,\, d(2m - 1)) + 1\bigr)\, M^{m - 1}.
\end{equation}
\end{proposition}

\begin{proof}
Set $\cR := \{r \in \Z : 1 \le |r| \le R,\; \gcd(r, q^*) = 1\}$, $c_r := C_{\chi^*} \overline{\chi^*(r)} / r$ for $r \in \cR$, and signs $\sigma_i := +1$ for $1 \le i \le m$, $\sigma_i := -1$ for $m + 1 \le i \le 2m$. Expanding $|P_{B, R}(u)|^{2m}$ on $\R / L_B \Z$ gives $\cM_{2m}(B, R) = \sum_{\omega = (J, \vec{r}) \in \Omega_{2m}} w(\omega)$, where $\Omega_{2m} := \{(J, \vec{r}) \in B^{2m} \times \cR^{2m} : \sum_{i = 1}^{2m} \sigma_i r_i p^{-\vec{j}_i} = 0\}$ and $|w(\omega)| = \prod_{i = 1}^{2m} |c_{r_i}|$. For each $\pi = \{\{u_1, v_1\}, \dots, \{u_m, v_m\}\} \in \cP_{2m}$, define $\Omega(\pi) := \{\omega \in \Omega_{2m} : \sigma_{u_a} r_{u_a} p^{-\vec{j}_{u_a}} + \sigma_{v_a} r_{v_a} p^{-\vec{j}_{v_a}} = 0 \text{ for all } 1 \le a \le m\}$. Factoring across pairs gives $\sum_{\omega \in \Omega(\pi)} w(\omega) = W(\pi)$; grouping by $k_+(\pi) \in \{0, \dots, \lfloor m / 2 \rfloor\}$, keeping $k_+ = 0$ yields $m!\, Q_\times^m$ while $|Q_+| \le Q_\times$ yields $(2m - 1)!!\, Q_\times^m$, proving~\eqref{eq:wick-sandwich}.

Put $\nu(\omega) := \#\{\pi \in \cP_{2m} : \omega \in \Omega(\pi)\}$ for $\omega \in \Omega_{2m}$, so
\begin{equation}\label{eq:wick-diff}
  \cM_{2m}(B, R) - \sum_{\pi \in \cP_{2m}} W(\pi)
  = \sum_{\omega \in \Omega_{2m}} \bigl(1 - \nu(\omega)\bigr)\, w(\omega).
\end{equation}
Fix $\vec{r} \in \cR^{2m}$ and bound the surviving tuples $J \in B^{2m}$:
\begin{itemize}
  \item \emph{Case I ($\nu(\omega) = 0$):} Greedily partition $\{1, \dots, 2m\} = V_1 \sqcup \dots \sqcup V_b$ into minimal nonempty vanishing subsets ($|V_\ell| = n_\ell + 1 \ge 2$). Since $\nu(\omega) = 0$, $b \le m - 1$. In each block $V_\ell$, fix the smallest $i_\ell \in V_\ell$ and divide by $-\sigma_{i_\ell} r_{i_\ell} p^{-\vec{j}_{i_\ell}}$:
  \[
    \sum_{i \in V_\ell \setminus \{i_\ell\}} \left(-\frac{\sigma_i r_i}{\sigma_{i_\ell} r_{i_\ell}}\right) x_i = 1,
    \qquad
    x_i := p^{\vec{j}_{i_\ell} - \vec{j}_i} \in H_S := \langle p_1, \dots, p_d \rangle \subset \Q^\times.
  \]
  By Proposition~\ref{prop:AV} on $\Gamma_\ell := H_S^{n_\ell}$ (rank $d n_\ell$) and unique prime factorization, each block allows at most $M A(n_\ell, d n_\ell)$ tuples (at most $M$ when $n_\ell = 1$). Since $n \mapsto \frac{1}{n}\log A(n, d n)$ increases and $\sum n_\ell = 2m - b \le 2m - 1$, $\prod_{\ell = 1}^b A(n_\ell, d n_\ell) \le A(2m - 1, d(2m - 1))$. Summing over the at most $(2m)^{2m}$ set partitions bounds Case~I by $(2m)^{2m} A(2m - 1, d(2m - 1)) M^{m - 1}$ per~$\vec{r}$.
  \item \emph{Case II ($\nu(\omega) \ge 2$):} Using $\nu - 1 \le \binom{\nu}{2}$, for any distinct $\pi \ne \pi'$, the $2$-regular union multigraph $\pi \cup \pi'$ decomposes into $c \le m - 1$ even cycles (at least one of length $\ge 4$), allowing at most $M^c \le M^{m - 1}$ tuples $J$ per pair $\{\pi, \pi'\}$. Summing over $\binom{(2m - 1)!!}{2} \le (2m)^{2m}$ pairs bounds Case~II by $(2m)^{2m} M^{m - 1}$ per~$\vec{r}$.
\end{itemize}
Summing $\prod_{i = 1}^{2m} |c_{r_i}|$ via $\sum_{r \in \cR} |c_r| \le \frac{\sqrt{q^*}}{\pi}(\log R + 1)$ into~\eqref{eq:wick-diff} yields~\eqref{eq:wick-err}.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:kmt-main} and Corollary~\ref{cor:kmt-full}}\label{subsec:kmt-proof}

\begin{proof}[Proof of Theorem~\ref{thm:kmt-main}]
\emph{Part~(i) ($q^* = 1$).} Here $\tilde{f} = 1 * \beta$ with $\beta$ multiplicative, $\beta(p^k) = \tilde{f}(p)^{k - 1}(\tilde{f}(p) - 1)$ ($k \ge 1$) supported on $S$-smooth integers, $\sum_{m = 1}^\infty |\beta(m)| / m < \infty$, and $\sum_{m = 1}^\infty \beta(m) / m = \Pi \ne 0$. Hence $S_{\tilde{f}}(u) = \sum_{m \le u} \beta(m)\lfloor u / m \rfloor = \Pi u + o(u)$ as $u \to \infty$ (since $\frac{1}{u}\sum_{m \le u} |\beta(m)| = \sum_{m = 1}^\infty \frac{|\beta(m)|}{m}\cdot\frac{m}{u}\ind_{m \le u} \to 0$ by dominated convergence). Integrating by parts gives $S_f(X) = S_{\tilde{f}}(X) X^{it} - it\int_1^X S_{\tilde{f}}(u) u^{it - 1}\, du = \frac{\Pi}{1 + it} X^{1 + it} + o(X)$, so $|S_f(X)| \sim \frac{|\Pi|}{|1 + it|} X \gg_f X$.

\emph{Part~(ii) ($q^* = p_1^a > 1$ and $S = \{p_1\}$).} Let $G_1(u) := \int_0^u g(v)\, dv$, which is continuous, $q^*$-periodic, and bounded by $2(q^*)^2$. Integrating by parts twice yields
\begin{align*}
  \sum_{1 \le m \le V} \chi^*(m) m^{it}
  &= g(V) V^{it} + L(0, \chi^*) \\
  &\quad - it\Bigl(G_1(V) V^{it - 1} - G_1(1) - (it - 1)\int_1^V G_1(u) u^{it - 2}\, du\Bigr)
   = O_{q^*, t}(1)
\end{align*}
uniformly in $V \ge 1$. Since $\tilde{f} = \chi^* * \beta$ with $\beta(p_1^j) = \alpha_1^j$ and $\beta(n) = 0$ otherwise, $|S_f(X)| = |\sum_{p_1^j \le X} f(p_1)^j \sum_{m \le X / p_1^j} \chi^*(m) m^{it}| \ll_{q^*, t} \log X$ for all $X \ge 2$.

\emph{Part~(iii) ($q^* > 1$ and $d = |S| \ge 2$).} Let $X \ge X_0(f)$ be sufficiently large, retain the notation of Subsections~\ref{subsec:proj}--\ref{subsec:wick}, and choose
\begin{equation}\label{eq:k-R-choice}
  k := \left\lfloor c_d\left(\frac{\log\log X}{\log\log\log X}\right)^{1 / 5}\right\rfloor,
  \qquad
  R := \bigl\lceil C_R(f)\cdot 256^k \bigr\rceil,
\end{equation}
where $c_d := (10^5(d + 2))^{-1 / 5}$ and $C_R(f) := \max\bigl(R_0(f),\, (8\sqrt{2 C_E} / \kappa_0)^4\bigr)$ from Lemma~\ref{lem:L2}. For $X \ge X_0(f)$, $k \ge 2$, $R \ge R_0(f)$, and $Q_\times := \|P_{B, R}\|_{L^2}^2 \ge \kappa_0^2 M$.

\emph{Step 1: Wick asymptotics at $m = k$ and $m = 2k - 1$.} Denote the right-hand side of~\eqref{eq:wick-err} by $\mathrm{Err}_{2m}$. For $m \in \{k, 2k - 1\}$, $n := 2m - 1 < 4k$ gives $\log(A(2m - 1, d(2m - 1)) + 1) \le 1 + 4096(d + 2) k^5 \log(32 k) \le 0.02\log\log X$ by~\eqref{eq:k-R-choice}, while $\log\bigl(\kappa_0^{-2m}(2 m\sqrt{q^*}(\log R + 1) / \pi)^{2m}\bigr) \ll_f k\log k = o(\log\log X)$ (since $\log R \asymp_f k$) and $\log M \ge 0.95\log\log X$. Since $Q_\times \ge \kappa_0^2 M$, we obtain $\mathrm{Err}_{2m} / (m!\, Q_\times^m) \le (\log X)^{-0.9} \le \frac{1}{2}$, so Proposition~\ref{prop:wick} yields
\begin{equation}\label{eq:M2k-bounds}
  \frac{1}{2}\, k!\, Q_\times^k
  \;\le\; \cM_{2k}(B, R)
  \;\le\; 2\,(2k - 1)!!\, Q_\times^k,
  \qquad
  \cM_{4k - 2}(B, R)
  \;\le\; 2\,(4k - 3)!!\, Q_\times^{2k - 1}.
\end{equation}

\emph{Step 2: $L^2$--$L^{4k - 2}$ duality absorption.} Set $G_0(u) := |P_{B, R}(u)|^{2k - 2}\overline{P_{B, R}(u)}$, $\mu_{G_0} := \frac{1}{L_B}\int_0^{L_B} G_0(u)\, du$, and $G(u) := G_0(u) - \mu_{G_0} \in C^\infty(\R / L_B \Z)$ ($\int_0^{L_B} G = 0$). By H\"older's inequality,
\begin{equation}\label{eq:G-L1}
  \|G\|_{L^1(\R / L_B \Z)}
  \;\le\; 2\,\|G_0\|_{L^1(\R / L_B \Z)}
  \;\le\; 2\,\|P_{B, R}\|_{L^{2k}}^{2k - 1}
  \;=\; 2\,\cM_{2k}(B, R)^{1 - \frac{1}{2k}}.
\end{equation}
Since $c_S\widetilde{H}_B + F_{\mathrm{zero}} + F_{\mathrm{bdy}}$ has zero mean and $\|G_0\|_{L^2}^2 = \cM_{4k - 2}(B, R)$, Cauchy--Schwarz gives
\begin{equation}\label{eq:inner-lower}
\begin{aligned}
  &\left|\frac{1}{L_B}\int_0^{L_B} \bigl(c_S\widetilde{H}_B + F_{\mathrm{zero}} + F_{\mathrm{bdy}}\bigr)\, G\, du\right| \\
  &\qquad\ge\; |c_S|\,\cM_{2k}(B, R)
               - \bigl(|c_S|\,\|E_{B, R}\|_{L^2} + \|F_{\mathrm{zero}}\|_{L^2} + \|F_{\mathrm{bdy}}\|_{L^2}\bigr)\,\cM_{4k - 2}(B, R)^{1/2}.
\end{aligned}
\end{equation}
By induction $(4k - 3)!! \le 16^k (k!)^2$ ($k \ge 1$). Combining~\eqref{eq:M2k-bounds}, $Q_\times \ge \kappa_0^2 M$, and Lemma~\ref{lem:L2}(d) gives
\[
  \frac{\|E_{B, R}\|_{L^2}\,\cM_{4k - 2}(B, R)^{1/2}}{\cM_{2k}(B, R)}
  \;\le\; \frac{2\sqrt{2 C_E}}{\kappa_0}\, 4^k\, R^{-1/4}
  \;\le\; \frac{1}{4},
\]
while Lemma~\ref{lem:L2}(c) gives $\frac{(\|F_{\mathrm{zero}}\|_{L^2} + \|F_{\mathrm{bdy}}\|_{L^2})\cM_{4k - 2}(B, R)^{1/2}}{|c_S|\,\cM_{2k}(B, R)} \ll_f 4^k / \sqrt{\log X} = o(1) \le \frac{1}{4}$ for $X \ge X_0(f)$. Thus the right-hand side of~\eqref{eq:proj-main} is at least $\frac{|c_S|}{2}\cM_{2k}(B, R) > 0$.

\emph{Step 3: Conclusion.} Combining Proposition~\ref{prop:proj} with~\eqref{eq:G-L1} and dividing by $\|G\|_{L^1(\R / L_B \Z)} > 0$ gives
\begin{align*}
  4\|S_f\|_{L^\infty([1, X])} + O_f\!\bigl((\log X)^d X^{-\frac{1}{4 d}}\bigr)
  &\;\ge\; \frac{|c_S|}{4}\,\cM_{2k}(B, R)^{\frac{1}{2k}}
   \;\ge\; \frac{|c_S|\,\kappa_0}{4\sqrt{2\e}}\,\sqrt{k\, M} \\
  &\;\gg_f\; (\log X)^{d / 2}\left(\frac{\log\log X}{\log\log\log X}\right)^{1 / 10}
\end{align*}
by~\eqref{eq:M2k-bounds} and $k! \ge (k / \e)^k$, establishing~\eqref{eq:main-lower}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:kmt-full}]
The ``if'' direction is Theorem~\ref{thm:kmt-main}(ii). For the ``only if'' direction, suppose $|S_f(x)| \ll \log x$ for all $x \ge 2$, and set $S := \{p : \tilde{f}(p) \ne \chi^*(p)\}$. If $q^* = 1$, either hypothesis implies $\sum_p |\tilde{f}(p) - 1| / p < \infty$, and the argument of Theorem~\ref{thm:kmt-main}(i) (with $\Pi := \prod_p \frac{1 - 1 / p}{1 - \tilde{f}(p) / p} \ne 0$) yields $|S_f(X)| \sim \frac{|\Pi|}{|1 + it|} X$, a contradiction. Hence $q^* > 1$. If $|S| = \infty$, then Theorem~\ref{thm:pp-master}(ii) (under $\sigma_0 < 1$) or Theorem~\ref{thm:beyond-sigma0}(i) (under stretched-exponential decay) yields $\|S_f\|_{L^\infty([1, X])} \ge \|S_f\|_{L^2([1, X])} \gg_{f, K} (\log X)^K$ for every $K \ge 1$, contradicting $|S_f(X)| \ll \log X$. Therefore $|S| < \infty$, and Theorem~\ref{thm:kmt-main}(iii) excludes $|S| \ge 2$, forcing $|S| = 1$. Since every prime dividing $q^*$ lies in~$S$, $q^* = p_0^a > 1$ is a prime power and $\tilde{f}(p) = \chi^*(p)$ for all $p \ne p_0$.
\end{proof}

\section*{Declarations}

\noindent\textbf{Funding.}
No external funding was received for conducting this study.

\medskip\noindent\textbf{Competing interests.}
The author declares no competing financial or non-financial interests.

\section*{AI declaration}

The research agenda, problem formulation, and overall mathematical ideas of this paper are the author's, who directed every stage of the investigation. Under the author's close guidance and supervision, Google Gemini assisted with developing certain proof strategies, checking the proofs of all sections, and proposing revisions where gaps or errors were identified; the author critically evaluated, selected, and reviewed every argument and modification. It also assisted with auxiliary computations and drafting the manuscript to meet the standards of scholarly writing. The author independently verified all mathematical contents and takes full responsibility for the work.



\begin{thebibliography}{20}

\bibitem{AV2009}
F.~Amoroso and E.~Viada,
\emph{Small points on subvarieties of a torus},
Duke Math.\ J.\ \textbf{150} (2009), no.~3, 407--442.

\bibitem{Aym2023}
M.~Aymone,
\emph{$\Omega$-bounds for the partial sums of some modified Dirichlet characters},
Q.\ J.\ Math.\ \textbf{74} (2023), no.~4, 1223--1235.

\bibitem{ACR2025}
M.~Aymone, A.~P.~Chaves, and M.~E.~Ramos,
\emph{$\Omega$-bounds for the partial sums of some modified Dirichlet characters~II},
preprint (2025, rev.\ v2, December 2026), \texttt{arXiv:2503.18228}.

\bibitem{BCC2010}
P.~Borwein, S.~K.~K.~Choi, and M.~Coons,
\emph{Completely multiplicative functions taking values in $\{-1, 1\}$},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{362} (2010), no.~12, 6279--6291.

\bibitem{Hal1968}
G.~Hal\'asz,
\emph{\"Uber die Mittelwerte multiplikativer zahlentheoretischer Funktionen},
Acta Math.\ Acad.\ Sci.\ Hungar.\ \textbf{19} (1968), 365--403.

\bibitem{HR1979}
H.~Halberstam and H.-E.~Richert,
\emph{On a result of R.~R.~Hall},
J.\ Number Theory \textbf{11} (1979), no.~1, 76--89.

\bibitem{HR2021}
H.~A.~Helfgott and M.~Radziwi\l\l,
\emph{Expansion, divisibility and parity},
preprint (2021), \texttt{arXiv:2103.06853}.

\bibitem{KMPT2021}
O.~Klurman, A.~P.~Mangerel, C.~Pohoata, and J.~Ter\"av\"ainen,
\emph{Multiplicative functions that are close to their mean},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{374} (2021), no.~11, 7967--7990.

\bibitem{KMT2024}
O.~Klurman, A.~P.~Mangerel, and J.~Ter\"av\"ainen,
\emph{Beyond the Erd\H{o}s discrepancy problem in function fields},
Math.\ Ann.\ \textbf{389} (2024), no.~3, 2959--3008, \texttt{arXiv:2202.10370}.

\bibitem{Kor2026}
S.~Korsky,
\emph{Lower bounds for the Erd\H{o}s discrepancy problem},
preprint (December 2026), \texttt{hexagon:2612.04046v1}, available at \texttt{https://hexagonmath.org/abs/2612.04046v1}.

\bibitem{MRT2015}
K.~Matom\"aki, M.~Radziwi\l\l, and T.~Tao,
\emph{An averaged form of Chowla's conjecture},
Algebra Number Theory \textbf{9} (2015), no.~9, 2167--2196.

\bibitem{McN2021}
R.~McNamara,
\emph{Dynamical Methods for the Sarnak and Chowla Conjectures},
Ph.D.\ thesis, University of California, Los Angeles, 2021, available at \texttt{https://escholarship.org/uc/item/4wr015m0}.

\bibitem{Pil2026}
C.~Pilatte,
\emph{Improved bounds for the two-point logarithmic Chowla conjecture},
J.\ Amer.\ Math.\ Soc.\ \textbf{39} (2026), \texttt{doi:10.1090/jams/1084}, \texttt{arXiv:2310.19357}.

\bibitem{Shiu1980}
P.~Shiu,
\emph{A Brun--Titchmarsh theorem for multiplicative functions},
J.\ Reine Angew.\ Math.\ \textbf{313} (1980), 161--170.

\bibitem{Tao2016EDP}
T.~Tao,
\emph{The Erd\H{o}s discrepancy problem},
Discrete Anal.\ (2016), Paper No.~1, 27~pp.

\bibitem{TT2025}
T.~Tao and J.~Ter\"av\"ainen,
\emph{Quantitative correlations and some problems on prime factors of consecutive integers},
preprint (2025, revised 2026), \texttt{arXiv:2512.01739}.

\bibitem{Ten2015}
G.~Tenenbaum,
\emph{Introduction to Analytic and Probabilistic Number Theory},
3rd ed., Graduate Studies in Mathematics, vol.~163, American Mathematical Society, Providence, RI, 2015.

\bibitem{Yu2026c}
H.~Yu,
\emph{An unconditional power-of-logarithm lower bound for the Erd\H{o}s discrepancy of real and root-of-unity completely multiplicative functions},
preprint, December 2026, \texttt{doi:10.5281/zenodo.25603177}.

\bibitem{Yu2026d}
H.~Yu,
\emph{Breaking the $\sqrt{\log X}$ $L^p$-discrepancy barrier for continuous $S^1$-valued completely multiplicative functions},
preprint, December 2026.

\bibitem{Yu2026p}
H.~Yu,
\emph{Chebotarev rational orbits, Furstenberg measure rigidity, and the exact dichotomy of the Klurman--Mangerel--Pohoata--Ter\"av\"ainen conjecture},
preprint, December 2026, \texttt{doi:10.5281/zenodo.25569471}.

\end{thebibliography}
\end{document}